\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Decision problems for tensor return}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}

\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}

\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Decision problems for tensor return]{Exact tensor return: undecidability, common powers and binary thresholds}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
We study tensor restrictions with an exactly returned auxiliary tensor. We distinguish a returned pair from an arbitrary auxiliary, prove decision reductions and compare exact return with common-power restriction. Over the binary field we determine the smallest diagonal size admitting strict savings with a returned pair. We include small-field certificates and the distribution of a fixed example at primes.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
An auxiliary state is returned if the very same tensor occurs on the output side. Prescribing its dimension makes existence a finite polynomial system. We isolate the distinction between auxiliary matrices and arbitrary tensors, then consider common powers and exact binary minima. The starting questions on returned pairs occur in \cite[Appendix~4.D]{ma13:VS}.

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.

For the tensor problems we use finite-dimensional vector spaces.
A format lists the dimensions of the factors in order. The local rank
at a site is the rank of the flattening from the dual of that factor
to the tensor product of all other factors. In the product $U\bp T$
we group corresponding sites together, and $\pow Tn$ is the product
of $n$ copies. A common power replaces both sides of a comparison
by products with the same positive exponent. We call a nonzero
auxiliary returned in an exact restriction a catalyst.
Put $D_k(n)=\sum_{i=1}^n e_i^{\otimes k}$, the diagonal of
size $n$ on $k$ sites. A return from $U$ to $T$ means a
restriction $T\bp C\ord U\bp C$ for some nonzero auxiliary
state $C$. When $C$ is prescribed we state it explicitly.

For $p\ge1$ an integer, the returned pair on the last two sites is
$E_p=e_1\otimes\sum_{i=1}^p e_i\otimes e_i$ in the standard bases.
In higher arity insert a fixed unit vector at every site
outside the designated pair. At three sites let $c_p^{23}(T)$
be the least nonnegative integer $r$ such that
$T\bp E_p\ord D_3(r)\bp E_p$, with $D_3(0)=0$. A strict saving
means that this cost is smaller than the ordinary tensor rank
$\operatorname R(T)$, the least number of simple summands in $T$.
We write $\underline{\operatorname R}(T)$ for the geometric
border rank, obtained by taking the Zariski closure for each
rank bound over an algebraic closure. The symbol $\mathbf1_B$
is one if the condition $B$ holds and zero otherwise. Over an algebraically closed field a degeneration allows
membership in the Zariski closure of the set of outputs of local maps.
The exact comparisons below require actual local maps.

\subsection{Main results}
The diagonal source fixes a rank budget. Varying the dimension of the returned pair first gives a parity condition and then permits an arbitrary arithmetic constraint.

\begin{introtheorem}[A diagonal input]\label{BO}
Let $E_p$ be a rank-$p$ pair at sites two and three. There
exists a complex tensor $S$ of format $7\times12\times12$ with
ordinary rank sixteen such that
\[
       S\bp E_p\ord D_3(15)\bp E_p\quad\Longleftrightarrow\quad
                       p\ \text{is even}.
\]
A second family $T_z$, for $z\ne0$, satisfies
$\operatorname R(T_z\bp E_p)=32p+\mathbf1_{\{z^p\ne1\}}$,
and is attainable from $D_3(32)$ with that pair precisely
when $z^p=1$.\prooflink{da14:sec}
\end{introtheorem}

The first assertion gives the diagonal-source strengthening of
the exact question of Steffan \cite[Appendix~4.D]{ma13:VS}.
Our proof uses block completion, with antecedents in Grossmann
and Woerdeman \cite{da14:GW} and Shitov \cite{da14:Sh21}.
Theorem~\ref{CA} treats degeneration with a different tensor. The second family converts a
dimension question into a question of multiplicative order,
even over prime-power residue rings. A different completion
forces a whole Diophantine condition.

Recursively enumerable completeness means that affirmative
instances can be enumerated and that every recursively
enumerable set admits a computable many-one reduction to
the indicated set. In these reductions all input entries have
finite descriptions. The field where the witness is sought is a
separate part of the statement. A congruence test modulo $m$
requires maps between free modules satisfying the same tensor
identities over $\Z/m\Z$.

The price comparisons use only four rules. For a placement
$\mathcal S$ of the sites at distinct points of the plane put
\[
 w=W(\mathcal S)=\tfrac12\int_0^{2\pi}
     \max_{s\in\mathcal S}\langle s,(\cos t,\sin t)\rangle\,dt .
\]
A price $\Pi$ is monotone under the allowed maps and additive
on grouped products. Its value on $D_k(r)$ is $w\log r$ for
$r>0$ and on a pair $E_p$ at distance $b$ is $b\log p$.
On disjoint sums the exponential $\exp(\Pi/w)$ is additive.
For geometric prices we allow all local linear maps, and at a
finite place we use maps integral there. The restrictions used
for simultaneous estimates have integral matrices.

\begin{introtheorem}[One fixed diagonal]\label{BP}
For some fixed $r$ there is a line of positive integer targets
of ordinary rank $r+1$ on which exact conversion from $D_3(r)$
with some finite pair on a prescribed edge is recursively
enumerable complete. Every instance passes the congruence test
modulo every integer $m\ge2$ using a pair of rank $m$.
\prooflink{un14:sec}
\end{introtheorem}

Consequently no decision algorithm halts
on every input with the correct answer. The prior announcement
\cite{un14:Astra} concerns a returned matrix. To allow the
auxiliary to involve every site one has to exclude a further
possibility. A solution unrelated to the prescribed matrix
could become available on this larger class.

\begin{introtheorem}[No algorithm for arbitrary finite return]\label{BQ}
There exist positive integral five-site tensors $T_0,T_1,S$
in fixed dimensions, with $\operatorname R(T_1)=1$, for which
the set of positive integers $t$ satisfying
\[
     S\bp Y\ord (T_0+tT_1)\bp Y\qquad
          \text{for some finite nonzero five-site tensor }Y
\]
is recursively enumerable complete. This same set is obtained
over every characteristic-zero field. Every source on the line
degenerates to $S$. The family can also be chosen so that all
the ordinary planar price comparisons and all the congruence
tests of Theorem~\ref{lo14:hard} succeed.
\prooflink{ca14:sec}
\end{introtheorem}

The last assertion is proved in Section~\ref{lo14:sec}.
We can recover the least matrix dimension from the two last
local ranks of any successful auxiliary. The recovery works
again after any number of copies. This gives a concrete
answer about the converse of the implication proved by
Chen, Chitambar, Duan, Ji and Winter \cite[Theorem~10]{ex12:cat}.

\begin{introtheorem}[Common powers and exact return]\label{BR}
There are complex tensors $U,V$ of formats $(13,13,2,7,7)$
and $(13,13,2,3,3)$ for which a rank-two pair $E_2$ on the last two
sites gives $V\bp E_2\ord U\bp E_2$, while
$\pow Vn\not\preccurlyeq\pow Un$ for every positive integer $n$.
In particular stochastic conversion with an exactly returned
pure catalyst does not imply stochastic conversion at any
common power.\prooflink{ca14:sec}
\end{introtheorem}

Exact return nevertheless admits uniform classification in
particular families. We determine the price of every allowed
number of participating sites for labelled single excitations
in Corollary~\ref{wa14:sum}. We also examine a classical
minimum for multiplication tensors.

\begin{introtheorem}[Equality at the Alder--Strassen bound]\label{BS}
A split local algebra here is a finite-dimensional associative
unital $K$-algebra $K1\oplus J$ with $J$ a nilpotent two-sided
ideal. Let $A$ be a product of $t$ such algebras of total
dimension $d$ over an infinite field. For its multiplication
tensor, with the first input outside the pair, every returned
matrix requires at least $2d-t$ diagonal labels. Attainment for
some pair is equivalent to ordinary rank $2d-t$. For the
geometric reduction of the tensor product of two rings of
integers ramified at the same prime, equality holds precisely
at odd residue characteristic with all ramified indices two.
\prooflink{wa14:sec}
\end{introtheorem}

Restricting the source to a diagonal makes it possible to distinguish exact conversion from conversion in a limit.

\begin{introtheorem}[A diagonal and a limiting obstruction]\label{CA}
There is an integral tensor $Z$ of format $4\times10\times10$
such that over $\C$, for every $p\ge1$,
\[
  \underline{\operatorname R}(Z\bp E_p)
      =\operatorname R(Z\bp E_p)=15p+\mathbf 1_{\{p\ {\rm odd}\}}.
\]
The diagonal $D_3(15)$ cannot degenerate to $Z$. With $E_p$
returned it produces $Z$ exactly for even $p$ and cannot
produce it even by degeneration for odd $p$. The size fifteen
can be replaced by any larger integer with the formats of
Theorem~\ref{b15:square}.\prooflink{b15:sec}
\end{introtheorem}

Here $E_p$ is the pair of rank $p$ on the last two sites.
Steffan asked the degeneration question without prescribing
the source \cite[Appendix~4.D]{ma13:VS}. The obstruction
above comes from the degrees in a factorization of a polynomial.
A second obstruction concerns the choice of a finite dimension.

\begin{introtheorem}[Exact three-site conversion]\label{CB}
There is a fixed-format family of positive integral sources
$U_0+tU_1$ with rank-one direction and fixed positive integral
target $V$ in three sites such that the set of positive integers
$t$ permitting exact conversion with some finite nonzero
catalyst is recursively enumerable complete in characteristic
zero. One can impose first local rank five on both sides.
The same set occurs at every common power, even if one may
choose that power. Every member admits a degeneration and
passes the price and residue tests in Theorem~\ref{th15:arith}.
For varying formats undecidability holds over every field
with binary entries.\prooflink{th15:sec}
\end{introtheorem}

Section~\ref{tr15:sec} proves the assertion on the first local
rank. On the constructed instances the possible minimum
nonzero matrix ranks of auxiliary slices are exactly the
solution sizes of a system of matrix equations. This determines
an entire set of dimensions on these instances without giving
a general algorithm for detecting emptiness.

\begin{introtheorem}[A dichotomy along primes]\label{CC}
There exists a three-site line of the kind in
Theorem~\ref{th15:arith} with the following property. Let
$m_p(t)$ be the least possible maximum local rank of a
successful catalyst modulo the prime $p$. For every positive
integer $t$ and every prime,
$1\le m_p(t)\le p$. For all sufficiently large primes it equals
the minimum in characteristic zero if the latter is finite,
and equals $p$ otherwise. It is undecidable whether $m_p(t)/p$
tends to zero or to one.\prooflink{th15:primes}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Polynomial relations};
\node[box] (b0) at (5.15,-0.0){Reduction to return};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{BQ}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Rank obstructions};
\node[box] (b1) at (5.15,-1.15){Power separation};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{BR}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Three-site restrictions};
\node[box] (b2) at (5.15,-2.3){Encoding by slices};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{CB}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Exact return and undecidability}}
{\centering\small\scshape Exact return and undecidability\par}\nopagebreak
\section{Exact catalysis from a diagonal by a returned matrix}\label{da14:sec}

The diagonal-input version left aside in
Section~\mbox{14~\cite{companion5}} has an affirmative answer for exact
restriction. In fact the dimension of the returned pair can
be prescribed at fixed input and output formats. Our approach
also gives examples of nonmultiplicativity of ordinary tensor
rank with one factor a matrix. We distinguish these two assertions
because an ordinary rank decomposition after multiplication by
a matrix need not group into the required common first-site
directions.

Write $E_p$ for a rank-$p$ pair on sites two and three and put
\[
 c_p^{23}(T)=\min\{r:T\bp E_p\ord D_3(r)\bp E_p\},
 \qquad p\ge1.
\]
In $c_p^{23}$ the subscript specifies the \emph{rank} of the
returned pair. Where reduction modulo a prime is involved we
specify the ground field separately. In particular $c_1^{23}(T)$
is ordinary tensor rank. In the terminology of Christandl,
Gesmundo, Lysikov and Steffan
\cite[Definition~4.4]{da14:CGLS} this is the $p$-aided rank of
$T\bp E_p$. The distinction from the $p$-aided rank of $T$
is the obligation to return the pair.

\begin{thm}[A diagonal source and prescribed matrix sizes]\label{da14:clock}
For each nonzero scalar $z$ there is an explicit tensor $T_z$
of format $15\times21\times23$ over its field of definition such
that, for every $p\ge1$,
\begin{align}
 \operatorname R(T_z\bp E_p)&=32p+\mathbf 1_{\{z^p\ne1\}},\label{da14:rank}\\
 c_p^{23}(T_z)&=32+\mathbf 1_{\{z^p\ne1\}}.\label{da14:size}
\end{align}
In particular over $\C$, if $z$ has order $N>1$, then $T_z$
has rank $33$ and
\[
          T_z\bp E_p\ord D_3(32)\bp E_p
                    \quad\Longleftrightarrow\quad N\mid p.
\]
For $z=-1$ all coefficients are rational and a pair of rank two
is optimal. Over any field where $z$ has infinite order, no
finite pair enables this conversion.
\end{thm}

This answers the exact version with the extra diagonal-source
constraint suggested by the obstructions in
\cite[Appendix~4.D, Propositions~4.D.4--4.D.5]{ma13:VS}.
The construction uses rank identities, which do not automatically
give lower bounds for border rank. We first prove the transfer
principle that makes it possible.

\subsection{From partial matrices to a rank identity at every size}
For a $b\times c$ partial matrix $P$ over a field $K$, write
$F$ for its set of unspecified positions, $f=|F|$, and $P_0$
for the matrix with zeros in these positions. Let
$\operatorname{mr}_p(P)$ be the smallest rank of a block matrix
in which each specified scalar $a$ is replaced by $aI_p$ and
every unspecified position by an arbitrary $p\times p$ matrix.
These are the block completion ranks of Grossmann and Woerdeman
\cite{da14:GW}. Their fractional minimal rank is
$\operatorname{fmr}(P)=\inf_{p\ge1}\operatorname{mr}_p(P)/p$.
The sequence of block ranks is subadditive by block sum followed
by a permutation of coordinates. In particular the infimum
is the limit of the normalized ranks.

Derksen \cite{da14:Derksen} and Shitov
\cite[\S5]{da14:Sh16} use a matrix-unit slice for each
unprescribed entry to transfer ordinary completion problems to
tensor rank. For a returned pair we have to allow an arbitrary
matrix at such a position even though the first site has no
auxiliary space. We therefore introduce an additional coordinate
at \emph{each} of the other two sites for every missing entry.

Use a first-site basis $a_0,(a_g)_{g\in F}$, and put
\[
 B=K^b\oplus K^F,\qquad C=K^c\oplus K^F .
\]
Write $b_i,b'_g$ and $c_j,c'_g$ for their indicated bases.
Treat matrices as tensors in the row and column factors and set
\begin{equation}\label{da14:construction}
 T(P)=a_0\otimes P_0+
 \sum_{g=(i,j)\in F}
 \left(a_g\otimes b_i\otimes c'_g
       +(a_0-a_g)\otimes b'_g\otimes c_j\right).
\end{equation}
The first term occupies only the original coordinates. For a
nonzero partial matrix in the following statement it suffices
that $T(P)$ be nonzero.

\begin{thm}[Transfer with a returned pair]\label{da14:lift}
For every field and every $p\ge1$,
\begin{align}
 \operatorname R(T(P)\bp E_p)&=2fp+\operatorname{mr}_p(P),\label{da14:R}\\
 c_p^{23}(T(P))&=2f+
          \left\lceil\frac{\operatorname{mr}_p(P)}p\right\rceil .\label{da14:C}
\end{align}
The second assertion uses $T(P)\ne0$.
\end{thm}

\begin{proof}
Write $I_i:K^p\to K^{bp}$ for inclusion of row block $i$ and
$J_j:K^{cp}\to K^p$ for projection from column block $j$.
Thus $J_j J_j^t=I_p$. Use $I'_g,J'_g$ for the extra blocks,
understanding all these maps as inclusions or projections for
the enlarged coordinate spaces when necessary.

First fix an optimal completion
\[
           M=P_0\otimes I_p+\sum_{g=(i,j)} I_i X_g J_j
\]
of rank $l=\operatorname{mr}_p(P)$. The following is an equality
of tensors, with the new coordinates present on the right.
\begin{align*}
 T(P)\bp E_p={}&a_0\otimes M\\
 &+\sum_{g=(i,j)} a_g\otimes I_i(J'_g-X_gJ_j)\\
 &+\sum_{g=(i,j)}(a_0-a_g)\otimes (I'_g-I_iX_g)J_j .
\end{align*}
Indeed the negative contributions at $(i,j)$ sum to
$-a_0\otimes I_i X_g J_j$. Each of the last $2f$ summands has
a single first-site vector and a matrix of rank at most $p$.
Such a summand is obtainable from one label of $D_3(r)\bp E_p$
by factoring the matrix through $K^p$. Conversely a label gives
precisely a tensor of this form, by applying the local maps on
that label. Choices for different labels are independent.
Decompose $M$ into $l$ rank-one terms and partition them into
$\lceil l/p\rceil$ groups of size at most $p$. This gives both
upper bounds.

For the ordinary rank lower bound, the $fp$ extra column slices
of $T(P)\bp E_p$ are independent. They are the products of $a_g$
with the successive basis vectors in row block $i$ for
$g=(i,j)$. Recall the substitution argument
\cite[Lemma~9]{da14:Sh16}. In any rank decomposition one can
select $fp$ terms whose last factors project to a basis modulo
the original column space, since the extra slices are independent.
Map the column space onto the original coordinates by the
identity on them and by killing the selected last factors.
At least $fp$ terms disappear. The extra rows are unchanged by
this operation because the extra-row, extra-column corner is zero.
Their $fp$ slices are independent as well, since the vectors
$a_0-a_g$ are independent. Apply the corresponding substitution
on the rows. At least $fp$ further terms disappear.

After the two substitutions the residual tensor is
\[
 a_0\otimes\left(P_0\otimes I_p+\sum_{g=(i,j)} V_g J_j\right)
       +\sum_{g=(i,j)} a_g\otimes(I_i U_g-V_g J_j)
\]
for matrices $U_g$ of size $p\times cp$ and $V_g$ of size
$bp\times p$. In fact $U_g$ records the image of the extra
column block, and $V_g$ the image of the extra row block.
There is no product of these two unknowns because the indicated
corner was zero.

Let $L\subseteq K^{bp}$ be the sum of the column spaces of all
the displayed residual slices and let $\pi$ denote the quotient
map by $L$. The rank of the residual tensor is at least $\dim L$,
by the flattening at the row site. For every $g=(i,j)$,
\[
        \pi V_g=\pi I_i U_g J_j^t
\]
by multiplying $\pi(I_i U_g-V_g J_j)=0$ on the right by $J_j^t$.
Consequently
\[
 \pi\left(P_0\otimes I_p+
        \sum_{g=(i,j)} I_i(U_g J_j^t)J_j\right)=0 .
\]
The matrix inside parentheses is a valid completion. Its rank
is at most $\dim L$, so at least $\operatorname{mr}_p(P)$
rank-one terms must remain. Adding the $2fp$ eliminated terms
proves \eqref{da14:R}. Finally $D_3(r)\bp E_p$ has ordinary
rank $rp$ by expansion and flattening. Monotonicity of ordinary
rank and the upper construction now give \eqref{da14:C}.
\end{proof}

\subsection{An explicit multiplicative commutation relation}
We compute \emph{every} block rank in one small example.
Shitov \cite[Examples~6.11 and~6.13]{da14:Sh21} previously
used the additive commutator equation to settle the dichotomy
and attainment questions of Grossmann and Woerdeman
\cite[\S5.2(3)--(4)]{da14:GW} negatively. We credit these
answers to Shitov. The use here of a multiplicative commutator
makes the exact set of successful dimensions depend on the
order of a scalar.

\begin{proof}[Proof of Theorem~\ref{da14:clock}]
Let $P_z$ be the $7\times9$ partial matrix
\[
 P_z=\left(\begin{array}{cccc|ccccc}
 1&0&0&0 &1&0& *& *&0\\
 0&1&0&0 &0&1& *& 0&*\\
 0&0&1&0 &*&*& 0& 0&0\\
 0&0&0&1 &1&1& 1& 0&0\\ \hline
 *&*&1&0 &0&0& 0& 1&1\\
 0&z^{-1}&1&* &0&*& 0& 0&*\\
 -1&0&1&* &*&0& 0& *&0
 \end{array}\right).
\]
All fourteen stars are independent. The tensor in the statement
is $T_z=T(P_z)$ as in \eqref{da14:construction}. Write a block
completion as $\left(\begin{smallmatrix}I_{4p}&V\\ U&D\end{smallmatrix}\right)$.
Its rank is $4p+\rk(D-UV)$ by elimination. In the following
matrices $I=I_p$ and all unknown letters stand for $p\times p$
matrices. Write
\[
 U=\begin{pmatrix}
 X&Y&I&0\\
 0&z^{-1}I&I&A\\
 -I&0&I&B
 \end{pmatrix},
 \qquad
 V=\begin{pmatrix}
 I&0&L&M&0\\
 0&I&N&0&P\\
 -C&-E&0&0&0\\
 I&I&I&0&0
 \end{pmatrix}.
\]
For rank $4p$ the first row of $D=UV$ requires
\[
 C=X,\qquad E=Y,\qquad XL+YN=0,\qquad XM=YP=I .
\]
The second row gives $A=C$ and $N=-zA$, and the third gives
$B=E$ and $L=B$. The two further specified zeros at $(2,4)$
and $(3,5)$ in $D$ are automatic. Thus $X,Y$ must be invertible
and $XY=zYX$. Conversely these conditions suffice by the
displayed assignments and by filling the four remaining stars
of $D$ with the corresponding entries of $UV$.

Determinants compel $z^p=1$. To control the cost even when this
condition fails, use the classical clock and shift matrices on
a basis $v_0,\ldots,v_{p-1}$,
\[
       Xv_j=z^jv_j,\qquad Yv_j=v_{j+1\bmod p}.
\]
The only possible nonzero column of $XY-zYX$ is the last one,
equal to $(1-z^p)v_0$. With the same assignments as above all of
$D-UV$ vanishes except for this possible defect in block $(1,3)$.
We have proved
\begin{equation}\label{da14:all}
           \operatorname{mr}_p(P_z)=4p+\mathbf 1_{\{z^p\ne1\}} .
\end{equation}
Equations~\eqref{da14:R}--\eqref{da14:C} give the assertions.
\end{proof}

\subsection{Gaps, nonattainment and the limits of asymptotic tests}
The identity \eqref{da14:all} gives
$\operatorname{fmr}(P_z)=4$ for every $z\ne0$. The minimum is
attained precisely for roots of unity and then at exactly the
multiples of their order. For $z=2$ in characteristic zero it
is never attained, with a defect of exactly one in every block
rank. For $z\ne1$ the scalar minimal rank is five, and the
triangular minimal rank is four by the fully specified identity
corner and the triangular lower bound on fractional minimal
rank \cite{da14:GW}.

\begin{cor}\label{da14:gap}
For $q\ge1$ and $z\ne0,1$ there is a tensor $T_{z,q}$ of
ordinary rank $33q$ with
\[
 c_p^{23}(T_{z,q})=
 32q+\left\lceil\frac{q\mathbf 1_{\{z^p\ne1\}}}{p}\right\rceil .
\]
For $z=-1$ over $\Q$ the savings with a fixed rank-two returned
pair are thus unbounded. For $z$ of infinite order and $q\ge2$,
every source size from $32q+1$ to $33q-1$ gives an activation
with a sufficiently large returned pair, whereas $32q$ never
suffices.
\end{cor}
\begin{proof}
Take $q$ diagonal blocks $P_z$ in a partial matrix, with all
off-diagonal entries prescribed zero, and apply
\eqref{da14:construction} once to that matrix. Every completed
matrix is block diagonal, the free choices are independent and
the block ranks add. There are $14q$ stars. Apply
Theorem~\ref{da14:lift} and \eqref{da14:all}. This argument
uses no additivity assumption for tensor rank on direct sums.
\end{proof}

Finally $T_z$ depends polynomially on $z^{-1}$ for nonzero $z$.
The locus where some finite pair works from the fixed diagonal
of size $32$ on this parameter line is exactly the roots of
unity in $\C^*$. It is Zariski dense and not constructible.
Indeed a constructible subset of an irreducible algebraic curve
is finite or cofinite. Thus no finite bound depending only on
the three target dimensions and the source size can suffice
to search all feasible instances, even with the promise that
some pair works. The same normalized limit
$\lim_{p\to\infty}\operatorname R(T_z\bp E_p)/p=32$ occurs in
every case. These examples require neither grading nor an adelic
comparison. The obstruction is finite attainment, invisible
in that limit.

\subsection{A smaller example and the border question}\label{da14:border}
An exact rank gap does not suffice to answer the diagonal-source
question for degeneration. The clock example illustrates this
point sharply. Over $\C$ take scalar $X=Y=t$ in its proof, with
$t\ne0$. The prescribed entries of $D$ agree with $UV$ except
that entry $(1,3)$ should be changed to $(1-z)t^2$. Thus, with
the same stars, the partial matrix changed by just this amount
admits a scalar completion of rank four. Its tensor in
\eqref{da14:construction} has rank at most $32$ and tends to
$T_z$. This proves $\underline{\operatorname R}(T_z)\le32$ even
when exact conversion needs a returned pair of arbitrarily large
rank. The approximating completions can have unbounded entries
in their free positions. The map in \eqref{da14:construction}
does not record those entries.

Here is a smaller example for which the scalar completion
obstruction itself survives perturbation. Its block completion
calculation is a special case of the cycle formula of Grossmann
and Woerdeman \cite[Theorem~3.2]{da14:GW}. We give the explicit
construction to identify the rank of the returned pair.
Work over $\C$, take
\[
 P=\begin{pmatrix} *&1&1\\1&*&1\\1&2&*\end{pmatrix},
 \qquad P^{[2]}=\begin{pmatrix}P&0\\0&P\end{pmatrix},
 \qquad S=T(P^{[2]}).
\]
The two partial blocks have independent stars. The two cyclic
products of off-diagonal entries are distinct, whereas for
a rank-one completion they would coincide. This polynomial
obstruction persists on a neighborhood of the prescribed data.

\begin{prop}\label{da14:small}
The tensor $S$ has format $7\times12\times12$ and satisfies
\[
 \operatorname R(S)=16,\qquad
 c_p^{23}(S)=
 \begin{cases}15,&p\text{ even},\\16,&p\text{ odd},\end{cases}
 \qquad 15\le\underline{\operatorname R}(S)\le16 .
\]
In particular a diagonal source with fifteen labels and a
returned rank-two pair suffices exactly.
\end{prop}
\begin{proof}
For the single block we show $\operatorname{mr}_p(P)=\lceil
3p/2\rceil$. Write a completion of rank $l$ in factored form
with maps $U_j:\C^p\to\C^l$ and $V_i:\C^l\to\C^p$ satisfying
$V_i U_j=P_{ij}I_p$ for $i\ne j$. Each $U_j$ is injective.
A common vector $U_1x_1=U_2x_2=U_3x_3$ gives $x_2=x_3$,
$x_1=x_3$ and $x_1=2x_2$ by applying the three $V_i$.
Thus the triple intersection is zero and the sum of the
codimensions gives $3(l-p)\ge l$.

For $p=1$ fill the first two diagonal entries with one to
make the first two rows equal. For $p=2$ choose three vectors
$h_i$ in $\C^2$ any two of which are independent. With standard
basis $e_i$ of $\C^3$, define an isomorphism
$L_j:\langle e_i:i\ne j\rangle\to\C^2$ by
$L_j e_i=P_{ij}^{-1}h_i$. Take $U_j=L_j^{-1}$ with the
natural inclusion into $\C^3$. Define $V_i$ on the two planes
indexed by $j\ne i$ by $V_i|_{\operatorname{im}U_j}=P_{ij}L_j$.
The planes span $\C^3$, and the prescriptions agree on their
common line because both send $e_i$ to $h_i$. This gives the
required rank-three completion. Taking direct sums of these two
constructions gives the upper bound for every $p$. The six
missing positions in $P^{[2]}$ now give
$\operatorname R(S\bp E_p)=12p+2\lceil3p/2\rceil$ by
Theorem~\ref{da14:lift}, proving the exact assertions.

For the border bound write $M$ for the zero-filled $6\times6$
matrix of $P^{[2]}$. In the first-site slices of $S$, a linear
combination with coefficients $x_0,x_1,\ldots,x_6$ is the matrix
\[
 \begin{pmatrix}
 x_0 M& D\\ x_0 I-D&0
 \end{pmatrix},\qquad D=\operatorname{diag}(x_1,\ldots,x_6).
\]
Right multiplication by the inverse of the slice at
$x_0=0,D=I$ leaves in the span $I_{12}$, the matrices
$A=\operatorname{diag}(D,D)$ and
$B=\left(\begin{smallmatrix}0&-M\\0&-I\end{smallmatrix}\right)$.
Choose distinct $x_1,\ldots,x_6$. The commutator $[A,B]$ has
rank six, since each three by three diagonal block of $DM-MD$
has determinant the product of three cyclic differences of
the $x_i$ times the difference of the two cyclic products.

For clarity we give Strassen's commutator bound \cite{da14:Str}
using the three-slice
Koszul flattening, compare \cite[Appendix~4.D]{ma13:VS}.
For slices $(I,A,B)$ the matrix
\[
 \begin{pmatrix}0&B&-A\\-B&0&I\\A&-I&0\end{pmatrix}
\]
has kernel $(v,Av,Bv)$ with $[A,B]v=0$. Hence its rank is
$24+6=30$. Each simple tensor contributes rank at most two,
since its matrix is the product in the Kronecker sense of a
three by three alternating matrix and a rank-one matrix.
The bound survives taking limits by the minors. This gives
border rank at least fifteen, and ordinary rank gives the upper
bound.
\end{proof}

To conclude a strict advantage for degeneration from this example
one would need to rule out border rank fifteen. The scalar
completion obstruction constrains the special image of the
construction. Substitutions in the proof of
Theorem~\ref{da14:lift} need not remain bounded on arbitrary
perturbed tensors, so the obstruction does not yet supply that
step.

\subsection{A constraint on every limiting decomposition of the two cycles}
\label{da14:condition}
The bound in Proposition~\ref{da14:small} is attained by a
flattening. Equality would require an additional compatibility
between its left and right maximal minors. We record a necessary
condition which takes account of arbitrary motion of the
first-site factors. Number the stars in $P^{[2]}$ by their
diagonal positions and let $\mathcal E$ be the six edges of
the two disjoint triangles on $\{1,2,3\}$ and $\{4,5,6\}$.

\begin{prop}\label{da14:limits}
Suppose $S$ is a limit of sums of fifteen simple tensors over
$\C$. Pass to a subsequence on which the projective first
factors converge. There is a partition
$\mathcal E=\mathcal E_L\sqcup\mathcal E_R$ into two sets of
three edges with the following property. Write $I_L,I_R$ for
their incident vertex sets. Each limiting first factor lies in
the intersection of the two projective sets
\begin{align*}
 &\{[a_i-a_0]:1\le i\le6\}\ \cup\
 \bigcup_{ij\in\mathcal E_L}\mathbb P\langle a_0,a_i,a_j\rangle,\\
 &\{[a_i]:1\le i\le6\}\ \cup\
 \bigcup_{ij\in\mathcal E_R}\mathbb P\langle a_0,a_i,a_j\rangle .
\end{align*}
In particular it belongs to one of the lines
$\mathbb P\langle a_0,a_i\rangle$. On each triangle some vertex
$i$ is incident to only one color of edge. At that vertex the
only possible direction on its line other than $[a_0]$ is
$[a_i]$ if $i\notin I_R$, or $[a_i-a_0]$ if $i\notin I_L$.
At most one limiting summand has that exceptional direction.
\end{prop}

\begin{proof}
Use the right multiplication in the proof of
Proposition~\ref{da14:small}. For an arbitrary first-site map
$L$ to $\C^3$ put $u_i=La_i$ and $v=La_0$. Write $K(w)$ for
the alternating three by three matrix of cross product by $w$.
The three-slice Koszul matrix, up to an overall sign and
permutations of coordinates, has block form
\[
 \begin{pmatrix}
   \operatorname{diag}_i K(u_i)&(-M_{ij}K(v))_{ij}\\
   0&\operatorname{diag}_i K(u_i-v)
 \end{pmatrix}.
\]
Take the minor obtained by deleting one row of each lower triple
and one column of each left triple. Denote the deleted indices
within the triples by $\alpha_i,\beta_i$ respectively. Up to
sign the minor equals
\begin{equation}\label{da14:minor}
 \prod_i (u_i-v)_{\alpha_i}\prod_i(u_i)_{\beta_i}
 \ \det\big(M_{ij}\det(u_i,v,u_j)\big)_{i,j=1}^6 .
\end{equation}
Indeed the two retained columns at upper left have wedge
corresponding to $\pm(u_i)_{\beta_i}u_i$ since the adjugate of
$K(u_i)$ is $u_i u_i^t$. The two retained rows at lower right
give $\pm(u_j-v)_{\alpha_j}(u_j-v)^t$ in the same way.
Expanding in those columns and rows leaves the determinant of
the six by six matrix of pairings through the upper-right
blocks. The two cyclic products on each triangle differ, so
the last determinant is a nonzero constant times
\[
                \prod_{ij\in\mathcal E}\det(v,u_i,u_j).
\]
For generic $L$ the rank is thirty and the six left kernel
vectors are $u_i-v$ in the lower triples, one in each triple.
The six right kernel vectors are $u_i$ in the left triples.
Thus all maximal minors outside the indicated choices vanish
identically, by the exterior coordinates of these kernels.

For any fifteen-term expression the thirtieth compound matrix
of its projected Koszul matrix factors as a column times a row
of polynomials homogeneous of degree fifteen each in $L$.
In fact for one term with factors $\ell,b,c$, the second
compound of $K(L\ell)\otimes bc^t$ is the outer product of two
exterior vectors linear in $L\ell$. This follows from the
adjugate identity above by inserting $b$ at each of the two
left slots and $c$ at each of the two right slots. The thirtieth
compound takes exactly two slots from each term since each
summand has rank at most two. Its two factors are therefore
the exterior products of those fifteen left and right vectors.
Each vanishes whenever $L$ kills any one first factor.

For all sufficiently far terms of the approximating sequence the
compound is nonzero as a polynomial by \eqref{da14:minor}.
Pass to projective limits of both polynomial vectors in their
finite-dimensional coefficient spaces. Their product represents
the limiting compound up to a single constant since the product
of nonzero polynomial vectors cannot be the zero matrix. The
left limiting vector must be proportional over the fraction
field to the vector of signed products
$\prod_i(u_i-v)_{\alpha_i}$ with zeros elsewhere. The latter
has relatively prime entries since the coordinate choices are
independent. Hence the proportionality factor is a polynomial.
The right vector likewise has the primitive part
$\prod_i(u_i)_{\beta_i}$. Both remaining factors have degree
nine and their product equals the product of the six determinants
up to a nonzero constant. These are pairwise nonassociate
irreducible cubics, each a generic three by three determinant
in independent vector variables. Irreducibility follows also
because the singular matrices are the image of the products of
three by two and two by three matrices, and the determinant
has degree one in each individual diagonal entry. Unique
factorization gives the asserted partition.

If $[\ell]$ is a limiting first factor, both limiting polynomial
vectors vanish on every $L$ killing $\ell$. Indeed choose
representatives $\ell_n\to\ell$ and a functional $h$ with
$h(\ell)=1$. The maps $L-(L\ell_n)h/h(\ell_n)$ converge to $L$
and kill $\ell_n$. The space of maps killing $\ell$ is linear
and irreducible. On it the whole primitive left vector vanishes
identically exactly if some $a_i-a_0$ is proportional to $\ell$.
A cubic vanishes identically there exactly if the three defining
vectors become dependent modulo $\ell$. Applying the same
argument on the right proves the intersection condition.
Distinct edges have at most one common vertex. Finally a
triangle cannot have one edge of each color at every vertex,
giving the restriction on directions.

To see the multiplicity assertion suppose for instance $i\notin
I_R$. At a generic map killing $a_i$ the right limiting polynomial
vector has derivative with kernel exactly the maps killing $a_i$.
Indeed the right cubic factors remain nonzero there, and varying
the index $\beta_i$ in the primitive part detects all three
coordinates of the variation of $La_i$. Suppose two summands
converge to $[a_i]$. Normalize both vectors $x_n,y_n$ by a
functional $h$ with $h(a_i)=1$. If they agree infinitely often,
the approximating right vectors vanish to order at least two
along maps killing $x_n$ on that subsequence, a contradiction
on taking limits of derivatives. Otherwise pass to a subsequence
on which $(x_n-y_n)/\|x_n-y_n\|$ tends to a unit vector $w$
annihilated by $h$. For any $L$ killing $a_i$ the right
polynomial vector at stage $n$ vanishes at $L-(Lx_n)h$ and
$L-(Ly_n)h$. Subtract these equalities after normalizing the
polynomials to have convergent coefficients and divide by
$\|x_n-y_n\|$. The limiting derivative annihilates $(Lw)h$,
which is impossible at a generic such $L$ since $w$ is
independent of $a_i$. The left argument is identical with
$a_i-a_0$ in place of $a_i$.
\end{proof}

The projective limits of individual factors can coincide.
In particular the proposition does not provide an upper bound
on how many summands can coalesce at $[a_0]$, and does not
exclude a degeneration of size fifteen.

\section{A fixed diagonal source and a Diophantine obstruction}\label{un14:sec}
The dimension of the returned pair is an existentially quantified
integer. This makes a sharp difference even for fixed tensor
formats. We first give a computation of the set of possible
dimensions, rather than just a reduction of a yes-or-no problem.
The arithmetic consequence will be a family on which every finite
congruence test succeeds and every ordinary planar price inequality
holds, but the global exact problem is undecidable.

There is an important recent antecedent to distinguish here. The
October 2026 Astra research record N680, coordinated by H.~Sandhu
\cite{un14:Astra}, announces a representation construction and
fixed-format undecidability for a returned pair with general
three-tensor inputs. Its announcement also describes a Pauli
witness. It predates the present treatment of the unrestricted-source
existence question. We credit that announcement, without assuming
its proof. Our reduction below fixes the source to a single diagonal,
uses the partial completion formula of Theorem~\ref{da14:lift}, and
gives additional local assertions. The question about a returned
pair in \cite[Appendix~4.D]{ma13:VS} does not itself prescribe a
diagonal source.

\subsection{An integral realization of dimension constraints}
We use a small system of equations for a truncated raising and
lowering operation. All matrix equations use the identity of the
ambient matrix ring as $1$. A parameter $t$ is a positive integer.
A set of positive integers is recursively enumerable (RE) if its
members can be listed by an algorithm. RE-completeness below refers
to computable many-one reductions.

\begin{thm}[Dimensions realizing positive integral solutions]\label{un14:dprm}
For every polynomial $G(t,n_1,\ldots,n_l)$ with integer coefficients
there is a fixed finite system of matrix equations using addition,
multiplication and integer constants, with a single parameter
equation $Z=tI$. Over every characteristic-zero field the possible
positive solution dimensions are precisely the nonempty finite sums,
allowing repetition, of
\[
  \left\{\prod_{i=1}^l n_i:
       n_i\in\Z_{>0},\quad G(t,n_1,\ldots,n_l)=0\right\}.
\]
Every such dimension has an integral solution. In particular a fixed
system can have an RE-complete set of successful parameters.
\end{thm}
\begin{proof}
For each $i$ use variables $A_i,B_i,P_i,N_i$, with $N_i$ central
among all variables. Impose commutation between different groups of
four variables and, omitting the index within each group, impose
\[
 P^2=P,\quad AP=PB=0,\qquad BA-AB=1-NP .
\]
Finally require $G(Z,N_1,\ldots,N_l)=0$ and $Z=tI$.
Intermediate expressions can be named by fresh variables, with
one defining equation per operation. This gives unique extensions
of solutions. Conversely these variables can be eliminated before
the following argument.

Extend scalars to an algebraic closure and take a composition
series of the module on the solution space. Such a series exists
by finite dimension, by repeatedly taking a maximal proper invariant
subspace. On each nonzero simple quotient every $N_i$ is scalar,
since the kernel at an eigenvalue is a nonzero submodule. Write
its scalar as $n_i$. In one group let $L=AB$. Direct calculation
using $AP=PB=0$ gives
\[
 [L,A]=A,\quad [L,B]=-B,\quad LP=PL=(n_i-1)P .
\]
For the last identity multiply $BA=L+1-n_iP$ on the right and
left by $P$. The first two identities shift generalized
eigenspaces of $L$ by $+1$ and $-1$, respectively, since
$(L-(u+1))A=A(L-u)$ and $(L-(u-1))B=B(L-u)$.
In characteristic zero the eigenvalue set is finite without
any nonempty finite orbit of translation by one. Both operators
are nilpotent. The commuting nilpotents $B_i$ have a common
nonzero kernel vector $v$ by successively restricting to the
previous kernels. All $L_i v=0$.

Let $k_i$ be largest with $A_i^{k_i}v\ne0$. On this last vector
$L_i$ is $k_i$ and $B_i A_i$ vanishes. Thus $n_iP_i$ acts on
it by $k_i+1$. Idempotence forces $n_i=k_i+1$, a positive
integer. At earlier levels $P_i$ kills the vector by
$P_iL_i=(n_i-1)P_i$. Consequently
\[
 B_i A_i^j v=j A_i^{j-1}v\quad(1\le j<n_i).
\]
These identities also hold after applying powers of the other
raising operators, which commute with the indicated group.
Every $\prod_i A_i^{j_i}v$, $0\le j_i<n_i$, is nonzero, by
applying the corresponding lowering powers and obtaining
$(\prod_i j_i!)v$. Their joint eigenvalue tuples under the $L_i$
are distinct, hence the vectors are independent. Their span
is invariant under all the generators by the formulas just
proved. Simplicity gives dimension $\prod_i n_i$, and the
polynomial relation holds on the quotient. Adding the dimensions
of the factors proves necessity.

Conversely on $e_0,\ldots,e_{n-1}$ send $e_j$ to $e_{j+1}$ by
$A$ and to $j e_{j-1}$ by $B$, interpreting the missing vectors
as zero. Take $P$ the last diagonal projector and $N=nI$. The
commutator is the identity except on $e_{n-1}$ where it is
$1-n$. The other equations hold on the same basis. Use the tensor
product of these integral models for the different variables,
then direct sums for the prescribed sum of dimensions.
The last assertion follows by choosing a positive-integer
Diophantine representation of a fixed RE-complete set by the
Davis--Putnam--Robinson--Matiyasevich theorem
\cite{un14:DPR,un14:Mat,un14:Jones}. A nonnegative variable can
be replaced by a positive variable minus one.
\end{proof}

\subsection{One prescribed entry for the parameter}
The reductions of Derksen and Shitov
\cite{da14:Derksen,da14:Sh16,da14:Sh21} motivate the use of
partial matrices. We specify the multiplication order, since
commutative scalar substitutions would not suffice here.

\begin{lem}[An anchored partial matrix]\label{un14:gadget}
For a system in variables $X_1,\ldots,X_n$ of linear equations
with scalar coefficients and equations $X_aX_b=X_c$, there is
a partial matrix with leading identity of size $d=n+2$ such that
completion with zero Schur complement at block size $p$ is
equivalent to a solution in $p$ by $p$ matrices. The assertion
holds over any commutative coefficient ring. A single equation
$Z=tI$ puts $t$ in just one specified entry. Over a field the
required rank is $dp$. If a trial solution violates only one
linear equation by a matrix of rank one, the construction gives
a completion of rank $dp+1$.
\end{lem}
\begin{proof}
Index the identity by $0,1,\ldots,n,*$. In the partial matrix
$\left(\begin{smallmatrix}I&V\\ U&D\end{smallmatrix}\right)$
the condition is $D=UV$. The first added row of $U$ is
$u=(1,X_1,\ldots,X_n,0)$ with free middle entries.
For each $i$ put in $V$ a column
$c_i=(-Y_i,e_i,1)^t$, with its top entry free and $e_i$ the
$i$th unit column among the middle entries. Require $u c_i=0$,
so $Y_i=X_i$. A linear equation
$\sum_i l_i X_i=bI$ uses the fixed column $(0,l,0)^t$ with
prescribed scalar $b$ opposite $u$ in $D$.

For each product constraint create a row $w=(1,-e_a^t,H)$
with $H$ free and a column $v=(0,e_a K-e_c,1)^t$ with a single
free block in position $a$. If $a=c$, that block is $K-I$,
which still ranges freely. Prescribe
\[
     w c_b=-\delta_{ab}I,\qquad
     w v=\delta_{ac}I,\qquad u v=0 .
\]
The first equation gives $H=Y_b$, the next $K=H$, and the last
$X_aK=X_c$. Use fresh rows and columns for different constraints.
All other entries of $D$ are free, so can be filled with the
actual products. This proves both directions. An error in a
single linear equation now occupies just one block of $D-UV$.
Elimination of the leading identity gives the rank assertions.
\end{proof}

To keep track of congruences, a restriction over a ring will
mean a literal identity under local linear maps of free modules.
There is no appeal to a choice of tensor rank over a ring.

\begin{lem}[The anchored threshold over local rings]\label{un14:local}
Let a partial matrix $P$ have a specified leading $d$ by $d$
identity and $f$ free entries. Over a commutative local ring $R$
and for $p>0$ one has
\[
 T(P)\bp E_p\ord D_3(2f+d)\bp E_p
 \quad\Longleftrightarrow\quad
 D=UV\text{ in a block completion over }R .
\]
The same equivalence holds over a finite product of local rings.
\end{lem}
\begin{proof}
A completion gives a factorization through $R^{dp}$ by the column
$\binom{I}{U}$ and row $(I,V)$. Group its columns into $d$
blocks of size $p$ and use the two explicit corrections for each
free position in Theorem~\ref{da14:lift}.

Conversely expand the source into $(2f+d)p$ elementary terms.
In the two successive substitutions of that theorem reduce the
factor vectors modulo the maximal ideal to select $fp$ independent
projected columns and then $fp$ independent projected rows.
Their square minors are units in $R$. Thus the projections killing
these terms exist over $R$ itself. The second selection is still
valid because the extra corner is zero and the extra rows are
unchanged. At most $dp$ terms remain. Let $L$ be the submodule
spanned by their row-site vectors. All columns of the residual
slices lie in $L$. The quotient argument with $J_jJ_j^t=I$
in Theorem~\ref{da14:lift} uses only linear identities. It puts
the columns of a valid completion in $L$. Padding the generators
of $L$ gives a factorization of that completion through $R^{dp}$.
Its upper left identity forces the corresponding square factors
to multiply to the identity. Their determinants are units, so
the reverse product is also the identity. Multiplying the
remaining blocks proves $D=UV$. On a finite product apply the
argument componentwise and combine the matrix entries.
\end{proof}

\subsection{A fixed source, all residue rings and all planar tests}
The following assertion uses the single-pair model throughout.
All diagonal costs below refer to the input. The target varies
in a fixed format, in one entry before a fixed basis change.

\begin{thm}[An undecidable boundary invisible to prices]\label{un14:main}
There exist a fixed $r$, a fixed integral three-tensor $T_0$ and
a rank-one integral three-tensor $T_1$ such that, writing
$T(t)=T_0+tT_1$ for positive integers $t$, the following hold.
\begin{enumerate}
\item For every characteristic-zero field the set of $t$ for
which $D_3(r)$ produces $T(t)$ with some exactly returned pair
on sites two and three is the same RE-complete set. Every yes
instance admits integral maps. Ordinary rank is always $r+1$.
The minimum over all pair sizes is either $r$ or $r+1$.
\item Over $\Z/m\Z$ for every $m\ge2$ the conversion works for
every $t$, using a returned pair of rank $m$. For every $t$ and
over every characteristic-zero field,
\[
  \inf_{p\ge1}\frac{\operatorname R(T(t)\bp E_p)}p=r .
\]
\item For every ordinary planar geometric price $H$ and local
price $P_v$ as in Hypothesis~\mbox{5.1~\cite{companion3}}, normalized on pairs by distance times log rank, on any three distinct
sites and at every scale, one has
\[
  H(T(t))\le H(D_3(r)),\qquad P_v(T(t))\le P_v(D_3(r)).
\]
The price assertion uses only the product, restriction, diagonal
and direct sum rules. No global height inequality is required.
\end{enumerate}
The tensors $T_0,T_1$ may both be made strictly positive by fixed
integral unimodular changes of bases.
\end{thm}
\begin{proof}
Use the system of Theorem~\ref{un14:dprm} for an RE-complete set.
Add a dummy variable $n_{l+1}$ with the separate relation
$n_{l+1}=2$, using another copy of the same operator relations.
Thus every solution dimension is even. Introduce a central
idempotent $J$, and impose the equations of this system multiplied
by $J$ on the left, except that $Z=tI$ is imposed unconditionally.
Add two variables $A,B$ commuting with $J$ and impose
\[
                    BA-AB=I-J .
\]
All other centrality requirements on $J$ include the old
variables. In characteristic zero the trace on $\ker J$ forces
this subspace to vanish, so $J=I$. Conversely take $J=I$ and
$A=B=0$ for any solution. Express all polynomial operations by
fresh addition and multiplication variables, keeping the last
commutator equality as a single linear equation on intermediate
products. Keep $Z=tI$ as the unique use of the external parameter.
Then apply Lemma~\ref{un14:gadget}. Its leading size $d$ and
number of stars $f$ are independent of $t$. Set $r=2f+d$ and
use \eqref{da14:construction}. The single varying entry has
coefficient a basis product with first factor $a_0$.

For each $p$, there is also an integral trial assignment with
$J=0$, $Z=tI$, all remaining old variables zero, and $A,B$
the raising and lowering matrices of length $p$. Evaluate all
intermediate operations exactly. The only discrepancy is
$-pP$ in the last commutator equation with $P$ the projector
onto the last coordinate. Thus the block matrix has rank at most
$dp+1$ over a field, and over $\Z/p\Z$ its Schur complement
vanishes. The first $dp$ columns in the factorization
$\binom{I}{U}(I,V)$ and a single integral elementary correction
give, by the upper construction of Theorem~\ref{da14:lift},
an integral restriction
\begin{equation}\label{un14:plus}
 T(t)\bp E_p\ \ord\
          (D_3(r)\bp E_p)\oplus D_3(1).
\end{equation}
The last summand can be omitted modulo $p$, since the error
is a multiple of $p$. The identity minor forces the lower
bound $dp$. Theorem~\ref{da14:lift} now gives the normalized
infimum and exact thresholds. At $p=1$ the lower threshold
is impossible because of the dummy variable. For yes instances
the integral solutions already constructed give integral maps
by Lemma~\ref{un14:local}'s explicit forward factorization,
which works over every commutative ring.

For either price $\Pi$, put $w=W(S)>0$ and let $b>0$ be the
distance between sites two and three. Apply the direct sum rule
to \eqref{un14:plus}, with $\Pi(E_p)=b\log p$. This gives
\[
 \Pi(T(t))\le w\log(r+p^{-b/w}).
\]
Let $p$ tend to infinity. The argument works separately for each
functional, so no interchange with a sum over places is involved.

Finally the coefficient of $t$ uses the row and column of one
entry of $D$ in the partial matrix. Evaluate $T_0,T_1$ on the
three corresponding coordinate covectors. Both evaluations
can be made positive by keeping the first covector fixed and
adding a sufficiently large common multiple of a matching
leading row and column covector to the other two. Indeed the
identity contributes the square of this multiple to $T_0$,
and $T_1$ stays one. The three covectors are primitive integral.
Complete each to a unimodular row basis by the Euclidean
algorithm. Add a common sufficiently large positive multiple
of the chosen first row to each remaining row in that basis.
Every evaluation on a triple of basis rows is now positive
for both tensors, since the leading coefficient as a polynomial
in the multiple is the corresponding original positive
evaluation. There are only finitely many triples. These basis
changes and their inverses are integral and preserve all the
assertions.
\end{proof}

For fixed $p$, feasibility over $\C$ is a finite polynomial
system with integer coefficients, decidable by ideal membership
using the weak Nullstellensatz. Hence there is no computable
upper bound as a function of the input on the least successful
$p$ for yes instances. Otherwise a finite search would decide
the RE-complete set. The same argument applies to the constructed
family over $\Q$, since the successful dimensions agree there.
There is no conflict with the fact that a fixed successful size
modulo every modulus is conclusive in this family, as we show next.

\begin{cor}[Reversing two quantifiers]\label{un14:order}
In Theorem~\ref{un14:main}, feasibility in characteristic zero
is equivalent to the existence of a single $p$ for which
the restrictions hold modulo all positive integers $m\ge2$.
The same conclusion holds if one requires that $p$ to work modulo
infinitely many distinct primes, or modulo arbitrarily high powers
of one prime.
\end{cor}
\begin{proof}
An integral witness gives every reduction. Conversely, fix $p$
and take the finite list of integral polynomial equations in the
matrices of the three local maps expressing the conversion.
If there is no solution over $\C$, the Nullstellensatz puts one
in the ideal of these equations over $\C$. A representation with
finite degree bounds is a consistent finite linear system over
$\Q$ in the coefficients of the multipliers. Gaussian elimination
gives rational multipliers. Clearing denominators puts a nonzero
integer in the integral ideal. Every successful modulus divides
it, excluding any of the three infinite families stated.
\end{proof}

This gives a limitation of all the stated price tests taken
together, and a distinction between a varying and a fixed
auxiliary dimension. It does not say that every numerical
quantity attached to the arrays is identical. In particular
it does not decide the problem with an arbitrary returned tensor
in place of the pair.

\section{Undecidability with an unrestricted returned tensor}
\label{ca14:sec}
What information could decide the general catalytic comparison of
two ordinary tensors? The answer changes sharply when one passes
from an asymptotic rate to exact return. Even on a fixed family
admitting a first-order degeneration, the latter problem can
recognize a recursively enumerable complete set. Both the
degeneration and a non-strict comparison at every point of the
ordinary asymptotic spectrum will be available on \emph{every}
instance of that family.

We address general source and target states in the stochastic
question of Chen, Chitambar, Duan, Ji and Winter
\cite[conclusions]{ex12:cat}. Those conclusions ask for criteria
for both conversion relations. We distinguish the relations
by disproving the converse of their Theorem~10. We do not
attribute that converse to the authors as a conjecture.
We use the same pure exact-return
convention as in Section~\mbox{16~\cite{companion5}}. For comparison, the
Astra manuscript \cite{un14:Astra} proposes a reduction from
finite-dimensional representations with a bipartite matrix as
the aiding tensor. We credit that prior proposal for the
representation approach and its proposed fixed-format
undecidability consequence in the matrix model. The problem here
allows the auxiliary vector to involve \emph{every} site, with
arbitrary local ranks. Hardness for a prescribed kind of catalyst
by itself gives no hardness assertion for that question, since
extra sites on a catalyst could turn negative instances into
positive ones. The proof below includes the reduction that
prevents this. It is independent of the validity of the proof
in \cite{un14:Astra}.

\begin{thm}[Unrestricted exact return on a line]\label{ca14:main}
There exist five-site tensors $T_0,T_1,S$ of one fixed format
with strictly positive integer entries and
$\operatorname R(T_1)=1$ such that, for $T(t)=T_0+tT_1$, the set
\[
 \{t\in\Z_{\ge0}:\ \exists\,Y\ne0,\quad
          S\bp Y\ord T(t)\bp Y\}
\]
is recursively enumerable complete under computable many-one
reductions. The tensor $Y$ is an arbitrary finite five-site tensor.
The assertion holds over $\C$, over $\Q$ and over every
characteristic-zero field using these same inputs. On this
family, whenever a catalyst exists, some pair shared by sites
four and five suffices. The first three sites can then have
trivial auxiliary spaces. Furthermore such a pair can be
chosen of rank at most the smaller of the last two local ranks
of \emph{any} successful catalyst.

For every $t$ the tensor $T(t)$ degenerates to $S$ by a family
with output $S+zB$ for a fixed error tensor $B$ at that $t$.
In particular, for every $n\ge1$,
\begin{equation}\label{ca14:price}
  \pow Sn\ord D_5(n+1)\bp\pow{T(t)}n,\qquad
  f(S)\le f(T(t))\quad\text{for every ordinary spectral point }f .
\end{equation}
The first three one-site ranks agree. There is no computable
upper bound in terms of the input on the maximum local dimension
of a sufficient catalyst on all affirmative instances.
\end{thm}

The proof occupies the next three subsections. The first step
forces an arbitrary catalyst to give a simultaneous matrix
identification after a finite amplification. The second step
encodes matrix equations using slices of ranks at most three.
The last step inserts the arithmetic parameter. Minimizing a matrix rank over the pieces of a catalyst will
also give a sharp formula for the least auxiliary dimension.

\subsection{Recovering the labels in the presence of an arbitrary catalyst}
Take $m\ge5$. There are effectively constructible nonzero integer
vectors $v_1,\ldots,v_m$ in dimension two having distinct lines,
such that every complex projective automorphism preserving their
set is the identity. To see this, start with four distinct
rational affine points. When adjoining a point to a set of at
least four, any automorphism of the enlarged set must take at
least three old points to old points. Finitely many rational
fractional linear maps do this, because three images determine
the map. For each nonidentity map that permutes the old set,
exclude its fixed points. For each map that does not permute
the old set, exclude the images of the old points outside the
set. Any new integer point outside this finite list and the old
set works. Continue inductively and take integer representatives.

Let $M_i$ be nonzero matrices of one rectangular format, and
$N_i$ nonzero matrices of another. Assume
\[
             \rk M_i=\rk N_i=r_i\qquad(1\le i\le m).
\]
Regard a matrix as a two-site vector, with left and right
multiplications describing the two local maps in transpose
conventions. Define
\[
 T_M=\sum_{i=1}^m e_i\otimes e_i\otimes v_i\otimes M_i,\qquad
 T_N=\sum_{i=1}^m e_i\otimes e_i\otimes v_i\otimes N_i .
\]
The matrix in each summand occupies the last two sites. We write
$I_p$ for the identity matrix of size $p$.

\begin{lem}[Recovery of simultaneous matrix equations]\label{ca14:recover}
Over $\C$, if $T_N\bp Y\ord T_M\bp Y$ for a nonzero finite
five-site tensor $Y$, there are positive integers $p$ and $q$
and ordinary matrices $P,Q$ such that, for every $i$,
\begin{equation}\label{ca14:sim}
              P(M_i\otimes I_p)Q=N_i\otimes Z_i ,
              \qquad Z_i\in\operatorname{Mat}_{q}(\C),\quad
                      \rk Z_i=p .
\end{equation}
Here $Z_i$ may depend on $i$, but the two maps do not.
The value of $q$ can be increased by padding with zeroes.
If some $r_i=1$, one can take $p\le\min(\rk_4 Y,\rk_5 Y)$.
Conversely, if one has \eqref{ca14:sim} with $Z_i=I_p$ for all
$i$, a returned pair of rank $p$ on the last two sites works.
\end{lem}
\begin{proof}
We first separate the summands without imposing any restriction
on the local operations beyond linearity. Use the minimal local
supports on the first three sites of $Y$ and denote them by
$H_1,H_2,H_3$. Those of both main tensors at the first three
sites have dimensions $m,m,2$. They are full since the repeated
labels separate the summands and the $v_i$ span. Local supports
multiply under regrouped tensor product, as seen by contracting
with products of covectors. Consequently the maps at these three
sites are isomorphisms on their supports, since the image at a
site contains the output support. Denote them by $A,B,F$.

For a tensor $V$ with full supports at the first two sites let
\[
 \mathcal E(V)=\{(a,b):a^{(1)}V=b^{(2)}V\}.
\]
This is a unital finite-dimensional algebra with product
$(a,b)(a',b')=(aa',b'b)$, by moving the second-site action past
the first-site action. Both projections are faithful on their
respective supports, the second with opposite multiplication.
We use the center, since the two-site algebra need not be
commutative. This is the paired-action version of the centroid
argument of Theorem~\mbox{13.6~\cite{companion5}}, compare
\cite{ex12:BMW,ex12:HLYZ}.

There are algebra isomorphisms
\begin{equation}\label{ca14:pairs}
 \mathcal E(T_M\bp Y)=\prod_i\mathcal E(Y),\qquad
 \mathcal E(T_N\bp Y)=\prod_i\mathcal E(Y).
\end{equation}
Indeed, in the two repeated labels the component $(i,j)$ with
$i\ne j$ compares the action of the $(i,j)$ block on the first
site against that of the $(j,i)$ block on the second site.
Their external third-site vectors are $v_j$ and $v_i$, which
are independent. Hence both actions vanish. As $M_i,M_j$ are
nonzero and the auxiliary supports are full, both blocks vanish.
The diagonal blocks satisfy precisely the equations for
$\mathcal E(Y)$. The target calculation is the same.

Conjugation by $A,B$ embeds the source algebra into the target
algebra. In fact the defining equality can be pushed through
the conversion even though the last two maps need not be
invertible. By \eqref{ca14:pairs} the embedding is onto.
Split the identity of the center of $\mathcal E(Y)$ into a
sum of pairwise orthogonal primitive central idempotents indexed
by a finite set $J$. Such a splitting follows by repeatedly
splitting a nonprimitive idempotent, which terminates by finite
dimension. It is unique up to order, since the products of a
primitive idempotent with the idempotents of another splitting
are orthogonal and sum to the original one. Write $Y_j$ for
the action of the $j$th idempotent at the first site of $Y$,
equally its action at the second. Each $Y_j$ is nonzero by
faithfulness, and their sum is $Y$.

Conjugation therefore permutes the primitive central idempotents
of the two products, by a permutation
\[
             \pi:\{1,\dots,m\}\times J\longrightarrow
                             \{1,\dots,m\}\times J .
\]
For $\pi(i,j)=(a,b)$ the original local maps take the single
summand with data $(e_i,e_i,v_i,M_i,Y_j)$ to the corresponding
summand with data $(e_a,e_a,v_a,N_a,Y_b)$. This follows by
applying its central idempotent on the first site before the
maps and its conjugate afterwards. In particular the conclusion
concerns an equality of individual tensors, not just equality of
the sums.

Let $H_{3j}$ be the third-site support of $Y_j$. The image of
$\C v_i\otimes H_{3j}$ under $F$ contains
$\C v_a\otimes H_{3b}$. This gives
$\dim H_{3j}\ge\dim H_{3b}$. On every cycle of $\pi$ all these
inequalities are equalities, so
\begin{equation}\label{ca14:marker}
          F(\C v_i\otimes H_{3j})=\C v_a\otimes H_{3b}.
\end{equation}
There is no assumption that different $H_{3j}$ are disjoint.

For the moment fix any $j$. For each positive integer $u$, let $a_u(i)$ be the
first coordinate of $\pi^u(i,j)$. We claim this function is
constant or the identity. Choose a nonzero $w\in H_{3j}$. By
\eqref{ca14:marker}, $F^u(v_i\otimes w)$ is a nonzero vector in
$\C v_{a_u(i)}\otimes H_3$. Contract its second factor with one
linear form which kills none of these finitely many vectors.
The resulting linear map on $\C^2$ sends each $v_i$ to a
nonzero multiple of $v_{a_u(i)}$. If this map has rank one the
function is constant. If it has rank two it induces a permutation
of the projective lines, which by construction must be trivial.
This proves the claim.

For some $u$ the permutation power is the identity. Let $l$ be
the first positive time for which $a_l$ is not constant. Then
$a_l(i)=i$, and all the intermediate labels $k_1,\ldots,k_{l-1}$
are independent of $i$. This step permits information about the
input label to move temporarily into the auxiliary tensor.

We next keep track of the two matrix sites. Let $L_j$ be the
matrix space obtained from $Y_j$ by contracting its first three
sites by arbitrary covectors on their tensor product. Put
$n_j=\max\{\rk Z: Z\in L_j\}>0$. Write the last two local maps
as left and right multiplication by $P_0,Q_0$. Since $A,B,F$
are invertible on the full supports, contraction on their output
ranges through all contractions on their inputs. The equality
on a single summand gives an equality of spaces
\begin{equation}\label{ca14:spaces}
      P_0(M_i\otimes L_j)Q_0=N_a\otimes L_b
                \qquad \big(\pi(i,j)=(a,b)\big).
\end{equation}
In particular $r_i n_j\ge r_a n_b$. These positive integers
return to their starting values along every cycle of $\pi$,
so equality holds at every step. Dividing out the fixed nonzero
$N_a$ in \eqref{ca14:spaces} gives a surjective linear map
$L_j\to L_b$ for each transition.

Now choose $j$ minimizing $n_j$ and use the first return time
$l$ just defined for \emph{this} $j$. If $\min_i r_i=1$, all
intermediate labels necessarily have rank one. Indeed, start
at an $i$ with $r_i=1$. After $u$ steps for $1\le u<l$, write
$\pi^u(i,j)=(k_u,b)$. The rank equalities give
$r_{k_u} n_b=n_j$ with $n_b\ge n_j>0$. Hence $r_{k_u}=1$.
These intermediate labels are common to all starting $i$.

Follow all $l$ steps starting at each $(i,j)$.
The final second coordinate $b_i$ satisfies $n_{b_i}=n_j$ by
the rank equalities and $a_l(i)=i$. Choose a single $Z\in L_j$
of rank $n_j$ whose images $Z'_i$ under all these compositions
have rank $n_{b_i}$. Such a choice exists because each composition
is surjective. The nonvanishing of a suitable maximal minor for
each image and for $Z$ gives finitely many nonempty polynomial
open conditions on the vector space $L_j$. Their intersection
is nonempty over the infinite field.

Apply the same left and right operations successively to the
current auxiliary matrix and a fresh external matrix, keeping the
earlier output matrices unchanged. At times $2,\dots,l$ the
fresh matrices are $M_{k_1},\dots,M_{k_{l-1}}$, independently of
$i$. The successive output labels are $k_1,\ldots,k_{l-1},i$.
Regrouping factors by fixed row and column permutations therefore
gives common left and right maps $P_1,Q_1$ satisfying
\[
 P_1(M_i\otimes W)Q_1=N_i\otimes W'_i,\qquad
 W=\left(\bigotimes_{s=1}^{l-1}M_{k_s}\right)\otimes Z,\qquad
 W'_i=\left(\bigotimes_{s=1}^{l-1}N_{k_s}\right)\otimes Z'_i.
\]
The empty products are scalars. Both $W$ and each $W'_i$ have
rank $p=n_j\prod_{s=1}^{l-1}r_{k_s}$. Factor $W$ through $I_p$
by a rank factorization and absorb the two factors into $P_1,Q_1$.
In the rank-one minimum case, $p=n_j$ by the preceding
observation. All matrices in $L_j$ are supported on the last
two local supports of $Y$, because taking the idempotent on
the first site cannot enlarge either support. This proves the
claimed bound on $p$.
Pad the $W'_i$ to common square size to obtain
\eqref{ca14:sim}. The converse with a common identity follows
by applying just $P,Q$ on the last two sites, retaining both
labels and the projective vector.
\end{proof}

\subsection{Encoding multiplication by rank-three matrices}
We give the matrices explicitly. Their ranks agree label by label
even when the equations have no solution. This feature is essential
for the preceding cycle argument.

\begin{prop}\label{ca14:compile}
Given a finite system of noncommutative polynomial equations over
$\Q$ in square matrices of unknown common positive size, one can
construct $M_i,N_i$ with $1\le r_i\le3$ so that the following
conditions are equivalent over $\C$.
\begin{enumerate}
\item The system has a finite-dimensional solution.
\item $T_N$ is a restriction of $T_M$ with some exactly returned
pair on the last two sites.
\item $T_N$ is a restriction of $T_M$ with some exactly returned
finite nonzero tensor on all five sites.
\end{enumerate}
The least matrix size in the first condition is the least
pair rank in the second. It also minimizes both of the last
two local ranks simultaneously in the third.
For a fixed system in which the only varying equation is $X_x=tI$,
the source is affine in $t$ with rank-one direction and the target
is constant.
\end{prop}
\begin{proof}
Introduce variables for intermediate expressions in evaluation
order, so that the equations are affine linear relations
$\sum_x c_xX_x=cI$ and ordered products $X_xX_y=X_z$. This
elimination preserves solutions at every fixed size, including
the requirement that the unit act as the identity. Add one
irrelevant variable and its equation $X=0$ if needed for the
number of labels.

Write $a_1,a_2,a_3$ for three distinguished column basis vectors
and $b_1,b_2,b_3$ for three distinguished row basis vectors of
the two source spaces. For each variable $x$ add two column
basis vectors $u_x,u'_x$ and two row basis vectors $v_x^*,w_x^*$.
The row notation is only for matrix multiplication. The target
spaces both have dimension three. Write $E_{ij}=e_ie_j^t$,
$D=\sum_{i=1}^3 a_i b_i$. First include the four labels
\[
          a_i b_i\longmapsto E_{ii}\quad(i=1,2,3),
                 \qquad D\longmapsto I_3 .
\]
For each variable include three labels, all with output $I_3$,
whose inputs are
\begin{align*}
   &D+u_x b_2+a_1v_x^*,\\
   &D+u_x b_3+a_1w_x^*,\\
   &D+u'_x b_2+a_3v_x^* .
\end{align*}
For each linear relation and each multiplication relation,
respectively, include the following labels with output $I_3$.
\begin{align}
 &D+\left(\sum_x c_xu_x-c a_1\right)b_2 ,
       \label{ca14:add}\\
 &a_1(b_1+w_x^*)+(a_3+u_x)(b_3+v_y^*)
                  +(a_2+u_z+u'_y)b_2 .
       \label{ca14:mul}
\end{align}
Each expression with output $I_3$ has rank three. In the three
variable labels one modifies one column and a different row in
the three summands of $D$. The linear relation modifies just
one column, and \eqref{ca14:mul} is already a sum of three
rank-one matrices. In every case the submatrix on the three
distinguished rows and columns is invertible, including
$I_3-cE_{12}$ in \eqref{ca14:add}. The parameter in the equation
$X_x=tI$ enters only once, with coefficient $-a_1b_2$.

Given a solution of size $p$, use $P,Q$ equal to the identity
on the three distinguished blocks, in the sense that
$P(a_i\otimes I_p)=e_i\otimes I_p$ and
$(b_i\otimes I_p)Q=e_i^t\otimes I_p$. Prescribe the remaining
block columns and rows by
\begin{align*}
 P(u_x\otimes I_p)&=e_1\otimes X_x,&
 P(u'_x\otimes I_p)&=e_3\otimes X_x,\\
 (v_x^*\otimes I_p)Q&=-e_2^t\otimes X_x,&
 (w_x^*\otimes I_p)Q&=-e_3^t\otimes X_x .
\end{align*}
The variable labels evaluate to $I_3\otimes I_p$. The extra
term of \eqref{ca14:add} evaluates to zero by its equation.
In \eqref{ca14:mul} the two contributions at position $(1,3)$
cancel, as do the two at $(3,2)$. The remaining correction is
$E_{12}\otimes(X_z-X_x X_y)$, also zero. This gives the returned
pair and proves the first two implications.

Conversely, suppose there is an arbitrary returned tensor.
Use Lemma~\ref{ca14:recover}. Applying \eqref{ca14:sim} to the
first four labels and using linearity for $D$ shows that the
four auxiliary matrices $Z_i$ there coincide. Call the common
rank-$p$ matrix $Z_*$. Choose a left and a right compression
$L,R$ with $LZ_*R=I_p$. Postcompose the two output sides with
$I_3\otimes L$ and $I_3\otimes R$, continuing to write $P,Q$
for the compressed maps. The first four labels now have the
desired identity factor. Each other image still has the form
$I_3\otimes Z$ with a possibly different square matrix $Z$ of
size $p$. We will not assume it has full rank after compression.

For the first three labels the equalities imply
\[
 P(a_i\otimes I_p)=e_i\otimes G_i,\qquad
 (b_i\otimes I_p)Q=e_i^t\otimes G_i^{-1}
\]
for some invertible $G_i$. Indeed their product
$E_{ii}\otimes I_p$ has rank $p$, so its column and row spaces
are exactly those of the factors. Each variable label is
$D+u b_j+a_i v$ with $i\ne j$. The correction has support in
column $j$ and row $i$ in the three-by-three block notation.
The diagonal position outside $\{i,j\}$ is unchanged, forcing
$Z=I_p$. The same argument applies to \eqref{ca14:add}.
We can now multiply $P$ on the left by
$\operatorname{diag}(G_1^{-1},G_2^{-1},G_3^{-1})$ and $Q$ on
the right by its inverse. This preserves all the equations just
established, with distinguished blocks now normalized to identities.

In this normalization the first variable correction is zero
precisely when $P(u_x\otimes I_p)$ is supported on block row one,
$(v_x^*\otimes I_p)Q$ is supported on block column two, and
their individual blocks sum to zero. Denote the first block by
$X_x$. The next two variable labels give exactly the other
prescriptions above for $w_x^*,u'_x$, since they share $u_x$
and $v_x^*$ respectively. Equation \eqref{ca14:add} gives the
required affine relation. Finally the normalized image of
\eqref{ca14:mul} is
\[
             I_3\otimes I_p+E_{12}\otimes(X_z-X_xX_y).
\]
Before normalization the image was block diagonal, and such
matrices stay block diagonal under the normalization. Thus the
off-diagonal correction is zero. This recovers an actual solution
of all equations from a completely unrestricted catalyst.
The recovered size is $p\le\min(\rk_4Y,\rk_5Y)$ by the
rank-one labels and Lemma~\ref{ca14:recover}. Conversely the
forward construction at the least solution size realizes that
size at both sites. This proves the minimality statements.
\end{proof}

\subsection{Arithmetic parameters and exact thresholds}
We assemble the parameter construction and the rank estimates to pass from the arithmetic condition to the minimum permissible size of the auxiliary.

\begin{proof}[Proof of Theorem~\ref{ca14:main}]
Apply the preceding construction to the fixed arithmetic system
of Theorem~\ref{un14:dprm}, using a single scalar input equation
$X_x=tI$. All other coefficients are constant. The construction
is effective over $\Q$. It produces a single exceptional label
with parameter-dependent term
$-t\,e_i\otimes e_i\otimes v_i\otimes a_1 b_2$, which has
rank-one coefficient. The criterion just proved gives
recursively enumerable hardness over $\C$. Membership in the
recursively enumerable sets also follows directly. Enumerate
all finite auxiliary formats. For each, the product equation
for local maps and the unknown auxiliary entries is polynomial,
and nonvanishing can be imposed by adjoining the inverse of
one chosen coordinate and trying the finitely many choices.
Solvability over $\C$ is decidable, for example by separating
real and imaginary parts and applying real quantifier
elimination \cite{TarskiWSeven}. This argument gives an
enumeration test for general rational input tensors as well.

For the asserted degeneration evaluate the displayed construction
of $P,Q$ at size one with all variables set to zero. The first
four labels, the variable labels and the product labels are
then correct. The affine labels have output $I_3-cE_{12}$.
Apply on the left $\operatorname{diag}(z,1,1)$ and on the
right its inverse for $z\ne0$. Every desired output matrix
is diagonal, and the only error term is multiplied by $z$.
This gives the claimed family exactly. At $n+1$ distinct
nonzero rational values of $z$, the tensor powers have degree
at most $n$ as a polynomial in $z$. Interpolating its constant
coefficient and folding the $n+1$ summands using a diagonal
label proves the restriction in \eqref{ca14:price}. Apply $f$,
take $n$th roots and send $n$ to infinity. The three equal
ranks follow from the two repeated labels and the marker span.

We explain why all stated coefficient and format conditions
can be imposed. Pad the smaller target spaces to the source
dimensions. Padding by zeroes preserves the questions by
the obvious inclusions and projections. At the exceptional label
choose the two label covectors supported at $i$ and a rational
marker covector taking a positive value on $v_i$. On the matrix
sites choose row and column evaluations supported on the three
distinguished positions, with coordinates $(1,0,1)$ and
$(0,-1,1)^t$. They give value one on $D+u_x b_2$ and on
$-a_1b_2$. Thus both the constant source and its direction
are positive at this same tuple of covectors. Strict positivity
persists on a product of open neighborhoods. Choose a full
rational basis of covectors in each neighborhood by avoiding
successive proper linear spans. Every entry of both resulting
arrays is strictly positive. These choices can also be made
by enumeration. Use independent bases at the target, starting
from any rational product evaluation giving a positive value
there. Clear denominators with a common positive multiplier
for the source and its direction. The two changes of basis
and the nonzero scalings preserve the assertions about
restriction and carry the degenerating family to one with
the same dependence on $z$. The direction retains rank one.

For a characteristic-zero field $K$ the unrestricted comparison
has the same answer as over $\Q$ and over $\C$, by
Lemma~\mbox{15.2~\cite{companion5}} applied to the two extensions of $\Q$.
For the particular assertion about a returned pair one can
also descend a finite-dimensional matrix solution. At fixed
size over $\C$ choose a closed point of the rational system,
with coordinates in a finite extension $E/\Q$ by Zariski's
lemma. Replace every entry by its matrix of multiplication
on $E$ over $\Q$. This preserves every product, sum and unit,
so it gives a rational solution at a possibly larger size.
For the sharper dimension statement, if a solution with a
five-site catalyst over $K$ is supplied, reduce its sites to
minimal supports. The polynomial equations at these dimensions
have a complex solution by the same closed-point argument,
without any dimension increase. The recovery then gives a
complex matrix solution of size at most the smaller of the
last two given auxiliary ranks. Theorem~\ref{un14:dprm}
provides an integral matrix solution of exactly this size.
Thus we have a rational returned pair satisfying the required
bound and it extends to $K$. The degeneration and the interpolation
were already rational.

Finally, a computable bound on the necessary local dimensions
would reduce the enumeration test to a finite decision procedure
on this family. This contradicts its recursive-enumerability
completeness. For a fixed tuple of auxiliary dimensions it is
enough to work over $\C$ in this contradiction. The same
conclusion holds for a purported bound over another
characteristic-zero field, since a solution at those dimensions
there implies a complex solution at the same dimensions by
the polynomial closed-point argument.
\end{proof}

The arithmetic parameter also controls the size of a smallest auxiliary.

\begin{cor}[Arithmetic formula for the least dimension]\label{ca14:size}
Given the polynomial $G$ of Theorem~\ref{un14:dprm}, the
construction applied to its system has the following minimum
over all successful five-site catalysts.
\[
 \min_Y\max_i \rk_i Y
  =\min_Y\rk_4Y=\min_Y\rk_5Y
  =\min_{\substack{a_1,\ldots,a_l\in\Z_{>0}\\
                G(t,a_1,\ldots,a_l)=0}}\ \prod_{\nu=1}^l a_\nu .
\]
The minimum of an empty set is infinity. The assertion holds
over every characteristic-zero field. In particular a fixed
format can have least catalyst dimension exactly $t$ at every
positive integer $t$.
\end{cor}
\begin{proof}
The least nonempty sum in Theorem~\ref{un14:dprm} equals the
least summand. The dimension comparison in
Proposition~\ref{ca14:compile} and the integral realization
at that size prove all three equalities. The changes of bases,
padding and scalings have inverses on the relevant supports,
so they do not change the admissible catalysts. For the last
claim take $G(t,a)=a-t$ with a single variable.
\end{proof}

Even one binary decision about this minimum can retain the difficulty of the original arithmetic problem.

\begin{cor}[A one-bit question]\label{ca14:bit}
For this fixed family let $b(t)$ be the smallest positive integer
$r$ with
\[
        S\bp Y\ord D_5(r)\bp T(t)\bp Y
\]
for some finite nonzero $Y$. Then $b(t)\in\{1,2\}$ and there
is no algorithm computing $b(t)$ for all nonnegative integer
$t$. All normalized asymptotic costs
$\lim_{n\to\infty}n^{-1}\log b_n(t)$ are zero, where $b_n(t)$
is the corresponding cost for the pair of $n$th powers.
The feasible set of real $t\ge0$ for $b(t)=1$, with complex
maps and auxiliary tensors, is not semialgebraic.
\end{cor}
\begin{proof}
Take $n=1$ in \eqref{ca14:price} for the upper bound two.
Theorem~\ref{ca14:main} identifies the instances where one works.
The same inequality bounds $b_n(t)$ between $1$ and $n+1$,
proving the limit. A semialgebraic subset of the real line is
a finite union of intervals and points, hence its nonnegative
integer points are eventually all or eventually absent. Neither
alternative is possible for the complete set above.
\end{proof}

The finite equation test and the obstruction concern the exact
boundary of stochastic conversion. The obstruction is present
even when the maps are ordinary and all admissible catalysts are
allowed. Any classification by a terminating algorithm on all
ordinary rational inputs is therefore excluded. This does not
preclude a structural criterion with a noncomputable parameter.
It also does not resolve the remaining integer threshold for a
GHZ source in Theorem~\mbox{16.1~\cite{companion5}}. The source of the family
here carries repeated labels coupled to matrix slices. Finally
\eqref{ca14:price} shows exactly what is lost by retaining only
the truth of the non-strict spectral inequalities. It does not
claim that all individual spectral values are identical on
different inputs.

\subsection{The same dimension obstruction at every common power}
The construction also separates catalytic conversion from the
common-power criterion of Chen and collaborators
\cite[Theorem~10 and conclusions]{ex12:cat}. Their implication
from a successful common power to a successful finite return is
consistent with a sharp failure of the converse. We will keep
the number of sites fixed and group corresponding sites of
different copies.

\begin{thm}[Common powers do not lower the auxiliary dimension]
\label{ca14:powers}
For the tensors of Proposition~\ref{ca14:compile} over $\C$ let
$p_*$ be the least positive matrix solution size, or infinity
in the absence of a solution. For every $n\ge1$,
\[
 \min_{Y\ne0}
 \left\{\max_i\rk_iY:
 \pow{T_N}n\bp Y\ord\pow{T_M}n\bp Y\right\}=p_* .
\]
Each successful $Y$ has both $\rk_4Y$ and $\rk_5Y$ at least
$p_*$. A returned pair of rank $p_*$ works at every length
if the minimum is finite. These conclusions hold in
characteristic zero for the arithmetic family with the minimum
in Corollary~\ref{ca14:size}.
\end{thm}
\begin{proof}
A successful pair can be reused on each fresh input, by local
composition and leaving the earlier outputs intact. We prove
the opposite inequality without assuming anything about the
form of $Y$.

Repeat the proof of Lemma~\ref{ca14:recover} through
\eqref{ca14:marker} with labels the words $\alpha$ of length
$n$. The marker at $\alpha$ is now
$v_\alpha=\bigotimes_s v_{\alpha_s}$. Distinct words have
different projective lines, so the same off-diagonal argument
for \eqref{ca14:pairs} works. These vectors span the full
marker space $(\C^2)^{\otimes n}$. The two matrix labels are
$M_\alpha=\bigotimes_s M_{\alpha_s}$ and
$N_\alpha=\bigotimes_s N_{\alpha_s}$ of common rank
$r_\alpha=\prod_s r_{\alpha_s}$. In particular
\eqref{ca14:spaces} and its rank equalities are valid for
the new permutation on words and sectors. Choose a sector
$j$ minimizing $n_j$ as before. Fix a label $o$ with $r_o=1$.
Consider just the starting words
$\alpha(i)=(i,o,\ldots,o)$.

After any positive number $u$ of steps the output word, as a
function of $i$, is either constant or varies in just one
position where its value is $i$. Indeed apply $F^u$ on the
two-dimensional subspace
$\C^2\otimes v_o^{\otimes(n-1)}\otimes w$ with fixed
$0\ne w\in H_{3j}$ and contract on the auxiliary factor as
in Lemma~\ref{ca14:recover}, avoiding zero on the specified
vectors. A rank-one map gives the constant case. A rank-two
map gives distinct decomposable lines on a projective line.
Two such products differing on at least two positions cannot
have a third decomposable line in their span. Across a cut
isolating one differing position the two corresponding vectors
are independent on both sides, so a combination with both
coefficients nonzero has matrix rank two. Therefore the line
varies in a single position. The projective map at this
position permutes the original marker lines, hence fixes them
by construction. This proves the assertion.

Take the first $u>0$ for which the output word is not constant,
which exists by finiteness of the permutation. The intermediate
words are the same for every $i$. Starting with $i=o$ in the
rank equalities and using minimality of $n_j$ proves that every
intermediate word has rank one and so does the final word for
$i=o$. Thus the fixed slots of the final word all have rank
one, and for arbitrary $i$ its rank is $r_i$. The final sector
has maximum matrix rank $n_j$ in each case. Choose a common
matrix of rank $n_j$ attaining all these final ranks, exactly
as in the open-set argument of the lemma. Composing the matrix
maps for $u$ steps gives a common input factor of rank $n_j$
beside $M_i$. This factor incorporates both the $n-1$ fixed
initial slots and all intermediate inputs. The final fixed
slots and the preceding outputs have rank one, so the remaining
output matrix beside $N_i$ has rank $n_j$ as well. The variable
output position is independent of $i$ and can be permuted to
the front. Factoring the common input gives \eqref{ca14:sim}
for the original single-copy labels with $p=n_j$.

The recovery in Proposition~\ref{ca14:compile} now gives a
solution of size at most $\min(\rk_4Y,\rk_5Y)$. The passage
to characteristic-zero fields for the arithmetic systems is
the same closed-point and integral realization argument as
in the proof of Theorem~\ref{ca14:main}.
\end{proof}

We separate the effect of returning an auxiliary from that of taking a common power.

\begin{cor}[Catalytic activation with all common powers excluded]
\label{ca14:activation}
There is a fixed-format positive integer family as in
Theorem~\ref{ca14:main} for which the common-power test fails
for \emph{every} parameter, whereas catalytic success is
recursively enumerable complete. In particular the converse to
the implication from SMLOCC to SELOCC fails for complex pure
states.
\end{cor}
\begin{proof}
Replace the Diophantine polynomial $G(t,a)$ for an RE-complete
set by $G(t,a)^2+(b-2)^2$ in one further positive integer
variable $b$. The set of successful parameters is unchanged.
All products of coordinates at positive integral solutions
are even. Hence every finite minimum in
Corollary~\ref{ca14:size} is at least two. By
Theorem~\ref{ca14:powers}, a one-dimensional auxiliary fails at
every common power. Padding and invertible local changes do
not affect this conclusion. As a small instance independent
of undecidability, $G(t,a)=a-t$ at $t=2$ gives a pair of rank
two that works, with no successful unassisted common power.
\end{proof}

Two Pauli matrices exhibit the separation in a small format.

\begin{ex}[A separation using two Pauli matrices]\label{ca14:pauli}
There is an example with source format $(13,13,2,7,7)$ and
target format $(13,13,2,3,3)$. A rank-two pair works and no
unassisted common power works. The use of Pauli matrices for a
pair witness is already announced in \cite{un14:Astra}. Here
the additional assertion excludes every common power.
\end{ex}
\begin{proof}
Take two variables $X,Y$, the four initial labels and the
three variable labels per variable of
Proposition~\ref{ca14:compile}. For each of $L=X,Y,X+Y$ add
a label with input
\[
  a_1(b_1+w_L^*)+(a_3+u_L)(b_3+v_L^*)
                        +(a_2+c_La_1+u'_L)b_2 ,
   \qquad (c_X,c_Y,c_{X+Y})=(1,1,2),
\]
and output $I_3$. The subscripts $X+Y$ denote the sums of the
corresponding basis vectors. Each new matrix has rank three,
since its distinguished block is $I_3+c_L E_{12}$. The same
normalization and multiplication as in \eqref{ca14:mul} give
the correction $E_{12}\otimes(c_L I-L^2)$, so the required
equations are precisely
\[
                 X^2=Y^2=I,\qquad XY+YX=0.
\]
The swap and the diagonal matrix with entries $1,-1$ satisfy
them in dimension two, whereas for scalars they would force
$2XY=0$ with both factors invertible. The argument of
Theorem~\ref{ca14:powers} applies unchanged to these three
labels, since the proof used only the matching ranks to recover
the simultaneous equations before normalization.

For explicit markers take the lines of $(1,s)^t$ for
$s=0,1,\ldots,11,16$ in the order of the labels just given.
Any complex projectivity permuting these points is real since
three distinct real images determine it. On the real projective
line it preserves or reverses circular order. The cross ratios
$(a-c)(b-d)/((a-d)(b-c))$ of cyclically consecutive quadruples
are unchanged by reversal. They are $4/3$ for starting positions
zero through eight, followed by
$12/7,33/25,33/32,15/7$. Thus a permutation must fix each of
the last four quadruples as an unoriented path. A nonidentity
rotation fixes none and a reflection on a cycle of odd length
fixes at most one such path, by its middle edge. This proves
the required rigidity without a numerical search.
\end{proof}

\section{Integral return, simultaneous prices and multiplicative orders}
\label{lo14:sec}
The preceding hardness result is about a single exact conversion.
We now keep the integral lattices as well. Can the entire family of
local inequalities, together with exact tests at all congruence
levels, decide that question? The order of the quantifiers again
matters. In the opposite direction, imposing a fixed auxiliary
dimension on the concrete tensor of Theorem~\ref{da14:clock}
recovers a classical arithmetic invariant exactly.

\subsection{All local tests can hold on an undecidable family}
Let $D_k(1)$ denote a single product label and let $E_p$ be a
pair on the last two sites. On any placement at distinct points
write $w=W(\mathcal S)$ for the width of the placement $\mathcal S$ and $b$ for the distance between the two endpoints.

\begin{thm}\label{lo14:hard}
One can choose the five-site family of Theorem~\ref{ca14:main}
with the following further properties for every positive $t$.
\begin{enumerate}
\item For every $p\ge1$ there is an integral restriction
\[
        S\bp E_p\ \ord\ (T(t)\bp E_p)\oplus D_5(1).
\]
The last label can be omitted modulo $p$ when $p\ge2$.
\item All inequalities $\Pi(S)\le\Pi(T(t))$ hold, for every
geometric and every finite-place price with the planar rules,
including $\Pi(E_p)=b\log p$, on every placement at distinct
sites, at every scale.
\item Exact conversion with unrestricted finite return over
characteristic zero is still RE-complete as a function of $t$.
On yes instances one fixed pair works integrally at every modulus.
On no instances there is no bounded set of auxiliary formats
which suffices modulo infinitely many distinct primes.
\end{enumerate}
For the last assertion the auxiliary must be nonzero over the
residue field. No condition on its factorization is imposed.
\end{thm}
\begin{proof}
Use the matrix equations in the proof of Theorem~\ref{un14:main},
including the central idempotent. Write all of them as additions
and products with integer coefficients, keeping the final
commutator equation as a linear relation between named products.
Apply Proposition~\ref{ca14:compile}. The marker vectors can be
taken primitive integral. In size $p$ use the integral trial
assignment of Theorem~\ref{un14:main}. In the explicit forward
maps of Proposition~\ref{ca14:compile} every target label is
then obtained correctly except for the one linear relation.
Its error is the product of the two corresponding label vectors,
its marker, and the matrix $E_{12}\otimes(\pm p P)$, where $P$
selects the last coordinate. This is a single integral product
tensor divisible by $p$. One extra label corrects it. This also
proves the modular assertion without any division.

We give the detail ensuring positivity is compatible with
integrality. At the exceptional label of the parameter use the
two coordinate covectors, an integral marker covector taking
value one on the primitive marker, and the last two covectors
$(1,0,1)$ and $(0,-1,1)^t$ from the proof of
Theorem~\ref{ca14:main}, extended by zero. All are primitive.
Their product is positive on the constant source and its
direction. At the target choose independently a primitive
coordinate product with positive value, changing sign if
necessary. In each basis complete the chosen first covector and
add a sufficiently large multiple of it to each other row,
as in Theorem~\ref{un14:main}. These changes are unimodular.
Padding and the inverse maps are integral too. The trial and
exact restrictions therefore survive the changes.

For a price in the statement the first restriction and the
direct sum rule give
\[
 \Pi(S)+b\log p
 \le w\log\!\left(\exp((\Pi(T(t))+b\log p)/w)+1\right).
\]
Subtract $b\log p$ and let $p$ tend to infinity.
This proves all comparisons pointwise. The proof does not use a
global adelic inequality.

The exact solution criterion remains that of
Proposition~\ref{ca14:compile}, since the trace argument excludes
$\ker J$ in characteristic zero. Every positive instance has
integral witnesses. For the last assertion fix a format and
one coordinate of the catalyst which is nonzero modulo the given
prime. Adjoin a variable for its inverse to the system of
conversion equations. If the system has no complex solution,
the integer certificate in Corollary~\ref{un14:order} excludes
all but finitely many primes. Take the union over the finitely
many coordinates and formats. This also shows why the modular
witnesses of dimension $p$ do not give a characteristic-zero
solution. The dummy length two imposed in
Theorem~\ref{un14:main} also excludes every scalar solution.
By Theorem~\ref{ca14:powers}, this very family has no
unassisted conversion at any common power.
\end{proof}

These are failures of sufficiency of price inequalities. They
apply even if we retain all the indicated inequalities at once.
They do not imply that the arrays have equal prices or that
the real numbers giving the prices can be calculated effectively.

\subsection{The exact cost of increasing local precision}
For a commutative ring $R$ and a unit $z$, use the entries of
$P_z$ from Theorem~\ref{da14:clock} in $R$. Let $m_R(z)$ be
the least positive rank of the pair producing $T_z$ from
$D_3(32)$ with exact return, with value infinity if no rank works.

\begin{thm}[Orders as minimal auxiliary dimensions]\label{lo14:orders}
For any commutative local ring or finite product of such rings,
\[
  T_z\bp E_p\ord D_3(32)\bp E_p
      \quad\Longleftrightarrow\quad z^p=1\ \text{in }R.
\]
In particular $m_R(z)$ is the multiplicative order of $z$.
Let $\mathcal O$ be a discrete valuation ring of characteristic
zero with finite residue field of characteristic $\ell$,
uniformizer $\pi$, normalized valuation $v$, and $e=v(\ell)$.
For $z\in\mathcal O^\times$ write $m_k=m_{\mathcal O/\pi^k}(z)$.
If $k_0>e/(\ell-1)$, $b=m_{k_0}$, and $a=v(z^b-1)$, then
for every $k\ge k_0$,
\[
       m_k=b\,\ell^{\max(0,\lceil(k-a)/e\rceil)} ,
\]
where the exponent is zero when $a=\infty$.
\end{thm}
\begin{proof}
By Lemma~\ref{un14:local} we need exactly a completion with
vanishing Schur complement. The displayed equations for $U,V$
in Theorem~\ref{da14:clock} use no division other than by $z$.
The equations $XM=YP=I$ make the two determinants units.
Thus $\det(XY)=z^p\det(YX)$ forces $z^p=1$ in $R$.
Conversely the same clock and cyclic permutation matrices
have unit entries at their nonzero positions and work exactly
if $z^p=1$. The local statements combine componentwise.

Every success at level $k$ has rank a multiple of $b$.
If $a<\infty$, put $u=z^b-1$. For a positive integer $c$ prime
to $\ell$, the linear term of $(1+u)^c-1$ has valuation $a$,
and every higher term has valuation at least $2a$. For exponent
$\ell$ the linear term has valuation $e+a$, the terms of degrees
two through $\ell-1$ have valuation at least $e+2a$ and
the last has valuation $\ell a>e+a$. Iteration yields
$v(z^{bc\ell^j}-1)=a+ej$. Minimizing the positive multiplier
of $b$ gives the formula. The case $z^b=1$ follows by reduction.
\end{proof}

For a unit at every prime dividing an ideal $\mathfrak a$ of a
number field the least dimension modulo $\mathfrak a$ is the
least common multiple of these prime-power orders, by the
Chinese remainder theorem. A nontorsion unit therefore gives
success modulo every nonzero proper ideal and failure over the
number field. For instance $1+\sqrt2$ has inverse $\sqrt2-1$
and has real absolute value greater than one. Its necessary
dimensions are unbounded even along the powers of one prime.
At a fixed prime these are congruence statements. Exact return
over the completion still requires $z^p=1$ for one finite $p$.

For an odd prime $\ell$, take $z=2$ over $\Z_\ell$ and
$k_0=1$. Then
\[
 m_2=m_1\quad\Longleftrightarrow\quad
        2^{\ell-1}\equiv1\pmod{\ell^2}.
\]
Indeed $m_1$ divides $\ell-1$ and their quotient is prime to
$\ell$. The same linear-term argument gives equal valuations
for $2^{m_1}-1$ and $2^{\ell-1}-1$. Thus the classical Wieferich
condition of \cite{lo14:CDP} is exactly the failure of the
minimal pair rank to increase at the second level. This is an
interpretation of a known congruence. It gives neither a new
prime nor a distribution theorem for such primes.

\section{Additivity forced by a site outside the catalyst}\label{wa14:sec}

In Corollary~\mbox{16.5~\cite{companion5}} the two bounds differ by $t-1$ for
$t$ labelled single excitations and an intermediate number of
participating sites. We close this gap. A single site excluded from
the catalyst can force a separate extra diagonal term for every
label. When all sites may participate one extra term pays for
all labels together. The argument also works for different target
tensors in the same protocol.

Use ordinary tensor restriction over $\C$ and the convention that
a finite nonzero tensor must be returned exactly. For an $h$-site
target $X$ let $c_M(X)$ denote the least diagonal size when only
sites in $M\subseteq\{1,\ldots,h\}$ may be active in the auxiliary
tensor. Thus $c_m(X)$ from Section~\mbox{16.4~\cite{companion5}} is the minimum of
$c_M(X)$ over the sets of size $m$. A catalyst has rank one at
each of the remaining sites and can be taken to be a unit there.
We use the categorical distinction between the sites only through
this restriction on the allowed auxiliary objects.

\subsection{Testing all contractions at once}
The proof of Theorem~\mbox{16.4~\cite{companion5}} selected one functional on a
site outside the catalyst. Here we retain a whole linear space of
functionals. The zero sets of linear forms on that space determine
how many source labels must survive. The following elementary
inequality is the step that recovers the missing $t-1$.

\begin{lem}[Counting linear forms with a strict excess]\label{wa14:forms}
Let $U$ be a finite-dimensional vector space over an infinite field.
Let $\ell_1,\ldots,\ell_N$ and $z_1,\ldots,z_t$ be linear forms on
$U$, with no $z_i$ zero. Let $d_i$ be nonnegative integers and
$B\subseteq\{1,\ldots,t\}$. Suppose that for every $u\in U$,
\[
 \#\{j:\ell_j(u)\ne0\}
 \ \ge\ \sum_{i:z_i(u)\ne0}d_i+
          \mathbf 1_{\{\exists i\in B:\ z_i(u)\ne0\}} .
\]
Then
\[
               N\ \ge\ \sum_i d_i+
                 \dim\operatorname{span}\{z_i:i\in B\}.
\]
\end{lem}
\begin{proof}
Discard any zero $\ell_j$. Induct on $\dim U$. Write $b$ for the
dimension on the right. A vector avoiding all the finitely many
proper kernels exists since the field is infinite. Its inequality
proves the assertion for $b=0$ and gives $N>\sum_i d_i$ when
$b>0$. This also handles dimension zero.

For $b>0$ group the nonzero forms by proportionality. Some class
contains $p$ of the $\ell_j$ and has total weight $q$ from the
$z_i$ with $p>q$, since the sum of all differences is positive.
Restrict to the kernel of a representative of this class. Exactly
these $p$ forms disappear and exactly weight $q$ is deleted.
Delete the corresponding indices also from $B$. The remaining
inequalities are the original ones on that hyperplane. The
restriction map on dual spaces has a one-dimensional kernel, so
the new marked span has dimension at least $b-1$. Induction gives
$N-p\ge\sum_i d_i-q+b-1$. Now $p-q\ge1$ by integrality.
\end{proof}

\subsection{A direct sum with a record outside the participating sites}
Suppose $A_1,\ldots,A_t$ are nonzero tensors on the $m\ge2$ sites
of $M$, each placed in its own summand of the local space at each
site. At one common site $j\in M$ assume
\[
 d_i=\rk_j A_i=\widetilde{\operatorname R}(A_i)
       \qquad(1\le i\le t),
\]
where the tilde denotes ordinary asymptotic rank. Put
$B=\{i:\operatorname R(A_i)>d_i\}$. A mark $i\in B$ means that
the local rank gives the correct exponential cost but fails to give
the exact size.

\begin{lem}\label{wa14:active}
For every nonempty index set $I$ the unrestricted catalytic cost on
the $m$ sites is
\[
 c_m\left(\bigoplus_{i\in I} A_i\right)
       = \sum_{i\in I}d_i+\mathbf 1_{\{I\cap B\ne\varnothing\}}.
\]
The same value holds for the common-power test.
\end{lem}
\begin{proof}
The rank at $j$ is the sum of the $d_i$. This is also the
asymptotic rank. Indeed for $\epsilon>0$ all powers of each $A_i$
of length $l\ge0$ have rank at most
$C_i(d_i+\epsilon)^l$ for some $C_i\ge1$. Expand the $n$th power
of the direct sum into words, reorder equal types together and
use submultiplicativity. The resulting bound is
$(\prod_{i\in I} C_i)(\sum_{i\in I}(d_i+\epsilon))^n$.
Take $n$th roots and let $\epsilon$ go to zero.

Ordinary rank equals the rank at $j$ precisely when the space of
slices there is spanned by product vectors. For the direct sum the
slice space is the sum of the component spaces in disjoint local
blocks. Projecting each other site onto the $i$th block maps a
product vector to a product vector or zero. Thus spanning implies
spanning in every component, and taking the union of component
bases proves the converse. Apply Theorem~\mbox{16.1~\cite{companion5}}.
\end{proof}

An extra site can record the active summand. Its labels impose a cost of their own.

\begin{thm}[Exact cost of an independent record]\label{wa14:record}
Append a site outside $M$, with nonzero vectors $v_i$ there,
and take
\[
                          X=\sum_i v_i\otimes A_i .
\]
One has
\[
 c_M(X)\ \ge\ \sum_i d_i+
                       \dim\operatorname{span}\{v_i:i\in B\}.
\]
If the distinct lines among the marked $v_i$ are linearly
independent, equality holds. In particular for independent records
the exact answer is $\sum_i c_m(A_i)$. It stays the same if any
number of further sites outside $M$ are used, each carrying an
arbitrary prescribed nonzero vector for each index $i$, provided
the first record is independent on the marked indices.
\end{thm}
\begin{proof}
Let $Y$ be a successful catalyst and let $r$ be the source size.
At the added site the restriction gives vectors $w_l$, one for
each of the $r$ labels. On $U$ equal to the dual of that site's
output let $\ell_l(u)=u(w_l)$ and $z_i(u)=u(v_i)$. Contracting
there leaves at most $\#\{l:\ell_l(u)\ne0\}$ diagonal terms at
the participating sites, still with $Y$ returned. Indeed each
surviving scalar can be absorbed into the map at one participating
site separately for that label. The target is the direct sum over
$z_i(u)\ne0$, up to nonzero block scalings. By
Lemma~\ref{wa14:active} its threshold gives exactly the hypothesis
of Lemma~\ref{wa14:forms}. The case of no surviving target gives
the trivial inequality. This proves the lower bound.

For the upper bound group marked indices with proportional records.
For one such group use Lemma~\ref{wa14:active} on its direct sum,
put the common vector at the added site and absorb the nonzero
scalings into the output blocks. Each unmarked tensor is available
from $d_i$ labels with its own record. These protocols can be
combined by taking as a common catalyst the product of their
catalysts. Each protocol uses its own factor and acts by the
identity on all others. On disjoint sets of source labels choose
the corresponding local maps and sum their images. Every summand
has the same auxiliary factor, so it is returned exactly. This
costs $\sum_i d_i$ plus the number of marked lines, which is the
lower bound under the independence assumption.

When the marked vectors themselves are independent we used separate
protocols for every index. Each extra site can thus output the
specified vector for the index of its source label. Conversely
contracting the extra sites by functionals nonzero on every one
of their finitely many vectors recovers the previous lower bound.
\end{proof}

For example, one may mark independently a list of complex matrix
pencils satisfying the common-site hypothesis, or a list of different
tensor powers of single excitations on the same sites. Theorems
\mbox{16.1~\cite{companion5}} and~\ref{wa14:record} distinguish the exact cost
of all these tasks with one shared protocol from the cost after
discarding the extra site by a functional nonzero on all records.
The difference for independent records is $|B|-1$ when $B$ is
nonempty. The source has the same labels at all sites. Only the
location of the returned tensor is restricted.

\subsection{Successive substitutions retaining the final record}
We formulate the argument for general direct summands. It includes
powers which can vary from one summand to the next. Let the $k\ge1$
sites outside $M$ be ordered. For $i=1,\ldots,t$ let
$P_{i,k},\ldots,P_{i,0}=A_i$ be tensors, the first on all sites
and each next one on the remaining sites. At each step from $l$
to $l-1$ choose a nonzero vector $e_{i,l}$ in the local support
of the site to be removed. Let the dimension of this support be
$b_{i,l}$. Make the following assumption. Every contraction on
this site by a functional taking value one on $e_{i,l}$ is
equivalent to $P_{i,l-1}$ by local invertible changes at the
remaining sites. Equivalence is allowed on minimal local supports.
As before take disjoint local summands, and suppose the $A_i$
satisfy the hypotheses of Lemma~\ref{wa14:active}.

\begin{thm}[Substitution with independent final records]\label{wa14:subs}
With the notation above,
\[
 c_M\left(\bigoplus_i P_{i,k}\right)
 \ \ge\ \sum_{i=1}^t
    \left(\sum_{l=1}^k (b_{i,l}-1)+d_i+\mathbf 1_{\{i\in B\}}\right).
\]
If every individual summand admits a protocol at its indicated
size, equality holds, even with a single common returned tensor.
\end{thm}
\begin{proof}
Consider a successful protocol at a step $l$. Work on the local
output support at the next site to be removed. It is the direct
sum of the component supports, since the other sites have disjoint
blocks and permit independent contractions. Its source label
images span it, as the auxiliary at this site has dimension one.
Choose $L_l=\sum_i(b_{i,l}-1)$ of those images giving a basis
modulo the span of the $e_{i,l}$. They form a basis of the full
support together with the $e_{i,l}$.

For $l>1$ use the functional vanishing on those $L_l$ vectors and
equal to one on each $e_{i,l}$. At most $r-L_l$ labels remain
from a current size $r$. The local changes in the hypothesis can
be made separately on each output block, and leave $Y$ unchanged.
Thus the next task is available from these remaining labels.
Repeat until $l=1$.

At this last site prescribe arbitrary values $z_i$ on $e_{i,1}$
and zero on the selected $L_1$ images. Each of the other label
evaluations is a linear form in $z\in\C^t$. For any $z$ project
all remaining outputs to the blocks with $z_i\ne0$. This removes
any contributions from zero coordinates, including possible
nonzero contractions on the complementary basis vectors there.
In each surviving block divide the functional by $z_i$ and use
the hypothesis, absorbing the scalar into one site. The resulting
target is the direct sum of the $A_i$ with $z_i\ne0$, with $Y$
returned. Lemmas~\ref{wa14:active} and~\ref{wa14:forms} now
force at least $\sum_i d_i+|B|$ labels beyond the $L_1$ selected
ones, since the coordinate forms are independent. Adding all
previous losses gives the inequality. The product of individual
catalysts and disjoint source label sets, exactly as in
Theorem~\ref{wa14:record}, prove the last assertion.
\end{proof}

Allowing a subset of sites to share the auxiliary interpolates between extreme costs.

\begin{cor}[All intermediate budgets for labelled excitations]\label{wa14:sum}
For $X_{h,t}=D_h(t)\bp W_h$, $h\ge3$ and $t\ge1$, the full
answer is
\[
 \boxed{\quad c_m(X_{h,t})=
 \begin{cases}
 ht,&0\le m\le2,\\
 (h-m+3)t,&3\le m<h,\\
 2t+1,&m=h .
 \end{cases} \quad}
\]
In particular the last participating site saves $2t-1$ terms
when $h\ge4$. For $h=3$ it saves $t-1$.
\end{cor}
\begin{proof}
The outer ranges are Corollary~\mbox{16.5~\cite{companion5}}. In the middle
range apply Theorem~\ref{wa14:subs} with $k=h-m$. At each step
the distinguished vector is the vacuum, the local dimension
is two and the contracted tensor is the next single excitation
plus a scalar multiple of the vacuum word. Subtract this scalar
times the vacuum vector from the excited basis vector at one
remaining site to undo the change. On the $m$ active sites
$d_i=2$ and every index is marked, since
$\operatorname R(W_m)=m>2$. The lower bound is therefore
$(k+3)t$. Theorem~\mbox{16.4~\cite{companion5}} realizes $k+3$ for each
component and the equality clause applies. Permutation symmetry
makes the answer depend only on $m$.
\end{proof}

For $h=10$ and $t=8$ the minimum drops from $80$ terms with a
pair to $32$ if nine sites may participate, then to $17$ when
all ten may participate. The previous interval for nine sites
was $25$ through $32$.

\begin{cor}[Mixed powers]\label{wa14:powers}
Let $P=\bigoplus_{i=1}^t\pow{W_h}{n_i}$ with $n_i\ge1$,
$D_i=2^{n_i}$ and $h\ge3$. For $2\le m<h$,
\[
 c_m(P)\ \ge\
   \sum_{i=1}^t\left((h-m)(D_i-1)+D_i+
                                  \mathbf 1_{\{m\ge3\}}\right).
\]
At $m=h$ one has $c_h(P)=1+\sum_i D_i$. For $m=2$ the lower
bound is exact if all $n_i\le2$, and is also the ordinary rank
in that case.
\end{cor}
\begin{proof}
At a removed site take the all-zero vector. The contraction
property is the invertible nilpotent correction in
Theorem~\mbox{16.4~\cite{companion5}}. All local dimensions at each step are
$D_i$. The remaining tensor on $m$ sites has asymptotic rank
$D_i$ by Corollary~\mbox{16.3~\cite{companion5}} for $m\ge3$ and by matrix
rank for $m=2$. Precisely the former are marked. This proves
the lower bound by Theorem~\ref{wa14:subs} and the unrestricted
formula by Lemma~\ref{wa14:active} applied to the original
summands. At $m=2$ the indicated costs for $n_i=1,2$ are $h$
and $3h-2$, respectively. The first is the ordinary rank of
$W_h$ and the second is the ordinary rank of its square by
\cite[Theorem~8 and its two-copy case]{ex12:cat}. Taking the
union of the rank decompositions proves the last claim.
\end{proof}

The proof uses exact restrictions and homogeneous linear tests.
It does not imply additivity for arbitrary direct sums of tensors.
For intermediate participation in higher powers the inequality
in Corollary~\ref{wa14:powers} can still leave a gap.

\subsection{Cancellation at the Alder--Strassen bound}
We now treat an edge-supported catalyst at a classical rank
threshold. The Alder--Strassen lower bound \cite{wa14:ASpaper} is a
fundamental result on multiplication. The ordinary equality case
for local algebras was studied by B\"uchi and Clausen
\cite{wa14:BC}, and Bl\"aser \cite{wa14:Bl} classified the
ordinary minimum-rank algebras in full generality. For the
commutative local case and the application to three copies of
$W_3$ see Zuiddam \cite[Theorems~12--15]{wa14:Zu}.
We ask whether allowing a returned matrix can create new equality
cases. For products of split local algebras the answer is negative.
The argument must handle matrix blocks of arbitrary size in place
of the rank-one summands in an ordinary multiplication algorithm.

Let $A=\prod_{\alpha=1}^t A_\alpha$ be a product of finite-dimensional
associative unital algebras over an infinite field $K$. Suppose each
$A_\alpha=K1_\alpha\oplus J_\alpha$, with $J_\alpha$ a nilpotent
two-sided ideal. Thus each factor is local and split. Put
$d=\dim_K A$ and $J=\prod_\alpha J_\alpha$. Write
$M_A\in A^*\otimes A^*\otimes A$ for multiplication, with the
first input at the site outside the returned pair $E_p$ of rank
$p$. In particular this setting applies to every finite-dimensional
commutative algebra over $\C$, by the local decomposition of
Artinian rings.

\begin{thm}[The minimum survives all finite returned matrices]\label{wa14:AS}
If $M_A\bp E_p\ord D_3(r)\bp E_p$, then $r\ge2d-t$.
The following are equivalent.
\begin{enumerate}
\item Equality can be attained for some $p\ge1$.
\item $\operatorname R_K(M_A)=2d-t$.
\item In every local factor $L$ with radical $I$ there are elements
$u_1,\ldots,u_s,z_1,\ldots,z_b$ representing a basis of
$I/I^2$ and satisfying
\[
 u_i I=u_i^2 L\ne0,\qquad u_i u_j=0\ (i\ne j),
 \qquad z_l I=0 .
\]
\end{enumerate}
For a commutative factor the last condition on the whole basis
can equivalently be replaced by the existence of representatives
of a basis of $I/I^2$ whose pairwise products at distinct indices
are zero.
\end{thm}

\begin{proof}
Set $H=K^p$, $E=A\otimes H$ and
$N(a)=L_a\otimes 1_H$ for left multiplication $L_a$. In the
assumed restriction, contracting the first input by $a$ gives
\begin{equation}\label{wa14:alg}
                 N(a)=\sum_{l=1}^r f_l(a) C_l,
           \qquad \rk C_l\le p.
\end{equation}
Here $f_l$ records the first-site image of the $l$th label and
the other two sites transform a rank-$p$ matrix on each label.
The forms span $A^*$ since $L_a(1)=a$. Choose $d-t$ of them
restricting to a basis of $J^*$ and order these first.
There is a unit $a_0\in1+J$ annihilated by the chosen forms,
since their values on the radical can be prescribed arbitrarily.
The remaining terms must give rank $dp$ at $a_0$, hence at
least $d$ terms remain. This proves the lower bound.

Assume equality. Replace $a$ by $a_0 a$ in \eqref{wa14:alg}
and multiply on the left by $N(a_0)^{-1}$. The left side
returns to $N(a)$ and the chosen forms are still a basis on
$J$, now vanishing at $1$. The remaining $d$ matrices with
their coefficients at $1$ sum to $1_E$. They have rank $p$
each and their images give a direct decomposition
$E=\bigoplus_{j=1}^d F_j$. They are exactly its projections
$P_j$, by uniqueness of the components of each vector.
For the basis $y_i$ of $J$ dual to the chosen forms on $J$
we therefore have
\begin{equation}\label{wa14:nil}
 N_i=N(y_i)=U_iV_i+\sum_{j\in S_i} c_{ij}P_j ,
 \quad U_i:H\to E,\quad V_i:E\to H,\quad c_{ij}\ne0 .
\end{equation}
The set $S_i$ contains precisely the nonzero coefficients.
As $N_i$ is nilpotent, $V_i|_{F_j}$ is injective for
$j\in S_i$, since a nonzero vector in its kernel would be an
eigenvector of nonzero eigenvalue. It is thus bijective, and
$U_i$ is injective if $S_i$ is nonempty, by invertibility of
$N_i-c_{ij}1_E$ on $E$. For fixed $i$ the $c_{ij}$ are distinct.
Otherwise $V_i$ has a nonzero kernel on the sum of two blocks
with the same eigenvalue, giving the same contradiction.

Fix a factor $L=A_\alpha$ with radical $I$. Write $a_i$ for the
projection of $y_i$ to $L$ and choose among the $a_i$ representatives
of a basis of $I/I^2$. In the next paragraphs use only these
indices, so $\bar a_i\ne0$ in $I/I^2$. On $E$ define
$\pi:E\to H$ by the residue at $L$ and
$\pi_1:E\to (I/I^2)\otimes H$ by the degree-one component there,
using $L=K1\oplus I$ to subtract the residue. We have
\begin{equation}\label{wa14:linear}
      \pi N_i=0,\qquad \pi_1 N_i(v)=\bar a_i\otimes\pi(v).
\end{equation}
These identities hold irrespective of the other factors.

If $S_i$ is empty, \eqref{wa14:nil} gives $\rk L_{a_i}\le1$
on $L$. Its image is then $K a_i$. For $x\in I$ an equality
$a_i x=\lambda a_i$ forces $\lambda=0$ by nilpotence. Thus
$a_i I=0$. Now let $S_i$ be nonempty and put
\[
 F=\bigoplus_{j\in S_i}F_j,\quad F'=\bigoplus_{j\notin S_i}F_j,
 \quad R=\pi U_i(H),\quad R'=\pi(F').
\]
For every $j\in S_i$ the equality
$\pi U_iV_i|_{F_j}=-c_{ij}\pi|_{F_j}$ gives $\pi(F_j)=R$.
Thus $R+R'=H$. On $F'$ the operator $N_i$ has image in
$U_i(H)\cap\ker\pi$, a space of dimension $p-\dim R$.
By \eqref{wa14:linear} its degree-one image already has
dimension $\dim R'$. Consequently all bounds are equalities,
$H=R\oplus R'$, and
\begin{equation}\label{wa14:split}
 N_i(F')=U_i(H)\cap\ker\pi,\quad
 \pi_1:N_i(F')\xrightarrow{\sim}\bar a_i\otimes R',\quad
 N_i(F'\cap\ker\pi)=0 .
\end{equation}

A useful consequence is
\begin{equation}\label{wa14:inside}
                       F\cap\ker\pi\ \subseteq\ N_i(E).
\end{equation}
Indeed given $v$ on the left take $w\in F$ obtained by dividing
its $j$th component by $c_{ij}$. Then
$N_i w=v+U_iV_i w$ and the last term lies in $U_i(H)\cap\ker\pi$.
By \eqref{wa14:split} this term belongs to $N_i(F')$.
Since the splitting $R\oplus R'$ gives
$\ker\pi=(F\cap\ker\pi)\oplus(F'\cap\ker\pi)$, we obtain
$N_i(\ker\pi)\subseteq N_i^2(E)$. Projecting to the full
factor $L\otimes H$ proves $a_i I\subseteq a_i^2 L$.
The reverse inclusion follows from $a_i\in I$.

We prove that for indices with $a_i I\ne0$ the sets $S_i$
are disjoint and each corresponding $F\cap\ker\pi$ contains
a vector with nonzero $\pi_1$. If $\dim R<p$, then for each
$j\in S_i$,
\[
      \pi_1(F_j\cap\ker\pi)=\bar a_i\otimes R'\ne0 .
\]
In fact $V_i$ maps $F_j\cap\ker\pi$ bijectively onto
$\ker(\pi U_i)$ by the identity for $\pi U_iV_i$ above.
Now use \eqref{wa14:split} and apply $\pi_1$ to
\eqref{wa14:nil} on $F_j\cap\ker\pi$. This nonzero space of
degree-one images cannot have the indicated form for two
independent $\bar a_i$.

If $R=H$, the set $S_i$ consists of exactly those $j$ with
$\pi(F_j)\ne0$, by $R'=0$. Each $\pi|_{F_j}$ for $j\in S_i$
is an isomorphism. A singleton $S_i$ would give
$F\cap\ker\pi=0$, hence $N_i(\ker\pi)=0$ and $a_i I=0$,
contrary to the indices under consideration. Take two distinct
$j,k\in S_i$ and vectors $v_j\in F_j,v_k\in F_k$ with the
same nonzero residue $w$. Then
\[
 \pi_1(v_j-v_k)=(c_{ij}^{-1}-c_{ik}^{-1})\,\bar a_i\otimes w\ne0 .
\]
Indeed $V_i v_j=-c_{ij}(\pi U_i)^{-1}w$ and likewise for $k$.
Substitution into \eqref{wa14:nil} and use of
\eqref{wa14:linear} give the formula. Another index sharing a
block would also have $R=H$ and exactly the same set of blocks.
The same difference would then belong to two disjoint
degree-one directions. This finishes the disjointness proof.

Choose a vector $v\in F\cap\ker\pi$ with $\pi_1 v\ne0$ for
one such index. For every other index $l$ with $a_l I\ne0$
we have $N_l v=0$ by disjointness and \eqref{wa14:split}
for $l$. By \eqref{wa14:inside}, $v=N_i w$ for some $w$.
The nonzero degree-one image implies $\pi w\ne0$. Contract the
$H$-factor of $w$ by a functional nonzero on $\pi w$. The
result in $L$ is a unit $b$. Projecting $N_l N_i w=0$ and
contracting gives $a_l a_i b=0$, hence $a_l a_i=0$.
Renaming the indices with nonzero $a_i I$ as $u_i$ and the
others as $z_l$ proves the third assertion.

We include the converse to explain the distinction between left
and right in the noncommutative case. In one local factor $L$
the chosen representatives generate $I$ by positive-degree
words. Indeed modulo $I^{k+1}$ the ideal $I^k$ is spanned by
words of length $k$ in representatives, and $I$ is nilpotent.
For each $u_i$, the equality $u_i I=u_i^2 L$ gives
$u_i L=K u_i+u_i^2 L$. Iterating shows that $u_i L$ is spanned
by the positive powers of $u_i$. Write $q_i$ for the greatest
exponent with $u_i^{q_i}\ne0$, so $q_i\ge2$. Then
$u_i^{q_i}I=0$ by the same equality, and $Iu_i^{q_i}=0$
by the relations on the generators. The entire radical is
spanned by the $z_l$ and the positive powers of the $u_i$,
since every word of length at least two begins either with a
$z_l$ and vanishes, or with a $u_i$.

Choose a basis $b_a$ of the span of the terminal powers
$u_i^{q_i}$. A basis of $I$ is
\[
      z_l,\qquad u_i^j\ \ (1\le j<q_i),\qquad b_a .
\]
For independence first reduce a relation modulo $I^2$ to
remove the $z_l$ and the first powers. If a lower power remains,
take the smallest exponent $j$ present for one $i$ and multiply
on the left by $u_i^{q_i-j}$, isolating a nonzero multiple of
the terminal power. This is impossible. For the right input
replace each $z_l$ by
$z'_l=z_l-\sum_i p_{il}(u_i)$, where the polynomials have no
constant term and $u_i z_l=u_i p_{il}(u_i)$. They exist since
$u_i I=u_i^2 L$ is spanned by powers of degree at least two.
The change is triangular in the indicated basis. Then
$I z'_l=0$ by the relations for the generators.

Use these two bases with the unit adjoined. One scalar product
computes the product of the two constant terms. Each $z_l,z'_l$
and each $b_a$ require only the two cross products with the
opposite constant term. For branch $i$ form the two polynomials
of degree at most $q_i-1$ with those same constant terms and
the input coefficients of $u_i,\ldots,u_i^{q_i-1}$. Their product
is recovered by interpolation from its already known value at
zero and $2(q_i-1)$ additional nonzero points. Use its coefficients
of degrees one through $q_i$ with the corresponding powers of
$u_i$, including the terminal power in the basis $b_a$. All
other mixed radical products vanish. This uses exactly
$1+2\dim I$ scalar products. Summing over factors and applying
the proved lower bound gives ordinary rank $2d-t$. Any pair
can be adjoined to this ordinary algorithm.

In a commutative factor the condition gives pairwise vanishing
for all distinct representatives. Conversely that vanishing
and generation by words imply $uI=u^2 L$ for each generator
$u$, with zero allowed. This proves the final assertion.
\end{proof}

We test how this interpolation behaves under tensor powers.

\begin{cor}[The cube and higher powers with a returned pair]\label{wa14:cube}
Over $\C$ one has
\[
 c_2(\pow{W_3}3)=16,\qquad
 c_2(\pow{W_h}n)\ \ge\ (h-1)(2^n-1)+2
                       \quad(h\ge3,\ n\ge3).
\]
For any common number $t$ of direct summands and $n\ge3$ the
second bound becomes $t(h-1)(2^n-1)+t+1$ for
$D_h(t)\bp\pow{W_h}n$.
\end{cor}
\begin{proof}
Let $A_n=\C[x_1,\ldots,x_n]/(x_1^2,\ldots,x_n^2)$. Its
multiplication tensor is locally equivalent to $\pow{W_3}n$.
For one variable pair the output with a third argument using
the coefficient of $x_1$ in the product, a nondegenerate form
giving $W_3$. Tensor these identifications. The radical has
basis the nonconstant square-free monomials. For any nonzero
$u$ in $J/J^2$ choose a nonzero coefficient at $x_i$. Then the
$n-1$ products $u x_j$ for $j\ne i$ are independent modulo
$J^3$, by reading the coefficients of $x_i x_j$. A basis with
pairwise zero products would give multiplication rank at most
one on $J/J^2$ for each of its members, impossible for $n\ge3$.
Apply Theorem~\ref{wa14:AS} to the product of $t$ copies of
$A_n$. Any pair orientation gives the same bound by symmetry.
The three-site threshold is thus at least $t(2^{n+1}-1)+1$.
For $n=3$, $t=1$ the matching ordinary upper bound is
Zuiddam's Theorem~12 \cite{wa14:Zu}.

For $h>3$ remove $h-3$ inactive sites as in
Theorem~\ref{wa14:subs}, retaining the two ends of the pair.
Each removal saves $t(2^n-1)$ labels by choosing value one
on all vacuum vectors, using the same invertible correction
as in Corollary~\ref{wa14:powers}. Adding these losses to the
three-site bound gives the formulas.
\end{proof}

\subsection{A criterion for simultaneous ramification}\label{wa14:arith}
There is a local arithmetic interpretation of the equality
criterion. Retain the integral tensor product of rings of integers
before reducing. Replacing this order by a normalization could
change the answer. The test below is geometric over the residue
field, so it also specifies what information about ramification
remains after all residue field extensions have been split.

Let $F_1,\ldots,F_r$ be number fields, $r\ge1$, let $p$ be a
rational prime and put $K=\overline{\mathbf F}_p$. Set
\[
 A_p=\left(\mathcal O_{F_1}\otimes_{\Z}\cdots\otimes_{\Z}
       \mathcal O_{F_r}\right)\otimes_{\Z} K,\quad
 d=\prod_i [F_i:\Q],\qquad
 t_p=\prod_i\left(\sum_{\mathfrak p\mid p\ {\rm in}\ F_i}
                         f_{\mathfrak p}\right),
\]
where $e_{\mathfrak p}$ and $f_{\mathfrak p}$ denote ramification
index and residue degree. Let $b_p$ be the smallest diagonal size
producing the three-site multiplication tensor of $A_p$ with a
returned pair on any edge, and $a_p$ the corresponding minimum
with any returned tensor. Work throughout with exact restriction.

\begin{thm}[A ramification test by returned matrices]\label{wa14:prime}
One has
\[
 a_p=d+\mathbf1_{\{t_p<d\}},\qquad b_p\ge2d-t_p .
\]
Equality for $b_p$ holds exactly in either of the following cases.
\begin{enumerate}
\item At most one of the fields ramifies at $p$.
\item Exactly two of the fields ramify at $p$, the prime is odd,
and every ramified prime above $p$ in those fields has index two.
\end{enumerate}
In the equality cases the same value is the ordinary rank.
\end{thm}
\begin{proof}
We recall the local calculation, starting with the factorization
of the prime and the discrete valuation rings of the number
fields, as in \cite[Chapter~3]{wa14:Milne}. The Chinese remainder
theorem decomposes each reduction into factors of the form
$\mathcal O_{F,\mathfrak p}/(\pi^e)$ for a uniformizer $\pi$.
This ring has characteristic $p$ and contains a copy of its
residue field of size $q=p^f$. Indeed each residue class has a
unique lift solving $x^q=x$. From a solution modulo $\pi^a$
one kills the error modulo $\pi^{a+1}$ by adding $x^q-x$,
since the derivative is $-1$. Uniqueness follows at each step
from the same derivative. These lifts are closed under addition
and multiplication by Frobenius. Expansion in successive powers
of $\pi$ now identifies the ring with
$\mathbf F_q[x]/(x^e)$. The coefficient field splits into $f$
copies of $K$ after scalar extension, by separability.
Consequently $A_p$ is a product of $t_p$ local algebras
\[
 L=K[x_1,\ldots,x_s]/(x_1^{e_1},\ldots,x_s^{e_s})
\]
where the list consists of the indices greater than one in a
choice of one prime from each field. The multiplicity of a tuple
is the product of its residue degrees. This proves also that
$t_p=d$ precisely when every field is unramified.

Each such local multiplication tensor is symmetric up to local
isomorphism. Pair the output with the third variable by taking
the coefficient of the top monomial $\prod_i x_i^{e_i-1}$
in their product. Complementary monomials pair perfectly, and
the resulting trilinear form is symmetric. Use the sum of these
forms on the product algebra. Thus Theorem~\ref{wa14:AS} applies
on any edge.

In one variable the generator is already a suitable basis
representative, and a field has no radical. With at least three
variables every nonzero linear class has multiplication rank at
least two from $I/I^2$ to $I^2/I^3$, where $I$ is the radical.
Use two other variables as in Corollary~\ref{wa14:cube}. This
excludes the required basis. With two variables write the two
linear classes as $\alpha x+\beta y,\gamma x+\delta y$. The
coefficient of $xy$ in their product is
$\alpha\delta+\beta\gamma$. In characteristic two this is the
determinant and cannot vanish for a basis. If the exponent of
$x$ is at least three we also need $\alpha\gamma=0$, which
together with the first vanishing forces determinant zero.
The same holds interchanging the variables. Finally when both
exponents are two and $p$ is odd, $x+y,x-y$ give a basis with
zero product in the algebra itself. Testing every tuple proves
the stated criterion.

For the unrestricted value all three local ranks of the
multiplication tensor are $d$ by the unit. We show asymptotic
rank $d$ directly over $K$. Replace each relation $x^e$ by
$\prod_{j=1}^e(x-u\lambda_j)$ with distinct constants
$\lambda_j\in K$ and a common parameter $u$. In the original
monomial bases all multiplication tables are polynomial in $u$
by division by monic polynomials. At every $u\ne0$ the resulting
algebra is split and its multiplication has rank $d$. If $B$
bounds the degrees of the table entries then interpolation at
$Bn+1$ distinct nonzero points bounds the rank of the $n$th
power at zero by $(Bn+1)d^n$. This proves the claim. If $t_p<d$
ordinary rank exceeds $d$ by the lower bound already proved.
Theorem~\mbox{15.1~\cite{companion5}} excludes unrestricted return at $d$.
At $d+1$, a sufficiently large common power works by the
interpolation estimate. The direct sum construction in the
proof of Theorem~\mbox{16.1~\cite{companion5}} uses only linear maps and
hence works over $K$ as well. If $t_p=d$, the split algebra
itself attains $d$.
\end{proof}

Two quadratic extensions illustrate the role of the field of definition of the auxiliary.

\begin{ex}[Two quadratic fields]\label{wa14:quadratic}
Take $F_1=\Q(\sqrt p)$ and $F_2=\Q(\sqrt{-p})$. Each defining
polynomial is Eisenstein at $p$, so $d=4$, $t_p=1$ and the
geometric algebra is $K[x,y]/(x^2,y^2)$. The unrestricted
minimum is five. The pair minimum and the ordinary rank are
both seven for odd $p$ and both eight for $p=2$. Only the
upper bound of eight needs further proof. In the ordered basis
$1,x,y,xy$ let the two inputs have coordinates $a_i,b_i$
for $0\le i\le3$. Compute the three products $a_i b_i$ for
$i=0,1,2$, the three products $(a_i+a_j)(b_i+b_j)$ for
$0\le i<j\le2$, and $a_0b_3,a_3b_0$. Subtracting the appropriate
diagonal products gives all three cross sums among the first
three coordinates. Together with the last two products these
determine all four output coordinates, as asserted.
\end{ex}

This arithmetic distinction uses the support allowed for the
auxiliary and the residue multiplication table. The proof uses
neither a simultaneous adelic inequality nor any estimate for
the heights of the original number fields.

\subsection{Cyclic Sylow subgroups and a prescribed returned pair}
The criterion also has a modular group-algebra consequence.
B\"uchi and Clausen \cite[\S2]{wa14:BC} already note the
ordinary obstruction for nonabelian $p$-groups in characteristic
$p$. The point here is cancellation at the minimum even if the
matrix rank is allowed to grow without bound.

\begin{cor}\label{wa14:group}
Let $P$ be a finite $p$-group and $K$ an infinite field of
characteristic $p$. Its group algebra multiplication can be
produced from $2|P|-1$ diagonal terms with a returned pair
on any chosen edge if and only if $P$ is cyclic. In that case
the pair is unnecessary. Over algebraically closed $K$, for
$G=P\times B$ with $B$ abelian of order prime to $p$, the same
equivalence holds at $2|G|-|B|$. In particular this decides
attainment of the minimum with a pair for every finite abelian
group by testing its Sylow $p$-subgroup.
\end{cor}
\begin{proof}
Set $L=K[P]$ and let $I$ be the kernel of augmentation.
It is nilpotent. Indeed a nontrivial finite $p$-group has a
central element $z$ of order $p$ by the class equation.
The quotient by $(z-1)$ is the group algebra of the quotient
by $\langle z\rangle$. By induction a power of $I$ lies in
$(z-1)$, whose $p$th power is zero by centrality and
characteristic $p$. The trivial group starts the induction.
Moreover $\{a\in L:aI=0\}$ is the line spanned by the sum
of the group elements, since $ag=a$ for all $g$ means all
coefficients are equal.

The trilinear form given by the identity coefficient of $abc$
represents multiplication after an invertible local change.
Indeed inverse elements pair nondegenerately. The form is
invariant under cyclic permutations by checking on group
elements. This allows the unassisted site to be chosen first.
If $I^2=0$ the algebra is commutative. Otherwise the last
nonzero power of $I$ lies in $I^2$ and spans the annihilator
line just described. In the equality case of
Theorem~\ref{wa14:AS} there can therefore be no $z_l$ among
the representatives of $I/I^2$. All distinct remaining
generators have zero products in both orders, so the algebra
is again commutative. Hence $P$ is abelian.

For an abelian group $P=\prod_{j=1}^r C_{p^{s_j}}$ with $s_j>0$,
subtracting one from each cyclic generator gives
$L=K[x_1,\ldots,x_r]/(x_j^{p^{s_j}}:1\le j\le r)$, by the binomial identity
and equality of dimensions. The linear-class calculation in
Theorem~\ref{wa14:prime} permits at most one variable. Indeed
the only possible exception with two variables would require
both exponents two and odd characteristic, incompatible with
powers of $p$. The same calculation is valid over $K$ itself.
Conversely a cyclic $P$ gives a single truncated variable or
the ground field and attains the bound.

Finally $K[B]$ splits as $K^{|B|}$ by decomposing $B$ into
cyclic groups and factoring each $x^n-1$ into distinct linear
factors. Thus $K[G]$ is a product of $|B|$ copies of $L$.
Apply Theorem~\ref{wa14:AS} to all factors at once.
\end{proof}

\subsection{Multilinear radical bounds with a pair on the last two sites}
The one-term improvement for the cube has a different explanation
from the large savings possible in the lower bound at high powers.
For the latter we use the dimensions of many powers of a nilpotent
ideal. The bilinear precedent is Bl\"aser
\cite[Theorem~7.4]{wa14:radBl}, applied by Zuiddam
\cite[Theorem~4 and \S2.2]{wa14:Zu} to the powers of $W_3$.
Bl\"aser, Mayer and Shringi \cite[Theorem~19]{wa14:BMS} proved
the multilinear Alder--Strassen bound for ordinary rank. The
substitution principle for a returned pair is already present in
Steffan \cite[Proposition~4.D.4]{ma13:VS}. We give the asymmetric
multilinear radical estimate explicitly, retaining arbitrary
matrix blocks until the penultimate site.

\begin{thm}\label{wa14:rad}
Let $A$ be a unital associative algebra of finite dimension $D$
over a field $K$, let $J$ be a nilpotent two-sided ideal and let
$s\ge3$. Use $s-1$ input sites for the ordered multiplication
$x_1\cdots x_{s-1}$ in $A$, with output at site $s$. If a
diagonal of size $r$ produces this tensor with a returned pair
of any rank on sites $s-1,s$, then for any integers $a_i\ge1$
and $b=1+\sum_{i=1}^{s-1}(a_i-1)$,
\[
         r\ \ge\ D-\dim J^b+\sum_{i=1}^{s-1}\dim J^{a_i}.
\]
\end{thm}
\begin{proof}
Write $H=K^p$ for the auxiliary space. Evaluate at the first
$s-2$ inputs and at a vector $v\in A\otimes H$ at the last
input. The conversion gives the identity
\[
 (L_{x_1\cdots x_{s-2}}\otimes1_H)v
       =\sum_{l=1}^r \left(\prod_{i=1}^{s-2} f_{il}(x_i)\right) C_l v ,
       \qquad \rk C_l\le p ,
\]
where $L$ denotes left multiplication. At the first input
choose $\dim J^{a_1}$ forms independent on $J^{a_1}$ and
restrict to their common kernel $U_1$, eliminating these labels.
The forms span because setting the other algebra arguments
equal to the unit gives a faithful map of the first input.
Continue through the first $s-2$ sites using only surviving
labels. At every stage the chosen kernel $U_i$ complements
$J^{a_i}$, hence contains a unit congruent to one modulo that
ideal. Fixing such units at the previous sites and the identity
at the remaining sites shows that the next input still acts
faithfully. Thus at least $\sum_{i<s-1}\dim J^{a_i}$ labels
have been eliminated.

Now split each surviving $C_l$ into at most $p$ rank-one maps.
The resulting input functionals on $A\otimes H$ span its dual
by the same unit argument. Restrict $v$ to a complement $V$
of $J^{a_{s-1}}\otimes H$ killing $p\dim J^{a_{s-1}}$
of these terms. The output span therefore has dimension at
most $p(r-\sum_i\dim J^{a_i})$.

It maps onto $(A/J^b)\otimes H$. Indeed for each $0\le j<b$
choose $j_i$ with $0\le j_i<a_i$ and $\sum_i j_i=j$.
The products of elements of $J^{j_i}$ span $J^j$, with
$J^0=A$. Choose factors in those spaces and attach a basis
vector of $H$ to the last factor. Lift each factor to $U_i$
or $V$ modulo the corresponding $J^{a_i}$ or
$J^{a_{s-1}}\otimes H$. All error products lie in
$J^{j+1}\otimes H$, since changing any factor raises its
filtration by at least one. The output thus spans each successive
graded piece using vectors in its filtration step. Subtract
these lifts successively starting at $j=0$ to obtain the
surjection. Comparing dimensions and cancelling $p$ proves
the bound.
\end{proof}

Excluding a single party can already force growth with the number of copies.

\begin{cor}[Cost of excluding even one party]\label{wa14:strong}
Let $2\le m<h$, $s=h-m+2$ and $n\ge1$. Write $n-1=sq+u$
with $0\le u<s$, and put $B_j=\sum_{i=0}^j\binom ni$.
Then
\[
 c_m(\pow{W_h}n)\ \ge\
     s\,2^n-(s-u)B_q-u B_{q+1}
 \ \ge\ s\,2^n-s(s-1)
         \left(\frac{s}{(s-1)^{(s-1)/s}}\right)^n.
\]
In particular for fixed $h$ and $m<h$ in this range,
\[
 \liminf_{n\to\infty}
       \frac{c_m(\pow{W_h}n)}{c_h(\pow{W_h}n)}\ \ge\ h-m+2 .
\]
The ratio is at least three in this limit even when only one
site is excluded. Allowing just a pair gives a lower bound
$h\,2^n-o(2^n)$, also valid for the ordinary rank.
\end{cor}
\begin{proof}
Group the $m$ allowed sites into two nonempty parts. On the
main tensor at each grouped site retain the vacuum and the
word with a single excitation in a fixed position, projecting
all other words to zero. Do this separately at each copy.
This gives $\pow{W_s}n$. The diagonal stays a diagonal after
identifying the equal-label subspaces and the auxiliary
becomes a nonzero matrix, equivalent on its supports to a pair.
By the coefficient pairing in Corollary~\ref{wa14:cube} the
new tensor represents the ordered product of $s-1$ inputs
in $A_n$, with the pair placed as in Theorem~\ref{wa14:rad}.

Choose $s$ nonnegative integers $k_i$ summing to $n-1$, of
which $u$ equal $q+1$ and the rest equal $q$. Use
$a_i=k_i+1$ for $i<s$. The radical powers have dimensions
$\dim J^{a_i}=2^n-B_{k_i}$ by square-free monomials, and
$b=n-k_s$ gives $\dim J^b=B_{k_s}$ by symmetry. This proves
the first bound. With $z=1/(s-1)$,
$B_j\le z^{-j}(1+z)^n$. Since $q+1\le n/s+1$, this proves
the second. The exponential base is strictly below two, as
$z^{-1/s}(1+z)$ is strictly minimized at this $z<1$ and
equals two at one. Divide by $2^n+1$ from Corollary~\mbox{16.3~\cite{companion5}}.
\end{proof}

For instance $h=10$, $m=9$, $n=20$ give $s=3$ and
$(q,u)=(6,1)$. The lower bound is $2886828$, compared with the
unrestricted minimum $1048577$. It is independent of the dimensions
allowed at the nine participating sites. The comparison
concerns exponential factors with a fixed leading multiplier,
and gives no improvement in the $n$th root.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Degeneration and common powers}}
{\centering\small\scshape Degeneration and common powers\par}\nopagebreak
\section{A diagonal source for the degeneration question}\label{b15:sec}

At equality in the three-slice rank bound a determinant must
admit a factorization of prescribed degrees. In
Proposition~\ref{da14:limits} the degrees alone permitted a split.
We replace the two cycles by a matrix whose determinant polynomial
has three larger irreducible factors. The new polynomial admits
no such split, even when the fifteen summands are allowed to
collide. The very same construction gives an exact conversion
once a rank-two pair is returned.

As in Section~\ref{da14:sec}, $E_p$ denotes a pair of rank $p$
at sites two and three. Write $\underline{\operatorname R}$ for
geometric border rank, defined by Zariski closure of sums of
simple tensors after extension to an algebraic closure. Define
$\underline c^{23}_p(U)$ as the least positive integer $r$ such
that $U\bp E_p$ belongs to the Zariski closure of the images of
$D_3(r)\bp E_p$ under local linear maps, again over the algebraic
closure. This is the degeneration version of $c^{23}_p$.
Over $\C$ these are the usual border notions.

\begin{thm}[A diagonal input and a returned pair, including limits]
\label{b15:main}
Over any infinite field, for every integer $d\ge2$ there is a
tensor $U$ of format $(2d+3)\times(4d+4)\times(4d+4)$ such that,
with $r=5(d+1)$, the following formulas hold for every $p\ge1$
if $d$ is even, and for every even $p$ or $1\le p<d$ if $d$ is odd.
\begin{align}
 \underline{\operatorname R}(U\bp E_p)
  =\operatorname R(U\bp E_p)&=rp+\mathbf1_{\{p\ {\rm odd}\}},
      \label{b15:ranks}\\
 \underline c^{23}_p(U)=c^{23}_p(U)&=r+\mathbf1_{\{p\ {\rm odd}\}}.
      \label{b15:cost}
\end{align}
For $d=2$ one may use the integral tensor of
Example~\ref{b15:example} in characteristic zero. In particular
$D_3(15)$ cannot even degenerate to this tensor of border rank
sixteen, whereas $D_3(15)\bp E_2$ restricts exactly to $U\bp E_2$.
\end{thm}

This answers the diagonal-input strengthening of the degeneration
question in Steffan \cite[Appendix~4.D, p.~103]{ma13:VS}.
We distinguish the simpler general-source examples in
Section~\mbox{14~\cite{companion5}} and the prior announcement
\cite{un14:Astra}. The problem treats a specified pair as a
catalyst and requires its return. In the rank identity the
product groups corresponding factors on three sites.
Christandl, Jensen and Zuiddam \cite{CJZTree} and Christandl,
Gesmundo and Jensen \cite{b15:CGJ} treat nonmultiplicativity
under the tensor product with all sites kept separate.
Equations~\eqref{b15:ranks}--\eqref{b15:cost} concern the
grouped product throughout.

\subsection{A splitting test at equality in a Koszul bound}

Let $A$ be an $n\times n$ matrix. In the partial matrix $P$ keep
its off-diagonal entries and leave the entire diagonal free.
Put $U=T(P)$ as in \eqref{da14:construction}. In a choice of
bases its matrix of linear forms is
\[
 \begin{pmatrix}
      \operatorname{diag}(a_i) & -a_0 M\\
      0&\operatorname{diag}(a_i-a_0)
 \end{pmatrix},
\]
where $M$ is $A$ with diagonal zero. This follows by the same
invertible column change as in Proposition~\ref{da14:small}.
Write $v,u_1,\ldots,u_n$ for independent vector variables of
length three. The polynomial governing the lower bound is
\[
 \Psi_A(v,u)=
 \det\big(A_{ij}\det(u_i,v,u_j)\big)_{1\le i,j\le n}.
\]
It is independent of the diagonal of $A$. We always factor it
over the algebraic closure.

\begin{lem}[Degree obstruction]\label{b15:split}
If $\Psi_A$ is nonzero, then
$\underline{\operatorname R}(U\bp E_p)\ge 5np/2$.
If $np$ is even and equality holds, then $\Psi_A^p$ is a
product of two homogeneous polynomials each of total degree
$3np/2$.
\end{lem}
\begin{proof}
For the linear map on the first site with $a_0\mapsto v$ and
$a_i\mapsto u_i$, take the three-slice Koszul matrix, using the
alternating cross-product matrix $K$ from
Proposition~\ref{da14:limits}. For $p=1$ this gives
\[
 F=\begin{pmatrix}
    \operatorname{diag}_i K(u_i)&(-M_{ij} K(v))_{ij}\\
    0&\operatorname{diag}_i K(u_i-v)
 \end{pmatrix}.
\]
Increasing $p$ gives, after fixed permutations, the direct sum
of $p$ copies of $F$. For $F$ the right kernel contains the $n$
vectors $u_i$ in their respective left column triples, and the
left kernel contains the $n$ vectors $u_i-v$ in the lower row
triples. Thus the generic rank is at most $5n$. The minors of
size $5n$ with one row deleted from each lower triple and one
column from each left triple are, up to signs,
\[
     \Psi_A(v,u)\prod_i (u_i-v)_{\alpha_i}
                              \prod_i (u_i)_{\beta_i},
\]
where $\alpha_i,\beta_i$ are the respective deleted positions.
Indeed wedging the two retained columns or rows in each of
the corresponding diagonal blocks uses
$\operatorname{adj} K(z)=zz^t$, and the remaining determinant
pairs $u_i$ with $K(v)(u_j-v)$ through the entries of $M$.
This is the calculation of \eqref{da14:minor} for general $n$.
Hence the generic rank is $5n$ and the exhibited kernels are
the full kernels. All other maximal minors vanish, since their
complementary kernel coordinates vanish.

For a matrix $G$ write $C_j(G)$ for the matrix of all minors
of size $j$ in fixed exterior bases. The preceding calculation
for the direct sum $F^{\oplus p}$ shows
\[
      C_{5np}(F^{\oplus p})=\Psi_A^p\, g h^t,
\]
up to an overall sign. Here $g$ has nonzero entries equal up
to signs to all products of one coordinate of $u_i-v$ for
each $i$ in each copy, and $h$ has the corresponding products
for $u_i$. One can see the signs separately by using the
exterior coordinates of the two kernels. Equivalently the
compound has rank one over the fraction field, so its signs
on the nonzero rectangle separate into row and column signs.
Each vector has degree $np$ and is primitive, meaning its
entries have no common nonconstant divisor. For example the
products using only the first and only the second coordinates
are relatively prime.

For a simple tensor with factors $\ell,b,c$ the projected
matrix is $K(L\ell)\otimes bc^t$ up to permutations, with
$L$ the variable first-site map. Its rank is at most two, so
the bound $5np/2$ follows by minors. We explain the further
condition at equality. Put $s=5np/2$. On a sum of $s$ simple
tensors every minor of size $2s$ in the projected matrix must
use two slots from each of the $s$ summands. The second
compound of each summand is the product of a column and a row
linear in $L$ by the adjugate identity. More explicitly, the
alternating matrix is preceded and followed by the maps
inserting $b$ and contracting with $c$, and taking the second
exterior powers of these two constant maps preserves the
factorization. The full compound is consequently the product
of the exterior products of those columns and rows, of degree
$s$ on each side. This follows also by expanding an exterior
power on the direct sum of the $s$ rank-two contributions.
There are no divisions by factorials.

The condition that this polynomial matrix have such a
factorization, allowing the zero matrix, is Zariski closed.
Indeed the outer-product map from the product of the two
projective coefficient spaces of vectors of homogeneous forms
of degree $s$ is a morphism, since nonzero vectors have nonzero
outer product over a polynomial ring. Its image is closed by
projectivity, and the affine cone adds zero. The coefficients of
the compound depend polynomially on the original tensor.
It follows that at border rank $s$ the nonzero compound above
is $g'h'^t$ with each side homogeneous of degree $s$. Over the
fraction field $g'$ is proportional to $g$, and $h'$ to $h$.
By primitivity both proportionality factors are polynomials,
since a reduced denominator would have to divide all entries
of the respective primitive vector. Their degrees are
$s-np=3np/2$ and their product is $\Psi_A^p$ up to sign.
\end{proof}

This obstruction uses all projections simultaneously. A single
numerical rank test of the same Koszul matrix gives only the
first inequality of the lemma. For other uses of nonlinear
constructions with Koszul flattenings see Dole\v{z}\'alek and
Micha{\l}ek \cite{b15:DM}.

\subsection{Overlapping coordinate spaces and the factors of the determinant}

We describe a family in which the polynomial in the lemma can be
factored precisely. Use a finite set of labels $j$ and a list
of subsets $S_j\subseteq\{1,\ldots,n\}$ such that
$|S_j|=2d_j$ with $d_j\ge1$, and every coordinate belongs to
exactly two different labels. Thus $\sum_j d_j=n$.
Choose distinct scalars $\lambda_j$ and an invertible matrix
$V$ obtained by concatenating matrices $V_j$ of $d_j$ columns
supported on the rows $S_j$. Require all maximal minors of $V_j$
on those rows to be nonzero. Define
\[
     A=V\operatorname{diag}_j(\lambda_j I_{d_j})V^{-1}.
\]
Such choices of $V$ exist over any infinite field. To see that
the determinant is a nonzero polynomial in the permitted entries,
form a multigraph with vertices the labels and each coordinate
an edge joining its two labels. Each vertex has even degree.
Orient the edges along cycles, deleting each cycle before
continuing. This is possible because a nonempty component of
positive even degrees contains a cycle, permitting two parallel
edges as a cycle of length two. Each vertex has $d_j$ incoming
edges, so the corresponding coordinate vectors as columns yield
a permutation matrix. Each required minor is a nonzero polynomial
in its own right. The product of the determinant and these minors
is nonzero and can be specialized to a nonzero value over the
infinite field.

\begin{prop}[A partition test for the amplified rank]\label{b15:family}
With $U$ from this $A$, one has
\[
 \underline{\operatorname R}(U\bp E_p)\ \ge\ 5np/2,
 \qquad
 \operatorname R(U\bp E_2)=5n .
\]
If $np$ is even, equality in the first inequality requires
integers $0\le m_j\le p$ satisfying
\[
                 \sum_j d_j m_j=np/2 .
\]
\end{prop}
\begin{proof}
Let $H_j$ denote the coordinate space on $S_j$ and let
$L_j=\operatorname{im}V_j$. At the coordinate incident to
$j,k$, give the diagonal matrices $D,B$ entries
$-(\lambda_j+\lambda_k),-\lambda_j\lambda_k$ respectively.
On $H_j$ the identity
$B=\lambda_j^2 I+\lambda_jD$ holds. Since $A$ acts on $L_j$
as $\lambda_j$, this proves
\[
              (A+D)A=B .
\]
Thus the matrix
\[
  \begin{pmatrix} A&I\\ B&A+D\end{pmatrix}
     =\begin{pmatrix}I\\A+D\end{pmatrix}
          \begin{pmatrix}A&I\end{pmatrix}
\]
has rank $n$. Group the input and output coordinates by the
original $n$ indices. Every off-diagonal block is $A_{ij}I_2$.
This is a valid block completion in Theorem~\ref{da14:lift},
with $n$ stars, and proves the upper bound $5n$.

To compute $\Psi_A$ let $X$ be diagonal with independent entries
$x_i$. Put $W_j=(A-\lambda_j I)H_j$. This has dimension $d_j$
because the kernel on $H_j$ is precisely $L_j$.
Moreover
\[
  (A+D+\lambda_j I)(A-\lambda_j I)|_{H_j}
       =(B-\lambda_jD-\lambda_j^2I)|_{H_j}=0 .
\]
The $W_j$ therefore belong to distinct eigenspaces of $A+D$.
They form a direct sum of dimension $n$. Now
\[
             (AX-XA)V_j=(A-\lambda_j I)XV_j
\]
has image in $W_j$. Taking the determinant in the two adapted
bases gives, for a nonzero constant $c$,
\[
 \det(AX-XA)=c\prod_j
        \det\big([V_j,\ XV_j]_{S_j}\big).
\]
Here the brackets mean concatenation and the subscript denotes
restriction to the stated rows. Indeed the map on $H_j/L_j$
induced by $A-\lambda_j I$ is an isomorphism onto $W_j$, so
computing the determinant of the right-hand columns there is
equivalent up to a fixed factor to adjoining the basis $V_j$
of the kernel. In the factor indexed by $j$, every square-free
monomial $\prod_{i\in I} x_i$ with $I\subset S_j$, $|I|=d_j$,
has nonzero coefficient, the signed product of the two
complementary maximal minors.

To lift this factorization, first put $v=(1,0,0)^t$ and let
the last two coordinates of $u_i$ be $x_i,y_i$. With
$Y=\operatorname{diag}(y_i)$ the matrix in $\Psi_A$ has
entries $A_{ij}(y_i x_j-x_i y_j)$. Factoring $Y$ on both
sides and using the preceding determinant identity at
$Y^{-1}X$ gives
\[
  \Psi_A((1,0,0)^t,u)=c\prod_j
      \det\big([YV_j,\ XV_j]_{S_j}\big).
\]
Each index lies in precisely two sets, so the factors of
$\det(Y)^2$ are used exactly once per incidence. The formula
extends to vanishing $y_i$ by polynomial identity.

Write $G_j$ for the factor displayed on the right without $c$.
It is a polynomial of degree $d_j$ in the brackets
$y_i x_l-x_i y_l$. Indeed permute the columns to pair the two
copies of each column of $V_j$. Expanding along successive
pairs of columns expresses the determinant as a signed sum
over pairs of rows of products of two by two determinants,
each a bracket times two entries of that column of $V_j$.
Let $F_j(v,u)$ denote the result of replacing each bracket
in this expansion by $\det(u_i,v,u_l)$. Then
\[
              \Psi_A(v,u)=c\prod_j F_j(v,u).
\]
For any nonzero $v$ this follows by moving $v$ to $(1,0,0)^t$
by a determinant-one coordinate change, which leaves every
bracket in the lifted expression invariant. Both sides are
polynomials, proving the identity everywhere.

Each $F_j$ is irreducible and of degree $3d_j$. First, $G_j$
is multihomogeneous of degree one in each pair $(x_i,y_i)$ for
$i\in S_j$, and homogeneous of total $x$-degree $d_j$. Every
monomial choosing an $x$ at exactly $d_j$ of the rows and a
$y$ at the others occurs, by the complementary minors above.
Any factors must be homogeneous in each indicated grading,
by comparing least and greatest degrees in a domain. Thus a
nontrivial factorization would partition the rows into two
nonempty disjoint sets, and the number of $x$ choices in the
first set would be fixed. Exchanging a chosen row in that set
with an unchosen one in the second contradicts the displayed
support. This proves irreducibility of $G_j$. Next $F_j$ is
multihomogeneous in the $u_i$ and in $v$. Specializing
$v=(1,0,0)^t$ in a factorization would leave one nonzero
constant factor by irreducibility of $G_j$, also in the ring
with the unused coordinates adjoined. By multihomogeneity this
factor before specialization depends only on $v$. No such
nonconstant factor exists. A positive-degree homogeneous
polynomial in three coordinates has a nonzero zero over the
algebraic closure, whereas $F_j(v,\cdot)$ is nonzero for every
nonzero $v$ by determinant-one invariance. This proves the claim.

We have obtained $\Psi_A\ne0$. Apply Lemma~\ref{b15:split}.
Any divisor of $\Psi_A^p$ has degree $3\sum_j d_jm_j$ for
some $0\le m_j\le p$, by unique factorization, counting
occurrences separately even if two factors are associated.
The necessary equation follows. The lower bound at $p=2$
also certifies optimality of the exhibited block completion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b15:main}]
Take three labels with $2d-2$ coordinates joining the first
and second, two joining the first and third, and two joining
the second and third. Then $n=2d+2$ and
$(d_1,d_2,d_3)=(d,d,2)$. At $p=1$ the desired subset sum is
$d+1$, which is impossible for $d\ge2$. For general odd $p$
the necessary equation becomes
\[
 d(m_1+m_2-p)=p-2m_3 .
\]
If $d$ is even this is impossible by parity. If $p<d$,
the right side is a nonzero odd integer of absolute value at
most $p$, again impossible. This proves the strict border rank
bound for the indicated odd $p$.

For the upper bounds, $A-\lambda_1 I$ is a scalar completion of
rank $n-d=d+2$. Theorem~\ref{da14:lift} gives ordinary scalar
rank at most $2n+d+2=r+1$. At $p=2$ the block completion in
Proposition~\ref{b15:family} gives an exact return from $r$
labels, again by Theorem~\ref{da14:lift}. Direct sums of the
two by two completion blocks in each position achieve the same
label count for every even $p$. For odd $p$, writing $I_p$ as
a block sum of two-dimensional identities and one scalar
identity gives rank at most $(p-1)r+(r+1)$. Thus the border
lower bounds and ordinary upper bounds agree throughout the
stated range. Since $D_3(s)\bp E_p$ has rank $sp$, degeneration
from it would force border rank at most $sp$. This excludes
every smaller label count. Ordinary rank $r+1$ always suffices
by leaving the pair unchanged, completing the proof.
\end{proof}

Integral coordinates allow the first format to be checked without choosing a generic point.

\begin{ex}[Integer entries in the first format]\label{b15:example}
Take the columns of the following matrix in three consecutive
pairs, at eigenvalues $0,2,4$ respectively:
\[
 V=\begin{pmatrix}
 1&0&0&0&1&0\\
 1&1&0&0&1&1\\
 1&2&1&0&0&0\\
 1&3&1&1&0&0\\
 0&0&1&2&1&2\\
 0&0&1&3&1&3
 \end{pmatrix},\qquad
 A=\begin{pmatrix}
 0&2&-4&2&8&-6\\
 -2&4&-2&0&6&-4\\
 0&-1&2&-1&2&-1\\
 1&-2&1&0&1&0\\
 -2&3&0&-1&4&-1\\
 -3&4&1&-2&1&2
 \end{pmatrix}.
\]
One checks $\det V=4$ and
$AV=V\operatorname{diag}(0,0,2,2,4,4)$ by multiplication.
The four nonzero rows of each pair are $(1,j)$ with
$j=0,1,2,3$, so all the required minors are nonzero.
Here
$D=\operatorname{diag}(-4,-4,-2,-2,-6,-6)$ and
$B=\operatorname{diag}(0,0,0,0,-8,-8)$.
Hence $U=T(P)$ with precisely the off-diagonal entries of this
$A$ works over $\Q$ and over $\C$, and the same example
works over every field of characteristic greater than three.
The generic construction of Theorem~\ref{b15:main} also covers
infinite fields of characteristics two and three.
\end{ex}

\subsection{Additional labels and the size of the failure of multiplicativity}

The equality obstruction remains valid when one adds a diagonal
summand of arbitrary size. It is essential to justify this
directly, since additivity of border rank is false in general.

\begin{cor}[Every diagonal size from fifteen onwards]\label{b15:all}
Over any infinite field, for every $s\ge15$ there is a
three-site tensor $Z$ of format $(s-8)\times(s-3)\times(s-3)$
satisfying
\[
 \underline{\operatorname R}(Z\bp E_p)
     =\operatorname R(Z\bp E_p)=sp+\mathbf1_{\{p\ {\rm odd}\}},
 \qquad \underline c_p^{23}(Z)=c_p^{23}(Z)
                   =s+\mathbf1_{\{p\ {\rm odd}\}}
\]
for every $p\ge1$.
\end{cor}
\begin{proof}
Take $U$ from Theorem~\ref{b15:main} with $d=2$ and form
$Z=U\oplus D_3(s-15)$, omitting the second summand if $s=15$.
The constructions on disjoint labels give all upper bounds.
For the lower bound write $a=s-15$. With the same variable
projection as in Lemma~\ref{b15:split} and independent
three-vectors $w_1,\ldots,w_a$ on the added first-site basis
vectors, the Koszul matrix has $p$ copies of $F$ and $p$
copies of each $K(w_j)$ in direct sum. Its rank over the
fraction field is $30p+2ap=2sp$. The full nonzero compound
factors as before with primitive vectors enlarged by the
coordinates of the $w_j$ in every copy. Indeed each added
second compound is the outer product of two coordinate vectors
by the adjugate formula, whose entries have no common factor.
The primitive degrees are now $(6+a)p$ on each side. The
remaining scalar factor is still $\Psi_A^p$. Equality in the
border rank lower bound $sp$ would require it to split into
two polynomials of degree $sp-(6+a)p=9p$. Every irreducible
factor has degree six, excluding this for odd $p$. This proves
the rank assertion and the label assertion follows as in
Theorem~\ref{b15:main}.
\end{proof}

For these tensors the difference between
$p\,\underline{\operatorname R}(Z)$ and
$\underline{\operatorname R}(Z\bp E_p)$ is
$p-\mathbf1_{\{p\ {\rm odd}\}}$. The absolute difference is
unbounded already at a fixed main tensor. The saving in the
number of diagonal labels is one when $p$ is even. The argument
has no implication for the particular border rank of the
two independent cycles in Proposition~\ref{da14:small}. Its
determinant polynomial has a different factorization.

\subsection{What all single-site matrix tests can detect}

One can quantify the difference between the usual rank test and
the splitting test. We use an arbitrary matrix of linear forms
on the first factor, the site on which the pair is trivial.
The rank lifting observation for Koszul matrices is Steffan's
\cite[Proposition~4.D.5]{ma13:VS}. We use the unrounded identity
for ranks, which avoids multiplying any ceiling.

\begin{cor}\label{b15:tests}
Let $Z$ be as in Corollary~\ref{b15:all}, in first space $A_1$,
and let $p$ be positive. For each nonzero linear map $f$ from
$A_1$ to a finite matrix space write $m_f=\max_a\rk f(a)$.
Apply $f$ to the first site and take the matrix Kronecker
product with the remaining two-site slices, extending by
linearity. Denote the resulting matrix by $F_f$. Then
\[
      \max_f\frac{\rk F_f(Z\bp E_p)}{m_f}=sp.
\]
The same value is obtained allowing coefficients in an
algebraic closure. Thus for odd $p$ all these rank tests
together miss precisely one unit of border rank.
\end{cor}
\begin{proof}
On a simple tensor $a\otimes b\otimes c$ the resulting matrix is
$f(a)\otimes bc^t$ of rank at most $m_f$. The rank on sums of
$t$ such tensors and their limits is at most $tm_f$ by the minors.
For each $p$,
$F_f(Z\bp E_p)=F_f(Z)\otimes I_p$ up to permutations.
Applying the upper estimate with $p=2$ and the known rank $2s$
gives $\rk F_f(Z)\le s m_f$. This proves the upper bound at every
$p$. The variable three-slice matrix in the proof of
Corollary~\ref{b15:all} attains rank $2s$ on a nonempty open
set of projections, with $m_f=2$. Such a projection exists over
the infinite field, and also over its algebraic closure.
The same projection attains $2sp$ on the amplified tensor.
\end{proof}

The test in Lemma~\ref{b15:split} imposes a polynomial condition
on the family of exterior coordinates as the projection varies.
The corollary explains why replacing that condition by the
best numerical rank over projections loses the obstruction.
It only treats maps on the specified site.

\subsection{Four first-site directions suffice}\label{b15:compact}

The seven first-site coordinates are convenient for the completion
calculation. To retain the obstruction through a projection we
need the irreducibility of three polynomials, each involving four
of the six noncentral letters. This permits a choice of projective
coordinates in a plane.

\begin{thm}[A four-slice example in every diagonal size]
\label{b15:four}
Over any infinite field let $s\ge15$, and write
$s=15+4t+a$ with $0\le a<4$. There is a tensor $Z$ with
local ranks
\[
                 (4,\ 12+3t+a,\ 12+3t+a)
\]
such that for every $p\ge1$,
\begin{align*}
 \underline{\operatorname R}(Z\bp E_p)
  =\operatorname R(Z\bp E_p)&=sp+\mathbf1_{\{p\ {\rm odd}\}},\\
 \underline c^{23}_p(Z)=c^{23}_p(Z)&=s+\mathbf1_{\{p\ {\rm odd}\}}.
\end{align*}
The maximum in Corollary~\ref{b15:tests} is again $sp$.
In characteristic zero one may take integer entries throughout.
\end{thm}
\begin{proof}
First take $s=15$. Use the tensor for $d=2$ in
Theorem~\ref{b15:main}. Project its first basis to a new
four-dimensional space with basis $e_0,e_1,e_2,e_3$ by
\[
       a_0\longmapsto e_0,\qquad
       a_i\longmapsto b_i=e_1+t_i e_2+t_i^2 e_3
                           \quad(1\le i\le6)
\]
with six distinct $t_i$. In characteristic zero use
Example~\ref{b15:example} and $t_i=i-1$. All upper bounds
continue to hold by projection. Each of the first-site
vectors $b_i$ and $b_i-e_0$ occurs in a diagonal entry of
the normalized matrix of linear forms. They span the four
directions by the Vandermonde determinant. At the other two
sites the ranks are still twelve since the functional with
value one on $e_1$ and zero on the other basis vectors gives
the identity slice.

Write $v=L e_0$ and $u_i=L b_i$ for a variable linear map
$L$ to a three-dimensional space. The primitive vectors in
Lemma~\ref{b15:split} remain primitive. Each individual vector
$u_i$ or $u_i-v$ has three independent linear coordinates.
For any irreducible polynomial we can therefore choose one
coordinate of each vector not divisible by it, and their
product avoids it as well.

We check that every sextic $F_j$ of Proposition~\ref{b15:family}
remains irreducible in the entries of $L$. Work over the
algebraic closure. Specialize $v=(1,0,0)^t$ as in that proof.
In a given set $S_j$, number the four vectors $b_i$ temporarily
from one to four. Any three are independent, so after rescaling
each by a nonzero constant the first three form a basis and
the fourth is their sum. The rescalings affect the polynomial
by just an overall constant, by multilinearity. The last two
coordinates $z_1,z_2,z_3$ of their three images are independent
two-component variables, and $z_4=z_1+z_2+z_3$.

Write $[ij]=\det(z_i,z_j)$. Before imposing the relation on
$z_4$, the expression of $G_j$ by products of brackets in
Proposition~\ref{b15:family} has the form
\[
                \alpha[12][34]+\beta[13][24],
\]
using $[12][34]-[13][24]+[14][23]=0$.
All three scalars $\alpha,\beta,\alpha+\beta$ are nonzero.
Otherwise this expression is a multiple of one bracket product
and misses a monomial choosing the first coordinate on both
rows of a pair, contrary to the nonzero complementary minors.
Set $P=[12]$, $Q=[13]$, $R=[23]$. With the relation on $z_4$
the polynomial becomes
\[
           -(\alpha+\beta)PQ-\alpha PR+\beta QR.
\]
After inverting $P$ write $z_3=lz_1+mz_2$. This is an
invertible change of variables over the ring with $P$ inverted.
Dividing by the unit $P^2$ leaves
$\alpha l-(\alpha+\beta)m-\beta lm$.
This polynomial is irreducible. As a polynomial of degree
one in $l$ its coefficients $\alpha-\beta m$ and
$-(\alpha+\beta)m$ are relatively prime, so the claim follows
by Gauss's lemma, also over the localized coefficient ring.
Before localization the polynomial is not divisible by the
irreducible determinant $P$. Indeed $z_2=z_1$ and an independent
$z_3$ give $P=0$, $Q=R\ne0$. Thus the specialization at
$v=(1,0,0)^t$ is irreducible.

For general $v$ the polynomial is homogeneous in $v$ and
separately homogeneous of total degree four in the three
other columns of $L$. Any factor becoming a nonzero constant
at the specialization depends only on $v$, by the second
homogeneity. As before this is impossible for a nonconstant
factor by determinant-one invariance and the nonvanishing of
the polynomial in the other columns at every nonzero $v$.
This proves the sextic assertion. Consequently the specialized
$\Psi_A^p$ is nonzero, and every divisor has degree divisible
by six. The required degree $9p$ for a split is impossible at
odd $p$. Lemma~\ref{b15:split}, with the same proof on these
four directions, gives the claimed ranks and costs at $s=15$.

For larger $s$ add $t$ disjoint matrix blocks of size three
and $a$ blocks of size one, all using the same first space.
In each size-three block take
\[
       \sum_{i=1}^4 e_{i-1}\otimes g_i\otimes g_i,\qquad
       g_4=g_1+g_2+g_3
\]
where $g_1,g_2,g_3$ form a basis. In each size-one block use
$e_0$ and the scalar matrix one. The first rank is unchanged.
Each added block has full row and column supports, so ranks on
the two matrix sites add, as can also be seen by contraction
on the corresponding disjoint blocks. The exact upper bounds
follow by using separate diagonal labels for the displayed
simple terms.

For a size-three block put $w_i=L e_{i-1}$. Its Koszul matrix
is the sum of $K(w_i)\otimes g_i g_i^t$. Its eighth compound
is a polynomial column times a row, each of degree four, by the
two-slots calculation in Lemma~\ref{b15:split}. Both are
primitive. Indeed when the $w_i$ are all nonzero the four
column planes are $w_i^\perp\otimes g_i$, with orthogonality
for the standard bilinear pairing. A relation among these
planes forces the vector in the fourth plane's first factor
to belong to all four $w_i^\perp$, by comparison in the basis
$g_1,g_2,g_3$. The planes are independent if the $w_i$ span
the full three-space. The row planes have the same property.
Thus the eighth compound is nonzero under these conditions.
The exceptional locus has codimension at least two. Vanishing
of one $w_i$ imposes three independent equations, and the
maximal minors of the generic three by four matrix have no
common irreducible factor, since two distinct triples give
nonassociate irreducible determinants. No nonconstant polynomial
can therefore divide all coordinates on either side.

The size-one blocks contribute primitive vectors of degree one
on each side. The full Koszul rank for $Z\bp E_p$ is $2sp$,
and the primitive degrees on both sides are $(6+4t+a)p$.
Products of the coordinates preserve primitivity by the same
irreducible-divisor argument used above. The residual factor
$\Psi_A^p$ would again have to split into two factors of degree
$9p$. This proves both lower bounds. The numerical rank statement
follows by the proof of Corollary~\ref{b15:tests}.
\end{proof}

\subsection{An example with a square Koszul matrix}\label{b15:smaller}

Two more coordinates can be removed at each matrix site.
Deleting arbitrary coordinates can cause a rank loss or produce
new irreducible factors of unwanted degree. We use a twisted
cubic at the first site and specify the two kernels at the other
sites. The two additional determinant factors are then smooth
quadrics in maximal minors, with degree six in the original
matrix entries.

\begin{thm}[Five sextics]\label{b15:square}
Over every infinite field there is a tensor $Z$ of format
$4\times10\times10$ satisfying
\[
 \underline{\operatorname R}(Z\bp E_p)=
 \operatorname R(Z\bp E_p)=15p+\mathbf1_{\{p\ {\rm odd}\}},
 \qquad
 \underline c^{23}_p(Z)=c^{23}_p(Z)=15+\mathbf1_{\{p\ {\rm odd}\}}
\]
for all $p\ge1$. More generally the same formulas hold with
$15$ replaced by $s=15+6t+a$, $t\ge0$ and $0\le a<6$, in
format $4\times m\times m$ where
\[
       m=10+4t+a-\mathbf1_{\{a\ge4\}} .
\]
In particular $m=\lceil 2s/3\rceil$ unless $a=3$, when $m$
is one larger. Integer entries can be used in characteristic
zero.
\end{thm}

\begin{proof}
Use the first example in Theorem~\ref{b15:four}, in the
normalized matrix of linear forms at the start of
Section~\ref{b15:sec}. Change the images of the letters to
\[
 a_0\mapsto e_0,\qquad
 a_i\mapsto b_i=e_1+t_i e_2+t_i^2e_3+t_i^3e_0 .
\]
In the determinant $\Psi_A$ adding multiples of $v=L e_0$ to
the $u_i=L b_i$ has no effect. Hence the three irreducible
sextics obtained in Theorem~\ref{b15:four} are preserved.
Write $J$ for the six by two matrix with rows $(1,t_i^2)$.
Let $Q$ be a four by six matrix of rank four with kernel
$\operatorname{im}J$. Apply the row map $\operatorname{diag}(I_6,Q)$
and the column-site map $\operatorname{diag}(Q,I_6)$, the latter
acting on the matrix of forms by right multiplication by its
transpose. These are fixed restrictions, preserving all upper
bounds. For $t_i=i-1$ over $\Q$ take the four rows of $Q$ to
give the linear forms
\[
        y_i-(1-t_i^2)y_1-t_i^2 y_2\qquad (3\le i\le6).
\]
They kill both columns of $J$ and have an identity submatrix.
Thus this construction using Example~\ref{b15:example} is
integral.

We compute the determinant of the compressed three-slice
Koszul matrix. Put $w_i=L b_i$ and $v=L e_0$, and let
\[
 G(w)=\det\big((w_i^t,\ t_i^2 w_i^t)_{1\le i\le6}\big).
\]
Up to a nonzero constant, the determinant is
\begin{equation}\label{b15:five}
                 \Psi_A(v,w)\,G(w-v)\,G(w),
\end{equation}
where $w-v$ denotes the list of the $w_i-v$.
Indeed the thirtieth compound of the original matrix of size
thirty-six is $\Psi_A$ times the outer product of the two
primitive vectors of Lemma~\ref{b15:split}. Taking the determinant
after the two quotient maps pairs each primitive vector with
the corresponding thirtieth exterior map, by Cauchy--Binet.
To see the resulting scalar, choose a volume form on the
ambient space of dimension thirty-six. The primitive column
vector is, up to sign, the complementary exterior vector of
the six left kernel covectors with entries $w_i-v$ on the
respective lower triples. Pairing it with the exterior map
amounts to restricting those covectors to a basis of the
six-dimensional kernel of the quotient. This follows by
expanding in a basis starting with that kernel, and the change
of basis is independent of $L$. The kernel basis consists of
the two columns of $J$ in the lower blocks tensored with the
three standard basis vectors. The evaluation determinant is
$G(w-v)$. On the right the corresponding calculation uses
$w_i$ on the upper blocks and gives $G(w)$.

Both added factors are irreducible. Write $u=L e_1$,
$z=L e_2$, $h=L e_3$, so that $w_i=u+t_i z+t_i^2 h+t_i^3 v$.
Factoring out the nonzero Vandermonde determinant on
$t_1,\ldots,t_6$ gives
\[
 G(w)\ \doteq\
 \det\begin{pmatrix}
 u^t&0\\ z^t&0\\ h^t&u^t\\ v^t&z^t\\0&h^t\\0&v^t
 \end{pmatrix}
 =\det(u,z,h)\det(z,h,v)-\det(u,z,v)\det(u,h,v),
\]
where $\doteq$ means equality up to a nonzero constant.
Indeed multiplying the coefficient matrix by the Vandermonde
matrix evaluates its six polynomial columns at the $t_i$.
After inverting $\det(u,z,h)$ write $v=xu+yz+rh$.
The right side is then $\det(u,z,h)^2(x+yr)$, irreducible
up to units in the localized ring because $x+yr$ is monic
and linear in $x$. The inverted irreducible determinant cannot
divide $G(w)$, as one can take $h=z$ with $u,z,v$ independent.
This proves irreducibility before localization. Replacing $u$
by $u-v$ is an invertible linear change giving $G(w-v)$.

The determinant in \eqref{b15:five} is therefore nonzero with
all irreducible factors of degree six. For $p$ copies the
determinant is its $p$th power up to sign. It gives the rank
bound $15p$. Equality in border rank would split that polynomial
into two forms of degree $15p$ by the compound argument of
Lemma~\ref{b15:split}, this time with a square matrix of full
rank. For odd $p$ such a split is impossible. The previous
upper bounds finish the case $s=15$.

For an increment of six labels take the block in matrix
dimension four
\[
                 \sum_{i=1}^6 b_i\otimes q_i\otimes q_i ,
             \qquad q_i=Q e_i^{(6)},
\]
where $e_i^{(6)}$ are the six coordinate vectors. Indeed the
size-eighteen Koszul matrix before applying $Q$ on both sites
is $\operatorname{diag}(K(w_i))$, of rank twelve with primitive
kernel coordinates on the two sides given by the $w_i$.
The adjugate identity on each triple and the same quotient
calculation give determinant proportional to $G(w)^2$ after
compression. Each such disjoint matrix block adds six to the
upper bound and twelve to the Koszul rank, while adding two
irreducible factors of degree six. Use $t$ of these blocks.
If $a\ge4$, include one size-three block with four labels as in
Theorem~\ref{b15:four} and then $a-4$ scalar blocks. Otherwise
include $a$ scalar blocks. In both cases the final $a$ labels
contribute primitive degree $a$ on each side and Koszul rank
$2a$, with no additional scalar factor. At $p$ copies the two
required degrees after removing the primitive vectors thus
equal $(s-a)p=(15+6t)p$, again impossible sums of sixes for
odd $p$. Separate diagonal labels supply the asserted upper
bounds on rank and exact return. The numerical lower bounds
and the odd obstruction establish all equalities.
\end{proof}

The full-rank case alone gives a short test for the obstruction.
A rank-one tensor contributes a skew three by three matrix of
rank at most two tensored with a rank-one matrix. At the
threshold of fifteen summands the determinant of size thirty
would have to factor into two forms of degree fifteen. The
factorization into five irreducible sextics excludes exactly
this possibility. The lower bound uses no approximation of
a limiting decomposition.

\subsection{The same integral maps at every good prime}

The square example also gives an integral form of the
obstruction. Over a commutative ring $R$ with identity take
rank to mean the least number of simple tensors in the standard
free modules, and use $R$-linear maps in the definition of
$c_p^{23}$. The subscript $p$ in this paragraph always refers
to an auxiliary rank.

\begin{cor}[Integral and residue-ring versions]\label{b15:integral}
Use the integer arrays of Theorem~\ref{b15:square} with the
choice $t_i=i-1$, including the additional blocks there.
For every nonzero commutative ring $R$ admitting a unital map
to a field of characteristic zero or of characteristic
$\ell\ge7$, and all $p\ge1$,
\[
 \operatorname R_R(Z\bp E_p)=sp+\mathbf1_{\{p\ {\rm odd}\}},
 \qquad c_{p,R}^{23}(Z)=s+\mathbf1_{\{p\ {\rm odd}\}}.
\]
In particular the assertions hold over $\Z$ and every
$\Z/m\Z$ with a prime factor $\ell\ge7$. Over fields of these
characteristics the same formulas hold for geometric border
rank and for degeneration with return. The upper bounds use
one integral construction for each $s,p$, valid over every
commutative ring.
\end{cor}
\begin{proof}
The integral matrix $A$ of Example~\ref{b15:example} has a
factorization through $\Z^4$. Indeed its column module is free
of rank four, by the structure theorem for submodules of a
finite free module over a principal ideal domain and the rank
over $\Q$. Express its columns in such a basis. In size two
the completion factorization through $\Z^6$ is already displayed
in Proposition~\ref{b15:family}. In the upper-bound identity of
Theorem~\ref{da14:lift} the remaining terms use only integer
entries and the chosen diagonal blocks. Hence the scalar and
size-two constructions use integral maps, as do their block
sums. The normalizing column change for $T(P)$ exchanges two
blocks with a sign, the first-site maps have integral columns,
and the final quotient matrices and the extra simple tensors
are integral as well. Extension of scalars gives the upper
bounds over every ring.

For the lower bounds map first to the indicated field and
then to its algebraic closure. The matrix $V$ has determinant
four and its required two by two minors have absolute values
one, two or three. The eigenvalues $0,2,4$ and the parameters
$0,\ldots,5$ remain pairwise distinct in their respective
lists. Thus every nonvanishing condition in the proof of
Theorem~\ref{b15:square} still holds. In particular the
Vandermonde determinant and every coefficient required for the
irreducibility test remain nonzero. The geometric border and
degeneration bounds follow there, even if the intermediate field
was finite. Any shorter expression or smaller return over $R$
would specialize to such an expression or return over this
algebraic closure, a contradiction.
\end{proof}

The threshold $\ell\ge7$ is a sufficient condition for the
chosen integral arrays. We make no lower-bound assertion for
these particular arrays in characteristics two, three or five.
The existence assertion over infinite fields in
Theorem~\ref{b15:square} permits other entries in those
characteristics.

\begin{cor}[Finite fields]\label{b15:finite}
The existence of tensors with the rank and cost formulas
of Theorems~\ref{b15:four} and~\ref{b15:square} holds over
every field of cardinality at least seven, including fields
of characteristics two, three and five. In the border
statements the closure is over an algebraic closure.
\end{cor}
\begin{proof}
Only $d=2$ is used for the initial six-coordinate construction.
The product polynomial in the permitted entries of $V$ in the
proof of Proposition~\ref{b15:family} is nonzero over any field
by the permutation argument there. Each variable has degree at
most four in this polynomial. It occurs to degree at most one
in the determinant and in each of just three two-row minors.
Over a field with at least five elements a nonzero polynomial
of individual degrees at most four takes a nonzero value. This
follows by induction on the number of variables, specializing
a nonzero leading coefficient first and applying the univariate
root bound. Thus all required choices for $V$ are possible.
There are enough distinct eigenvalues and six distinct $t_i$.
For the square example the first two $t_i$ may be zero and one,
giving a matrix $Q$ with the indicated identity submatrix by
the same formulas. Exact constructions are then defined over
the field itself. The lower bounds are polynomial arguments
over its algebraic closure. In characteristic two the adjugate
identity still holds for the alternating matrix with zero
diagonal, the three coefficients of the conic remain nonzero
by the complementary minors, and the final localized factor
$x+yr$ remains linear in $x$. The exclusion of odd $p$ uses
integer degrees of polynomial factors, independent of the
characteristic.
\end{proof}

\section{The decision problem on three sites and all common powers}\label{th15:sec}

The five-site argument of Section~\ref{ca14:sec} leaves a
question about the role of the two repeated labels and the
projective marker. Can all three be replaced by one tensor
factor? We shall encode the labels in the ranks of sums of
matrix slices. The encoding works in an arbitrary auxiliary
matrix space, even one containing no rank-one matrix.

We distinguish the matrix model of the announcement
\cite{un14:Astra} from the model in which all three sites may
participate in the auxiliary. In the former a finite-dimensional
matrix representation supplies a pair. The main point below
is the converse for an arbitrary returned tensor, simultaneously
at every common power. There is a related use of rank to
force monomial changes of slices in the isomorphism reductions
of Grochow and Qiao \cite{th15:GQ}. Here the two maps acting
on the matrices need not be invertible. A whole group of
labels can move into the returned auxiliary, so an argument
with a single monomial change would be insufficient.

\subsection{An exact test for the minimum rank of an auxiliary slice}
For a nonzero three-site tensor $Y$ let $W(Y)$ be its matrix
space of contractions at site one, on the other two sites.
Use matrices for two-site tensors, with the two local maps
acting by left and right multiplication. Put
\[
 \rho(Y)=\min_{0\ne Z\in W(Y)}\rk Z .
\]
This is the least matrix rank in the slice space, a different
quantity from the least number of slices summing to a tensor.
If $E_p$ is a rank-$p$ pair on the last two sites, with a
one-dimensional first site, then $\rho(E_p)=p$.

Consider a list of $d\ge3$ pairs of matrices $M_j,N_j$ over
any field $K$. All the $M_j$ have one common format and all
the $N_j$ have another. Assume
\[
 1\le\rk M_j=\rk N_j\le h
 \quad(1\le j\le d),\qquad
 \rk M_o=\rk N_o=1\quad\text{for some }o .
\]
The anchor $o$ can always be supplied by adding one disjoint
row and column to both sides and a new label with just this
entry one. Padding the old matrices by zero does not change
the feasibility problem below, by extending the maps on the
new coordinate or projecting back to the old ones. A short
list can be extended by repetitions.

\begin{thm}[Three sites and every common power]\label{th15:main}
From the given list construct three-site tensors $U,V$ of
first local rank $3d$ as below. For every $p\ge1$ and every
$n\ge1$ the following are equivalent over $K$.
\begin{enumerate}
\item There are common left and right matrices $P,Q$ with
\begin{equation}\label{th15:matrix}
 P(M_j\otimes I_p)Q=N_j\otimes I_p
                       \qquad (1\le j\le d).
\end{equation}
\item $V\bp E_p\ord U\bp E_p$.
\item $\pow Vn\bp E_p\ord\pow Un\bp E_p$.
\item $\pow Vn\bp Y\ord\pow Un\bp Y$ for some nonzero
three-site tensor $Y$ with $\rho(Y)=p$.
\end{enumerate}
Thus the possible values of the minimum slice rank of a successful
auxiliary are independent of the power. The smallest such value,
when finite, also minimizes each of the last two local ranks
and the maximum of the three local ranks of a catalyst.
\end{thm}

The theorem asserts existence at a given minimum slice rank.
For a particular prescribed $Y$, its minimum slice rank gives a
necessary condition. No sufficiency for that particular $Y$
is implicit in the theorem.

\subsection{Private and shared diagonal blocks}
Make three copies of each label, indexed together by
$I=\{0,\ldots,m-1\}$ with $m=3d$. Write $j(i)$ for the original
label of a copy and $r_i$ for its rank. On $I$ take the tree
with vertex zero at the center and three arms
\[
             (0,1),\qquad (0,2,3),\qquad(0,4,5,\ldots,m-1).
\]
The central vertex is the unique vertex of degree three.
The three lengths are distinct, hence every automorphism is
the identity. Set
\[
 \begin{aligned}
 g&=h+1,\qquad L=4h+3,\qquad
 L_{ij}=L+g\mathbf1_{\{\{i,j\}\text{ is a tree edge}\}}
                                      &&(i\ne j),\\
 R&=2(h+(m-1)L+3g)+1,\qquad
 d_i=R-r_i-\sum_{j\ne i}L_{ij}.
 \end{aligned}
\]
We will use
\begin{equation}\label{th15:gaps}
 d_i>R/2,\qquad L>2g+2h,\qquad
                 (L+g+h)^2<LR .
\end{equation}
The first follows from the maximum degree three and the second
is immediate. For the last, $L+g+h<2L$ whereas $R>4L$.

Define the matrices $A_i,B_i$ by the identities in the variables
$x_i$
\[
 \begin{aligned}
 \sum_i x_i A_i &=
 \Big(\sum_i x_i M_{j(i)}\Big)
 \oplus\bigoplus_i x_i I_{d_i}
 \oplus\bigoplus_{i<j}(x_i-x_j)I_{L_{ij}},\\
 \sum_i x_i B_i &=
 \Big(\sum_i x_i N_{j(i)}\Big)
 \oplus\bigoplus_i x_i I_{d_i}
 \oplus\bigoplus_{i<j}(x_i-x_j)I_{L_{ij}}.
 \end{aligned}
\]
Here the direct sums are block diagonal with rectangular
first block allowed. Use
$U=\sum_i e_i\otimes A_i$ and $V=\sum_i e_i\otimes B_i$.
The private blocks imply linear independence of each list.
The ranks of $A_i,B_i$ are exactly $R$. Condition
\eqref{th15:matrix} gives the conversion with the returned
pair by extending both maps by identities on all diagonal
blocks. A pair can be reused successively, acting trivially
on completed copies. This proves the first three implications
in the order of Theorem~\ref{th15:main}.

For a word $\alpha\in I^n$ write $A_\alpha=\bigotimes_s
A_{\alpha_s}$, and similarly for $B$. If $W$ is any nonzero
matrix space with least nonzero rank $\rho$, the least
nonzero rank in
\[
        \left\{\sum_{\alpha\in I^n} A_\alpha\otimes Z_\alpha:
                          Z_\alpha\in W\right\}
\]
is $R^n\rho$. Equality requires just one nonzero $Z_\alpha$,
of rank $\rho$. Indeed for $n=1$ two nonzero coefficients
already give private blocks of total rank greater than
$R\rho$. With just one coefficient the assertion follows
from multiplication of ranks. Induct by using the corresponding
space on $n-1$ letters as the auxiliary matrix space. The
proof is identical for $B$.

\subsection{How the labels can move into an auxiliary}
Suppose the fourth condition of Theorem~\ref{th15:main} holds
and put $W=W(Y)$, $\rho=p$. Since the first-site ranks on
both sides are equal, the linear map on that site is an
isomorphism on the minimal supports. Contractions at that site
therefore give an invertible linear map $F$ of $K^{I^n}\otimes W$
to itself and common left and right maps $P_0,Q_0$ such that
\begin{equation}\label{th15:transition}
 P_0\left(\sum_\alpha A_\alpha\otimes Z_\alpha\right)Q_0
       =\sum_\alpha B_\alpha\otimes (FZ)_\alpha .
\end{equation}
In detail, the original and resulting families of slices are
linearly independent in the word coordinate. The output
contractions correspond bijectively to the input contractions
by the dual first-site map. Inverting this correspondence
gives $F$. The identification of the two coefficient spaces
permits iteration of $F$. This does not assert that the last
two maps of a restriction can yet be iterated.

Fix $0\ne Z\in W$ of rank $\rho$. Applying the minimum-rank
calculation at every step to \eqref{th15:transition} gives
\[
 F^u(e_\alpha\otimes Z)=e_{\sigma_u(\alpha)}
                         \otimes Z_{u,\alpha},\qquad
 \rk Z_{u,\alpha}=\rho\qquad(u\ge0).
\]
Here $\sigma_0$ is the identity and all $Z_{0,\alpha}=Z$.
A coordinate line of words varies one letter over $I$,
keeping the others fixed.

\begin{lem}[Coordinate lines]\label{th15:lines}
For every $u$ and every coordinate line the output words of
$\sigma_u$ are either all the same, or they vary in just one
position, whose value is the varying input letter. In the
last case the matrices $Z_{u,\alpha}$ on the line coincide.
For each fixed input position the alternative, and the output
position in the variable case, are the same for all its parallel
lines. Different variable input positions use different output
positions. Every remaining output position is constant.
\end{lem}
\begin{proof}
First consider one line with variable letter $i$. At time
zero the matrix of a sum of two of its slices, at letters
$i\ne j$, has rank at most
\begin{equation}\label{th15:pair}
           (2R-2L_{ij}) R^{n-1}\rho .
\end{equation}
Indeed the shared block cancels, the other diagonal blocks
are disjoint, and the main rank is at most $r_i+r_j$.
The same bound holds on the input side at a later step
whenever the line has the variable form in the statement.
If the output words at a step are all the same, the rank
of their pair sum on the output side is
$R^n\rk(Z_{u,\alpha}+Z_{u,\beta})$. Replacing the common
$B$ word by the corresponding $A$ word leaves this rank
unchanged. Thus by induction the bound can be carried across
any number of constant steps by nonincrease under the two
matrix maps.

We prove that the bound on the output side at any step forces
the claimed alternative, completing this induction. If two
output words differ in at least two positions, their column
spaces before tensoring with the auxiliary have intersection
dimension at most $(L+g+h)^2 R^{n-2}$. At each differing
position the only common diagonal part is the shared block
and the main intersection has dimension at most $h$.
Intersections of product subspaces are the products of the
intersections, by choosing bases adapted to each pair of
subspaces. The same estimates hold on rows. After tensoring
with the respective auxiliary matrices both bounds acquire
at most a factor $\rho$. For any two matrices $C,D$,
\[
 \rk(C+D)\ge\rk C+\rk D
 -\dim(\operatorname{col}C\cap\operatorname{col}D)
 -\dim(\operatorname{row}C\cap\operatorname{row}D).
\]
Indeed use the product of the horizontal and vertical
concatenations of rank factorizations and the dimension of
the kernel of the horizontal map. Thus the rank exceeds
\eqref{th15:pair} by \eqref{th15:gaps}. This is impossible.
The case of two differing positions is absent for $n=1$.

A set of words of mutual distance at most one which has two
distinct members lies on a coordinate line. To see this,
fix two distinct words. Changing either outside their unique
differing position gives distance at least two from the other.
For two different output letters $a,b$ on that line with
auxiliary matrices $Z',Z''$, use the private and shared
diagonal blocks at the varying output position. They give the
following lower bound for the pair sum divided by $R^{n-1}$:
\[
 (2R-r_a-r_b-2L_{ab})\rho +L_{ab}\rk(Z'-Z'').
\]
The other $n-1$ output positions have already contributed the
factor $R^{n-1}$. If $Z'\ne Z''$, their difference is a nonzero
element of $W$ and has rank at least $\rho$. Since
$L>2g+2h$, the resulting bound is larger than
$(2R-2L_{ij})\rho$. Thus the auxiliary matrices agree across
any two distinct output letters. When the output is nonconstant,
comparison with a third member of the line gives agreement also
for any repeated output letter. Invertibility of $F^u$ then
makes the correspondence on letters a permutation. The same
inequality now implies $L_{ab}\ge L_{ij}-h$. Since the gap
$g$ exceeds $h$, every tree edge maps to a tree edge. Thus
the permutation is a tree automorphism and is the identity.
This proves the assertion for each line and justifies the
induction on the steps.

Consider two parallel lines with the fixed letters differing
at just one position. Their outputs at corresponding letters
have distance at most one, by the result already proved on
the transverse lines. Suppose the first output line varies
at position $a$ and the second is a constant word. That
word agrees off $a$ with the first line, since otherwise it
has distance at least two from some member. For all but one
input letter the two outputs differ. On those transverse
lines the auxiliary matrices agree. At least two members of
the second line therefore have the same word and the same
matrix, contrary to injectivity. Thus both lines vary.
If they vary at different positions, choose a letter differing
from the two fixed letters at these positions. It gives
distance at least two. The positions therefore agree.
Changing the other letters one at a time proves the uniformity
assertion. Two variable input positions cannot use the same
output position, since this would require equality of two freely
chosen letters. An unused output position is constant along
every coordinate line, hence on the whole word set.
\end{proof}

Exact return requires recovering the same labels after the word operations.

\begin{lem}[Return of the words]\label{th15:return}
For some $u>0$ all words return to themselves, with the
same auxiliary matrix of rank $\rho$ for every word. At every
intermediate time, the rank in \eqref{th15:transition} is
preserved on each linear combination of the initial slices
$A_\alpha\otimes Z$ in which each position is allowed to vary
only among copies of a single original label, fixed separately
at that position. These rank assertions for combinations hold
also after extending the coefficient field.
\end{lem}
\begin{proof}
Choose a functional $\ell$ on $W$ with $\ell(Z)=1$. The scalar
sequence
\[
 b_u=\prod_{\alpha\in I^n}
        (e_\alpha^*\otimes\ell)F^u(e_\alpha\otimes Z)
\]
is a matrix coefficient of the powers of $F^{\otimes m^n}$.
Its characteristic polynomial has nonzero constant coefficient
by invertibility. Thus $b_0=1$ and the Cayley--Hamilton
identity imply $b_u\ne0$ for some positive $u$. This requires
$\sigma_u(\alpha)=\alpha$ for every $\alpha$. By
Lemma~\ref{th15:lines} the auxiliary matrices are then identical
on every line and therefore identical everywhere.

Consider a combination of the indicated kind. At each time
and in each output position the letters in it are copies of
one original label, by Lemma~\ref{th15:lines}. Passing from
the output $B$ matrices at this time to the identically indexed
input $A$ matrices preserves the rank of the combination.
Indeed on the main block there are common left and right
maps between these two fixed matrices of equal rank, in both
directions. Use identities on all the other blocks and tensor
these maps over the positions. They work for the entire
combination regardless of its auxiliary matrices. The actual
transition \eqref{th15:transition} never increases rank.
At time $u$ every word has returned and the common auxiliary
has the initial rank. The final rank therefore equals the
initial one, so every inequality was an equality. This argument
applies to all scalar combinations after any field extension.
It only uses the already determined words and auxiliary
matrices over $K$.
\end{proof}

\subsection{Extracting a common matrix factor}
We next isolate a matrix block intrinsically, even when its two
complementary spaces have moved under a restriction. If
$C$ is a matrix, write $\operatorname{col}C,\operatorname{row}C$
for its column and row spaces. They have a canonical perfect
pairing
\[
          \beta_C(Cx,y^tC)=y^t Cx .
\]
Both well-definedness and perfection follow by writing $C$
in a rank factorization. Suppose $D,E$ are subspaces of
$\operatorname{col}C,\operatorname{row}C$ on which this pairing
is perfect. There is a unique matrix supported on $D,E$
whose pairing there is the restriction of $\beta_C$.
Indeed in a basis of $D$ and the dual basis of $E$ for the
restricted pairing the matrix is the sum of corresponding
column times row products. We call this the extracted matrix.
If left and right maps are injective on the respective
supports of $C$, the images of $D,E$ give the image of the
extracted matrix, since the pairing is transported by these
maps. The pairing on a tensor product of matrices is the
product pairing, as can be checked on simple vectors.

\begin{lem}[Extraction from equal-rank sums]\label{th15:extract}
Suppose a family of matrices $C_b$ is sent by common left
and right maps to $D_b$ and that for an indeterminate linear
combination $\sum_b z_b C_b$ the rank is unchanged. Suppose
this initial generic rank equals both the dimension of the
sum of its family of column spaces and the dimension of the
sum of its family of row spaces. Then the maps carry the
intersections of the respective spaces onto the corresponding
intersections on the output, and preserve the pairings of
every member on these intersections. In particular the
extraction just described commutes with the maps when defined.
\end{lem}
\begin{proof}
The generic combination has full column and row spaces in
the indicated sums over $K((z_1))\cdots((z_l))$, or simply
over the rational function field in its coefficients.
Preservation of rank forces both maps to be injective on the
corresponding sums, hence already over $K$. An injective map
commutes with intersections, and the two maps take the spaces
of each member onto the corresponding output spaces by rank
preservation. The pairing assertion follows from the defining
identity.
\end{proof}

We record its application to the diagonal blocks. In one
position use the three copies of one original label. In the
generic linear combination of their $A$ matrices every used
private or shared diagonal block has nonzero scalar coefficient.
The main block is a nonzero multiple of the fixed $M_j$.
Thus the generic rank equals both sum dimensions in
Lemma~\ref{th15:extract}. No private or shared block occurs in
all three copies. The intersections are precisely the main
column and row spaces, and the extracted matrix at each member
is $M_j$ in that block. The same facts hold with $B,N_j$.
For the family of all products of such lists in several
positions, allowing a singleton matrix at any other position,
the sum spaces and the intersections are the corresponding
tensor products. For the sums use multilinearity, and for
intersections first intersect while varying just one position,
then continue through the positions. The generic rank still
equals the two sum dimensions, since one can specialize the
generic combination to the product of the individual generic
combinations with separate indeterminates. The extracted
matrix is the product of the extracted matrices and the fixed
factors. Each assertion remains true with an additional fixed
auxiliary matrix.

\begin{proof}[Conclusion of Theorem~\ref{th15:main}]
Take the first positive time $l$ at which $\sigma_l$ is
nonconstant, which exists by Lemma~\ref{th15:return}.
At all strictly intermediate times the output word $\gamma$
is common to every initial word. Choose fixed left and right
maps sending $B_\gamma$ to $A_\gamma$, possible since
both have rank $R^n$, and leave the auxiliary untouched.
These maps allow the next application of \eqref{th15:transition}.
Hence the passage from time zero to time $l$ is realized by
common left and right matrices. This reuse of the same
matrix factor avoids multiplying the auxiliary dimension by
the rank of an intermediate word.

Choose an input position which is variable at time $l$, and
move it and its corresponding output position to the front
by separate permutations. At all other input positions vary
the letters independently among the three copies of the
rank-one anchor $o$. Write $\beta$ for such a tuple of
$n-1$ copies. If $n=1$ this is the empty tuple. The common
matrices just constructed take
\begin{equation}\label{th15:special}
       A_i\otimes A_\beta\otimes Z
                      \longmapsto B_i\otimes W_\beta
                      \qquad(i\in I).
\end{equation}
Here $W_\beta$ combines the other output slots with their
auxiliary matrix. It is independent of $i$ by
Lemma~\ref{th15:lines}. For each fixed $i$ every combination
over $\beta$ preserves rank by Lemma~\ref{th15:return}.

Apply Lemma~\ref{th15:extract} over this family for fixed $i$.
The intersections on the input extract
\[
         A_i\otimes M_o^{\otimes(n-1)}\otimes Z
\]
with all anchor matrices in their main blocks. On the output
the intersections are the column and row spaces of $B_i$
tensored respectively with $\bigcap_\beta\operatorname{col}
W_\beta$ and $\bigcap_\beta\operatorname{row}W_\beta$.
Fix any one $\beta$ for the extraction. Since the product
pairing on the intersections is perfect, its factor on the
two latter intersections is perfect as well. Indeed a kernel
on either side would give a kernel after tensoring with
the nonzero paired spaces of $B_i$. The extracted output
is consequently $B_i\otimes W_*$ with $W_*$ independent of
$i$. Its rank is $R\rho$ by the input rank, so
$\rk W_*=\rho$. Both remaining auxiliary factors have rank
$\rho$. Use a rank factorization on the input and a compression
to an identity on the output to obtain common maps taking
$A_i\otimes I_\rho$ to $B_i\otimes I_\rho$ for all $i$.

Finally take the three copies of each original label and
apply Lemma~\ref{th15:extract} again. The generic combination
has matching rank on both sides since the diagonal blocks
are the same and $\rk M_j=\rk N_j$. Extraction leaves
$M_j\otimes I_\rho$ and $N_j\otimes I_\rho$ in the main
blocks. Restricting the common input maps to the main blocks
and projecting their outputs to the main blocks gives
\eqref{th15:matrix} for every $j$ with $p=\rho$. This proves
the last implication. Since a matrix slice of $Y$ has rank
at most either of its last two local ranks, and $E_p$ realizes
both ranks equal to $p$, the minimality statements follow.
\end{proof}

\subsection{Arithmetic consequences in fixed format}
The first local rank in our construction is the same on
both sides. This is a genuine restriction on the input family
in the following complexity result. It is also what makes it
possible to iterate the map on word coefficients.

\begin{cor}[A realization of spectra of auxiliary dimensions]\label{th15:systems}
Given any finite system of polynomial equations in
noncommuting square matrices of one unknown size over a field
$K$, there is a pair $U,V$ on three sites for which the
possible minimum slice ranks of successful catalysts, at
\emph{each} common power, are exactly the positive solution
dimensions of the system. Every such value is attained by
an auxiliary on the last two sites alone.
\end{cor}
\begin{proof}
Use the matrices in Proposition~\ref{ca14:compile}, before
adjoining its five-site labels. The displayed matrices have
matching ranks one or three over any field. In the forward
direction the formulas on the distinguished columns and rows
and on the variable columns and rows give
\eqref{th15:matrix} at the solution size. In the reverse
direction the first three labels of that equation already
have the common identity factor. Normalizing by the three
invertible diagonal blocks as in Proposition~\ref{ca14:compile}
gives the prescribed values on all variable columns and
rows. The two remaining kinds of labels then impose the
linear relations and the ordered products. These substitutions
are identities in matrix algebra over $K$, with no use of
algebraic closure, division by a fixed integer or selection
of generic elements of $K$. Apply Theorem~\ref{th15:main}
with $h=3$.
\end{proof}

We now fix the local dimensions and vary the arithmetic instance along a line.

\begin{thm}[A fixed-format undecidable line on three sites]\label{th15:arith}
There are three-site tensors $U_0,U_1,V$ of one fixed format
with strictly positive integer entries and
$\operatorname R(U_1)=1$ with the following properties.
Write $U(t)=U_0+tU_1$ for a positive integer $t$.
\begin{enumerate}
\item Over every characteristic-zero field the same
RE-complete set of $t$ is recognized by exact conversion of
$U(t)$ to $V$ with an arbitrary finite nonzero returned
three-site tensor. The set stays the same on replacing both
tensors by any common positive power, or existentially
quantifying the power. No unassisted common power works
for any $t$.
\item For every $t$ one has a degeneration with output
$V+zB$ for a fixed error tensor $B$ at that $t$. Moreover
for every $p\ge1$ there is an integral restriction
\[
 V\bp E_p\ord (U(t)\bp E_p)\oplus D_3(1).
\]
The extra label is unnecessary modulo $p$ for $p\ge2$.
All the planar price comparisons of
Theorem~\ref{lo14:hard} hold on these three sites with the
pair on the last two. On positive instances some single
pair works integrally over $\Z$.
\item No computable bound in terms of the input suffices
for the least possible maximum local rank of the catalyst
on all positive instances, even if the common power may
be chosen freely.
\end{enumerate}
\end{thm}
\begin{proof}
Use exactly the equations in the proof of
Theorem~\ref{un14:main}, including the dummy length two and
the central idempotent $J$. In characteristic zero the
trace on $\ker J$ forces $J=I$. The arithmetic dimensions
are precisely the positive sums in Theorem~\ref{un14:dprm}
with the extra factor two. They agree over all such fields
and every one is realized over the integers. Apply
Corollary~\ref{th15:systems} at each power. A scalar solution
is impossible, so a one-dimensional auxiliary cannot work.
Ordinary unassisted conversion is the same as conversion
with such an auxiliary. For rational input tensors and witnesses over $\C$,
existence of a finite catalyst is recursively enumerable by
the polynomial tests in the proof of Theorem~\ref{ca14:main}.
In our fixed family the integral description gives the same
enumeration over each characteristic-zero field. No decision
procedure for arbitrary complex constants is being assumed.

Only the label for $Z=tI$ varies in the original list of
matrices, with coefficient $-a_1 b_2$. In the three-site
construction the direction is the sum of the three first
basis vectors belonging to copies of this label, tensored
with $-a_1 b_2$ in the main block. This is rank one.
To obtain the degeneration use the scalar maps setting all
variables to zero in the construction of
Proposition~\ref{ca14:compile}. Apply the left and right
diagonal maps of the proof of Theorem~\ref{ca14:main} on
the main output, leaving all added blocks unchanged. Only
the errors at the affine relations survive, each multiplied
by $z$. The trial assignment of Theorem~\ref{un14:main}
in size $p$ satisfies every equation except the one linear
relation with error $\pm p$ times the last diagonal projector.
As in the proof of Theorem~\ref{lo14:hard}, the resulting
tensor error is a single product divisible by $p$. Indeed
in the new labels its first factor is the sum over the
three copies, its matrix factor $E_{12}$ and its auxiliary
matrix factor the last diagonal projector, up to the scalar.
Thus one extra product corrects the error and reduction
modulo $p$ kills it. For either price $\Pi$ with full width
$w$ and positive pair width $b$, the extra label gives
\[
 \Pi(V)\le w\log\!\left(e^{\Pi(U(t))/w}+p^{-b/w}\right).
\]
Sending $p$ to infinity proves all the comparisons.

To arrange the coefficient conditions, pad the target to the
source format with zeroes. At one copy of the varying label
use its coordinate covector and the two primitive integral
covectors $(1,0,1)$ and $(0,-1,1)^t$ on the distinguished
matrix coordinates, extended by zero. They give value one
on both the constant source and the direction. Complete
these first rows to integral unimodular bases and add
sufficiently large multiples of the first row to every other
row at its site, as in Theorem~\ref{un14:main}. For the
target start independently at any coordinate with value one.
The basis changes and their inverses are integral. This
preserves the assertions on local maps, and the operations
do not change $\rho$ of a possible auxiliary.

Finally a computable upper bound on the local ranks would
bound the possible least matrix size by the first implication
back to \eqref{th15:matrix}, at any chosen power. For each
size up to this bound, test the finite polynomial system over
$\C$. This is decisive over every characteristic-zero field
for the present system by the integral realization. It
contradicts the undecidability of the chosen set.
\end{proof}

The construction separates exact return from every common power in a three-party system.

\begin{cor}[Three-party separation at every power]\label{th15:strict}
For each integer $b\ge2$ there are three-site tensors over
the integers such that over every characteristic-zero field
the feasible minimum slice ranks at each common power are
exactly the positive multiples of $b$. One can take an
affine line of a single fixed format for all $b$.
In particular over $\C$ one has a three-party example of
stochastic pure-state conversion with a returned rank-two
pair and with no unassisted success at any common power.
\end{cor}
\begin{proof}
Use $G(t,n)=n-t$ in Theorem~\ref{un14:dprm} at $t=b$,
without the dummy variable. Its spectra of dimensions are
the indicated multiples, so Corollary~\ref{th15:systems}
applies. The affine and positivity arguments of
Theorem~\ref{th15:arith} apply unchanged. Take $b=2$ for
the last conclusion.
\end{proof}

This gives the strict converse separation for
\cite[Theorem~10]{ex12:cat} in the smallest possible number
of sites. At two sites rank is a complete restriction test,
by matrix factorization, and ranks multiply. Thus a returned
nonzero matrix cancels in the rank inequality, and a successful
common power also implies the same inequality at one copy.
The same fact settles the number-of-sites threshold for
undecidability of pure exact return on rational inputs.

\subsection{Undecidability in every characteristic}
For a fixed format the prime field is finite in positive
characteristic. To state an undecidability result uniform
in the ground field we now allow the format to vary. We
use the finite quotient problem of Bridson and Wilton
\cite{th15:BW}. The underlying equivalence with nontrivial
linear representations is a classical consequence of
Mal'cev's residual finiteness theorem, also discussed in
\cite{th15:Segal}. We give the reduction explicitly because
a polynomial equation in matrices must test nontriviality
without mentioning a particular entry or the unknown size.

\begin{thm}[One list of inputs over all fields]\label{th15:allfields}
There is a computable assignment of a pair of integral
three-site tensors to each finite group presentation, with
entries in $\{-1,0,1\}$. Over \emph{every} field the
resulting conversion admits a finite nonzero catalyst if
and only if the presented group has a nontrivial finite
quotient. The same holds at every common power. Every input
fails the unassisted common-power test. In particular the
unrestricted exact three-site problem is undecidable over
each field, including $\mathbf F_2$.
\end{thm}
\begin{proof}
For a presentation with generators $g_i$ introduce square
matrix variables $X_i,X'_i$ with both products $X_iX'_i$
and $X'_iX_i$ equal to the identity. Impose the relators
with these matrices. With two pairs of additional variables
per generator impose
\[
    \sum_i\sum_{a=1}^2 C_{ia}(X_i-I)D_{ia}=I .
\]
Also impose the matrix-unit relations on four further
variables $F_{ij}$, $1\le i,j\le2$:
\[
 F_{ij}F_{kl}=\delta_{jk}F_{il},\qquad F_{11}+F_{22}=I .
\]
These last variables need not commute with the others.
They force the dimension to be even, since the complementary
idempotents have isomorphic images under $F_{12},F_{21}$.
They exist at every even size.

Given a nontrivial finite quotient, take two copies of its
regular permutation representation. Some generator acts by
cycles of length $a\ge2$. The kernel of its difference from
the identity has dimension one per cycle over any field,
including characteristic dividing $a$, since its vectors
are exactly the constant vectors on each cycle. Thus
$X_i-I$ has rank at least half the dimension. For a matrix
of rank $r$ every matrix of rank at most $r$ is obtained
by left and right multiplication, by factoring through
the rank normal form. The identity is the sum of two
projectors each of rank half the even dimension, so this
one generator supplies the two terms and all others may
be zero.

Conversely a solution has at least one nonidentity generator.
Take the subring of the field generated over the prime ring
by all entries of these generators and their inverses,
including the reciprocal of one nonzero entry of a difference
$X_i-I$. Modulo any maximal ideal the residue field is finite.
Indeed the residue field is finitely generated as a ring.
In positive characteristic it is then a finite extension of
the prime field by Zariski's lemma. In characteristic zero it
would be finitely generated as a $\Q$-algebra and thus a
number field by the same lemma. Clearing denominators in
the finitely many ring generators would put the whole field
inside its ring of integers localized at a single nonzero
integer $D$. This is impossible since $1/\ell$ is outside
that ring for every prime $\ell\nmid D$. The residue matrices
therefore give a nontrivial finite image, as the chosen entry
remains invertible.

Name intermediate sums and products by fresh variables and
use copies tied by equality when an addition would repeat a
variable. Thus the linear constraints have coefficients and
constant terms in $\{-1,0,1\}$. In the labels of
Proposition~\ref{ca14:compile} the distinguished entries
and variable entries in a linear relation have separate
positions. The product label has unit entries at distinct
positions, even for repeated variables, since $u_x,u'_x$
are separate and $v_x^*,w_x^*$ are separate. All added
diagonal blocks have entries of the indicated kind. This
gives the same integral tensor pair before passing to each
field. Corollary~\ref{th15:systems} proves the equivalence
and the even-size obstruction. The undecidability theorem
of Bridson and Wilton completes the proof.
\end{proof}

The result concerns arbitrary input formats and exact return.
The common-power criterion and the three-site decision problem
for a prescribed diagonal source with arbitrary return require
separate analysis. The added blocks here have essential
overlaps, and the resulting sources are not prescribed
diagonals.

\begin{cor}[Binary entries in every characteristic]\label{th15:binary}
The conclusion of Theorem~\ref{th15:allfields} holds with
both tensors having entries in $\{0,1\}$ over the integers.
\end{cor}
\begin{proof}
In the matrix equations introduce $H=-I$ and express any
required identity variable $J$ by $J+H=0$. Realize negation
of $X$ by adjoining $Y$ with $X+Y=0$. Realize a copy of a
variable by two successive negations. Thus additions,
equalities and subtraction can use only sums of distinct
variables equated to zero, together with $H=-I$ and the
unchanged product gates. For the linear labels in
\eqref{ca14:add} this gives unit entries at distinct
positions, since the constant $c=-1$ produces $+a_1b_2$.
All other main labels already have binary entries.

In both lists defining the three-site tensors replace every
shared block $(x_i-x_j)I_{L_{ij}}$ by
$(x_i+x_j)I_{L_{ij}}$. In Lemma~\ref{th15:lines} use the
difference of the two slices everywhere in place of their
sum. The shared block again cancels on the input and
contributes $L_{ab}\rk(Z'-Z'')$ on the output after the
other slots are removed. The row and column intersection
inequality for a difference follows by negating its second
matrix. All generic linear combinations used for extraction
still have nonzero scalar coefficient at every occupied
diagonal block. These changes prove the same equivalence
in Theorem~\ref{th15:main} and finish the binary reduction.
\end{proof}

\subsection{Eventual prime behavior of the least catalytic dimension}
\label{th15:primes}
The integral line in Theorem~\ref{th15:arith} passes every
congruence test if the auxiliary can vary with the modulus.
There is more information in the least dimension needed at
each prime. We can make this dimension have only two possible
eventual behaviors, with a fixed positive gap between the
normalized limits. This gives an undecidability statement for
a sequence of individually computable local minima.

For integer three-site tensors $U(t),V$ define $m_p(t)$ to
be the least maximum local rank of a successful catalyst
over $\mathbf F_p$ after reduction modulo $p$. Write
$m_0(t)$ for the corresponding minimum over $\C$, using
infinity in the absence of a catalyst. Consider only the
constructions of Corollary~\ref{th15:systems}. By
Theorem~\ref{th15:main} these minima are unchanged on passing
to any common power, or requiring a pair on the last two sites.
They can be computed by the matrix equations at the respective
sizes when there is a known finite bound over a finite field.

\begin{lem}[Short representations in characteristic $p$]\label{th15:short}
Use the truncated raising and lowering systems of
Theorem~\ref{un14:dprm}, imposing finitely many polynomial
equalities on the central variables, with the additional
central idempotent and equation $BA-AB=I-J$ of
Theorem~\ref{un14:main}. All original equations are imposed
on the $J$ part, with the parameter equation unconditional.
Over any field of characteristic $p$, there is a representation
of dimension $p$. In dimensions strictly less than $p$, the
possible positive dimensions are exactly the nonempty sums
less than $p$ of the products of chain lengths for which
the central equations hold modulo $p$. Here the lengths are
positive ordinary integers and the products and sums for the
dimension count are ordinary integer operations.
\end{lem}
\begin{proof}
In dimension $p$ use the trial representation on $J=0$ of
Theorem~\ref{un14:main}. If the dimension is less than $p$,
the trace on $\ker J$ forces $J=I$. Forget the extra
operators $A,B$ in the commutator equation. Take a composition
series for the original chain operators and their central
variables after extension to an algebraic closure. On a simple
factor all central variables act as scalars. For each chain,
the generalized eigenspaces of $L_i=A_iB_i$ shift by $1$
under $A_i$ and by $-1$ under $B_i$. A full orbit of translation
by one now has $p$ distinct elements, hence cannot lie in
the spectrum in the given dimension. Both operators are
therefore nilpotent. As in Theorem~\ref{un14:dprm} take a
nonzero vector killed by all the $B_i$. Every maximal chain
length $n_i$ from this vector is positive and strictly less
than $p$. Thus $n_i$ is nonzero in the field, so the equation
at the final vector and the idempotent relation force the
central parameter of the chain to be $n_i$. The joint
eigenvalue tuples with entries from $0$ to $n_i-1$ are
distinct and the lowering factorials are nonzero. The same
invariant-span argument gives the full product of the lengths
as the dimension of the simple factor. Conversely the integral
chain models reduced modulo $p$ and their direct sums realize
every allowed dimension, with $J=I$ and the extra $A,B$ zero.
All these models already exist over the prime field.
\end{proof}

Reduction at a prime retains only part of the arithmetic information. We compare these tests simultaneously.

\begin{thm}[An undecidable dichotomy along all primes]\label{th15:dichotomy}
There is a fixed line of strictly positive integral
three-site tensors as in Theorem~\ref{th15:arith} for which
$1\le m_p(t)\le p$ for every prime and every positive
integer $t$. For each single $t$ one has, for all sufficiently
large primes,
\[
 m_p(t)=
 \begin{cases}
     m_0(t),&m_0(t)<\infty,\\
     p,&m_0(t)=\infty .
 \end{cases}
\]
The set of $t$ for which the first case holds is RE-complete.
In particular deciding whether
$\lim_{p\to\infty}m_p(t)/p$ is zero or one is impossible
by an algorithm terminating on all inputs, although every
individual $m_p(t)$ is computable. The same values hold over
every extension field of $\mathbf F_p$.
\end{thm}
\begin{proof}
Take a polynomial $G(t,n_1,\ldots,n_l)$ representing an
RE-complete set through its positive integral zeros as in
Theorem~\ref{un14:dprm}. Put
\[
 D=\max(1,\deg_{n_1}G,\ldots,\deg_{n_l}G),\qquad e=D+1.
\]
For each $i$ take $e$ commuting copies of its chain group
and require equality of their central parameters. Use one
additional chain with length prescribed to be two. Include
the central idempotent and commutator of
Lemma~\ref{th15:short}. Apply the three-site construction
to these fixed equations with the single input $Z=tI$.
The proof of Theorem~\ref{th15:arith} still applies, as all
new equalities are polynomial equations on central variables
and have integral chain models. In characteristic zero the
least dimension is
\[
 m_0(t)=\min_{G(t,n)=0,\ n_i>0}
                     2\left(\prod_i n_i\right)^e .
\]
In characteristic $p$ a simple factor of dimension less
than $p$ has equal lengths in each group of copies, since
all lengths are positive and less than $p$. For odd $p$
the last chain length is two. Consequently
\[
 m_p(t)=\min\left(\{p\}\ \cup\
 \left\{2\left(\prod_i n_i\right)^e:
        n_i\in\Z_{>0},\quad G(t,n)\equiv0\pmod p\right\}\right).
\]
Indeed only products less than $p$ need be considered inside
the second set. The formula holds also for $p=2$ since
there is then no allowed chain of length below $p$ with
central parameter two. Taking sums cannot lower the minimum.

Let $C_t$ be one plus the sum of absolute values of the
coefficients of $G(t,\cdot)$. For any candidate smaller
than $p$,
\[
      |G(t,n)|\le C_t\left(\prod_i n_i\right)^D
                  \le C_t p^{D/e}<p
                  \qquad(p>C_t^e).
\]
Hence for all these primes the congruence is equivalent to
an actual integer zero in the relevant range. We obtain
$m_p(t)=\min(p,m_0(t))$ above the explicit threshold $C_t^e$.
This proves the assertions, since the search for products
below $p$ is finite. No ineffective estimate on the size of
the first prime with a particular behavior is used.
\end{proof}

\subsection{A prime distribution with a continuous part}
The same dimension calculation realizes an arithmetic distribution
that is not concentrated on finitely many values. It uses the
equidistribution theorem of Duke, Friedlander and Iwaniec
\cite{th15:DFI} and T\'oth \cite{th15:Toth} for irreducible
quadratic polynomials. Here the distribution theorem for the
roots is an input. We derive a result about the least
dimensions in the full exact catalytic problem.

\begin{thm}[A family of prime distributions]\label{th15:distribution}
Fix $b\ge2$ and an integer $a$ that is not a square.
There is a fixed-format line as in Theorem~\ref{th15:arith},
with $1\le m_p(t)\le p$ for every prime, such that the
empirical measures of the normalized minima converge weakly
as follows:
\[
 \frac1{\pi(x)}\sum_{p\le x}\delta_{m_p(t)/p}
 \ \longrightarrow\
 \begin{cases}
  \delta_0,&m_0(t)<\infty,\\[2pt]
  \displaystyle\frac1b\,\mathrm{Unif}[0,1]+
                   \left(1-\frac1b\right)\delta_1,
                        &m_0(t)=\infty .
 \end{cases}
\]
Here $\pi(x)$ counts primes. The first case holds for an
RE-complete set of parameters. Thus the limiting mean exists
on every input, yet it is undecidable whether it equals zero
or $1-1/(2b)$. Even the case $b=2$ has a gap of $3/4$.
\end{thm}
\begin{proof}
Use the repeated chains in Theorem~\ref{th15:dichotomy},
replace the prescribed length two by $b$, and add one chain
with central variable $X$. Replace the equation on the
central polynomial by
\[
                     G(Z,N_1,\ldots,N_l)(X^2-aI)=0 ,
\]
where $N_i$ is one central variable from each group of equal
copies. On each simple factor this is an ordinary scalar
product. Since $a$ is not an integer square, the characteristic-zero
minimum is the same formula as before with $b$ replacing two,
taking length one for the added chain. If finite, it is an
upper bound for every modular minimum, so the first limit follows.

Suppose the characteristic-zero minimum is infinite. For
$p>\max(b,C_t^e)$ the congruence on the first factor cannot
hold in dimension less than $p$, by the same coefficient
bound. Thus in that dimension the added length $r$ must
satisfy $r^2\equiv a\pmod p$, and all other free lengths
can be one. Outside the finite set of primes dividing $2a$,
the quadratic has either no root or two roots $r,p-r$ in
$\{1,\ldots,p-1\}$. Therefore
\[
 \frac{m_p(t)}p=
 \begin{cases}
 1,&\text{no root},\\
 \min(1,b\,r/p,b(1-r/p)),&\text{two roots}.
 \end{cases}
\]
The quoted quadratic-root theorem states, for every continuous
function $f$ of period one,
\[
 \lim_{x\to\infty}\frac1{\pi(x)}
   \sum_{p\le x}\ \sum_{\substack{0\le r<p\\r^2\equiv a\ (p)}}
        f(r/p)=\int_0^1 f(u)\,du .
\]
Taking $f=1$ shows that the primes with two roots have density
one half. For continuous $\varphi$ on $[0,1]$ take
$f(u)=\varphi(\min(1,bu,b(1-u)))$ on this interval, extended
periodically. At the two roots the values coincide. The
limiting integral against the empirical measures is therefore
\[
 \tfrac12\varphi(1)+\tfrac12\int_0^1 f(u)\,du
       =\left(1-\tfrac1b\right)\varphi(1)
              +\tfrac1b\int_0^1\varphi(u)\,du .
\]
This proves the second limit. The means follow by taking
$\varphi(u)=u$, and the decision statement follows from the
choice of $G$.
\end{proof}

The result uses the distribution of roots to evaluate the
cost of a returned tensor. It is independent of the adelic
comparison hypotheses. In particular it does not settle a
higher-degree equidistribution question. It distinguishes a
global decision from a local statistic even for families in
which every individual modular conversion has an explicit
finite search bound.

\section{A fixed first site of dimension five}\label{tr15:sec}
The first site can be bounded independently of the number of
equations to be encoded. We give a second construction which
combines many equations in five matrix slices. Additional diagonal entries distinguish
the coefficients under a return of completely arbitrary form. The argument also gives an
obstruction that survives passage to every common power.

\begin{thm}[Five slices]\label{tr15:main}
Given any finite system of noncommutative polynomial equations
over $\Q$ in square matrices of a common positive size, one can
effectively construct two three-site tensors $T,S$ over $\Q$
of first local rank five with the following properties.
Work over $\C$.
\begin{enumerate}
\item At every $p\ge1$ the conversion $S\bp E_p\ord T\bp E_p$,
with the pair on the last two sites, is equivalent to a solution
of size $p$.
\item For any finite nonzero three-site tensor $Y$ write $\rho(Y)$
for the least rank of a nonzero matrix obtained by contraction
at its first site. If
$\pow Sn\bp Y\ord\pow Tn\bp Y$ for some $n\ge1$, there is a
solution of size $\rho(Y)$. At every common power the least
solution dimension is the minimum of either of the last two
local ranks of a successful catalyst. A pair realizes both
minima simultaneously.
\item There is a degeneration from $T$ to $S$ with just one
linear error term. If the only varying input is an equation
$Z=tI$, the target is constant and the source varies on an
affine line with rank-one direction.
\end{enumerate}
The arithmetic systems of Theorem~\ref{un14:dprm} give these
conclusions over every field of characteristic zero, with
$\rho$ in this statement computed over its algebraic closure.
\end{thm}

The proof has two parts. We first prescribe simultaneous left
and right maps on five matrices. Then we force them using only
ordinary three-site restriction. The first step uses the same
three distinguished positions as Proposition~\ref{ca14:compile},
but replaces scalar positions by rectangular blocks. The second
uses a finite configuration of projective lines, with no
additional site to record their directions.

\subsection{Putting a system in a rectangular matrix}
An elementary change of presentation replaces the system by
equations of the forms $X+Y=Z$, $XY=Z$, $X=Y$ and $X=cI$.
Introduce one new variable for each intermediate value. Scalar
coefficients are constant variables and a negative sign can
be implemented by addition to zero. The unit is prescribed.
These operations preserve existence in every size. We allow
the one extra input $Z=tI$ and no other occurrence of $t$.

\begin{lem}\label{tr15:rect}
There are positive integers $r,s$ and rational scalar arrays
\[
 H_L,B\in\operatorname{Mat}_{r,r},\quad
 H_R,A\in\operatorname{Mat}_{s,s},\quad
 C\in\operatorname{Mat}_{s,r},\quad D\in\operatorname{Mat}_{r,s}
\]
such that at every size $p$ the system is equivalent to
\begin{equation}\label{tr15:ric}
 H_L X=X H_R,\qquad -XCX+BX+XA+D=0 .
\end{equation}
Here $X$ is an $r$ by $s$ array of $p$ by $p$ blocks. Each
scalar in a fixed array denotes that scalar times $I_p$.
The two diagonal matrices $H_L,H_R$ can be taken integral.
Only one entry of $D$ varies in the parameter case. The claim
also holds over any commutative ring in which the differences
of distinct chosen diagonal values and the denominators of
the data are units. The forward construction only needs the
denominators to be units.
\end{lem}
\begin{proof}
Use row labels $1,\ldots,r$. Each label $i$ owns either one
column or two consecutive columns, constituting a set $J_i$.
The sets partition the $s$ columns. Give row $i$ and every
column of $J_i$ the same diagonal value $i$. The first equation
says exactly that row $i$ is zero off $J_i$. Write $X_i$ for
its remaining block row. The portion of the second equation
in row $i$ and columns $J_j$ is
\[
 -X_i C_{J_i,j} X_j+B_{ij}X_j+X_i A_{J_i,J_j}+D_{i,J_j}=0 .
\]
The coefficients displayed for different ordered pairs $(i,j)$
are independent. Unused coefficients are zero.

Give each variable a one-column row. An additional one-column
row can be set equal to any such row by using $A=1,B=-1$ in
their ordered pair of positions. At $(i,i)$ a prescribed value
$cI$ for a one-column row uses $A=1,D=-c$. Use new copies if
a position has already been used. Each gate has its own
two-column row $i$ and three new one-column rows, each tied to
its variable by the preceding copy equation. Two of these, at
indices $a,b$, prescribe the two components of $X_i$ by using
$A_{J_i,J_a}=(1,0)^t$, $A_{J_i,J_b}=(0,1)^t$ and both relevant
$B$ entries equal to $-1$. For addition take $X_i=(X,Y)$
and the third row $X_j=Z$. Use $A_{J_i,J_j}=(1,1)^t$ and
$B_{ij}=-1$. For multiplication take $X_i=(X,Z)$ and $X_j=Y$.
Use $C_{J_i,j}=(1,0)^t$ and $A_{J_i,J_j}=(0,1)^t$. The latter
entry of the array equation is $-XY+Z=0$ with exactly this
order of factors. This construction works even for repeated
variables. The distinct copies prevent conflicting prescriptions.
The parameter is used once in a constant prescription. A free
unused row may be added to ensure positive dimensions.
\end{proof}

We now convert the rectangular equations to simultaneous matrix
images of equal rank. To avoid conflict with the integer $r$,
let $k=2r+s$. In $k$ coordinates take three disjoint coordinate
inclusions $L,G,F$ of respective widths $r,r,s$. In formulas
with input and output spaces of different sizes we use them
also in enlarged coordinate spaces, including them in the first
$k$ positions. A transpose in these formulas is a coordinate
projection. Enlarge the column space by two sets of $s$ positions
with inclusions $U,Z$, and the row space by two sets of $r$
positions with inclusions $V,W$. Thus the source matrices have
format $(k+2s)\times(k+2r)$. Put
$J=LL^t+GG^t+FF^t$ in that format.

\begin{lem}[Five simultaneous images]\label{tr15:five}
Set $N_i=I_k$ for $0\le i\le4$ and take
\begin{align*}
 M_0&=J,\\
 M_1&=J+UF^t+LV^t,\\
 M_2&=J+UH_R F^t+L H_L V^t,\\
 M_{2+\tau}&=L(L^t+\tau W^t)+(G+\tau UC)(G^t+\tau V^t)\\
  &\qquad +(F+\tau Z)F^t
       +\tau(\tau-1)\big(-LBV^t+(UA+LD)F^t\big)
          \qquad(\tau=1,2).
\end{align*}
All five matrices have rank $k$. At size $p$ the equations
\[
        P(M_i\otimes I_p)Q=N_i\otimes I_p \quad(0\le i\le4)
\]
for common rectangular $P,Q$ are equivalent to \eqref{tr15:ric}.
\end{lem}
\begin{proof}
The first three matrices are sums of $k$ column times row
products, with any added columns and rows modifying different
groups of products. The upper left minor is the identity.
The last two matrices also have $k$ products, by absorbing
the last two corrections into the terms with left factor $L$
and right factor $F^t$. Their leading minor is
$I_k+\tau(\tau-1)LDF^t$, invertible since $F^tL=0$.

Suppress the tensor factors $I_p$. The leading square blocks
of $P$ and $Q$ multiply to the identity by the $M_0$ equation.
Multiplying the two maps at the output by inverse changes of
basis therefore normalizes both leading blocks to identities
and leaves every target unchanged. The $M_1$ condition reads
$(PU)F^t+L(V^tQ)=0$. Multiplying by $F$ on the right shows
$PU=LX$, and then $V^tQ=-XF^t$. The $M_2$ correction is therefore $L(XH_R-H_LX)F^t$.
Write $J_1$ for the correction at $\tau=1$. Explicitly,
\[
 J_1=L(W^tQ+XCG^t)+(PZ-GX)F^t-LXCXF^t .
\]
At $\tau=2$ the correction minus twice $J_1$ is
\[
       2L(-XCX+BX+XA+D)F^t.
\]
This proves necessity. Conversely use the displayed prescriptions
for $PU,V^tQ$ and set
\[
     W^tQ=-XCG^t+XCXF^t,\qquad PZ=GX.
\]
These give $J_1=0$ and solve all the equations. The forward
construction uses only addition and multiplication.
\end{proof}

\subsection{Rigid configurations of minimum-rank slices}
We now distinguish the five equations intrinsically. As in
Section~\ref{th15:sec}, ranks will force labels. Here there
are many more labels than dimensions of their linear span.
Write $\mathcal V=\Q^5$ with coordinates $(w,u_1,\dots,u_4)$.
Define
\[
 M(x)=wM_0+\sum_{i=1}^4u_i(M_i-M_0),\qquad N(x)=wI_k .
\]
On the affine chart $w=1$ the leading block is $I_k+2u_4LDF^t$,
with inverse $I_k-2u_4LDF^t$. The remaining input columns into
the leading rows are supported on $L,G$, and the remaining
input rows into the leading columns are supported on $G,F$.
Thus only $G$ contributes to the product in the Schur
complement. The sole possibly nonzero residual block, indexed
by $U,V$, is
\[
       \big(u_3+4u_4-(u_3+2u_4)^2\big)C .
\]
In particular for each $\tau=0,1,2$ the two matrices have
rank $k$ throughout the affine plane
\[
 w=1,\qquad u_3=2\tau-\tau^2,\quad
 u_4=\tau(\tau-1)/2,
\]
where $u_1,u_2$ are arbitrary. These three planes project
to three independent vectors in coordinates $(w,u_3,u_4)$,
and their linear spans in $\mathcal V$ have the common
two-dimensional direction space given by zero projected vector.
The leading minor is a unit on every formal arc in these planes.

In each plane take the three vertices with
$(u_1,u_2)=(1,1),(2,1),(1,2)$ and mark the three edges.
There is no collinear triple of vertices even across planes,
by independence of their projected vectors. The vertices
span $\mathcal V$.
On every edge choose additional rational points so the total
numbers of points per edge, counting endpoints, are distinct
integers at least five. Avoid all intersections with other
edges except the prescribed vertices. Require that $e_0=(1,0,\ldots,0)$ be absent.
At each addition avoid also the intersections with lines
through two previously chosen points, except when those
lines are the edge itself. All these exclusions are finite.
Use representatives with $w=1$. Write $\mathcal C$ for the
resulting finite set of lines through the origin. Its only
projective lines with at least three marked points are the
designated edges. A projectivity preserving $\mathcal C$
therefore fixes every edge by the distinct counts, then each
vertex by intersections. A linear lift has
each vertex as an eigenvector. We impose one additional
condition to make the eigenvalues agree. On each edge choose
all extra affine points strictly between its endpoints, as
is possible with all the finite exclusions. In projective
coordinates putting the endpoints at zero and infinity, the
remaining points are positive real numbers. A scaling
permuting this finite nonempty set must be one. The lift is thus scalar on each plane span. The scalars agree
on their common direction space. The spans generate the
whole space, proving rigidity.

For every $c\in\mathcal C$ choose $k+4$ rational linear forms
annihilating $c$. Write $m$ for the total number of forms,
$\lambda_j$ for the forms, and
$\Theta(x)=\operatorname{diag}(\lambda_j(x))$ for the
diagonal tag matrix. Require every four forms to be
independent and every five not all assigned to the same point
to be independent. Require also that every form be nonzero
at $e_0$, and that
\[
       \lambda_j(e_i)-\lambda_j(e_0)\ne0\qquad (i=1,2).
\]
Here $e_i$ for $i>0$ denotes the vector with $w=1$, $u_i=1$
and all other $u$ zero. Require also that each ratio
\[
     \frac{\lambda_j(e_2)-\lambda_j(e_0)}
          {\lambda_j(e_1)-\lambda_j(e_0)}
\]
avoid the eigenvalues of $H_L,H_R$. This is a finite list
of nonvanishing conditions on nonzero vectors at $w=0$.
Finally fix one edge and one form
whose assigned point is outside that edge. Require this
form to have a simple zero on its affine line, shared by
no other form.

These choices are effective. The available space of forms
at each point has dimension four. For a list of five coming
from at least two spaces, take as last a form from one space
and choose the first from another, outside the last space.
Choose the next three independently of their predecessors,
which is possible since each space has dimension four.
Their span together with the first differs from the last
space, so the fifth can complete a basis. For the special
edge, forms from an outside point restrict freely to the
line. The distinguished zero can thus avoid the finitely
many marked points, after which each other form can avoid
that zero. All requirements are nonempty polynomial open
conditions on the product of the available vector spaces.
Their intersection has rational points by the nonvanishing
of the product of finitely many nonzero polynomials over an
infinite field. Enumeration suffices.

Use as the two slice maps of the three-site tensors $T,S$
respectively
\[
       \mathcal M(x)=M(x)\oplus \Theta(x),\qquad
       \mathcal N(x)=N(x)\oplus \Theta(x).
\]
The diagonal coordinates span the dual of $\mathcal V$, so
both first local ranks are five. Write $R=m-4$.
At every point of $\mathcal C$ the rank is $R$. Off these
points at most four forms can vanish. If four vanish and
$w=0$, a rank tie could occur. To prevent this impose also
that every four forms together with $w$ be independent.
This is possible since restriction from each available space
to the hyperplane $w=0$ is an isomorphism onto its dual,
all centers having $w=1$. Thus off the marked set the rank
is strictly larger. At $w\ne0$ the leading block has rank
$k$ in both cases, independently of the Schur complement.

For any nonzero matrix space $\mathcal W$ of minimum nonzero
rank $p$, the minimum nonzero rank in
$\mathcal M(\mathcal V)\otimes\mathcal W$ is $Rp$, achieved
precisely at $\mathcal M(c)\otimes Z$ with $c$ marked and
$\rk Z=p$, allowing arbitrary nonzero scalars. Indeed if
the underlying coefficient tensor in $\mathcal V\otimes\mathcal W$
has first support of dimension at least two, the tag coordinates
vanishing identically annihilate this support. At most three
can do so by independence of every four. Each other tag
block has rank at least $p$, giving strictly more than $Rp$.
The remaining case is multiplication of ranks. The same
holds for $\mathcal N$. Iterating through the positions gives
minimum $R^np$ on $n$ copies, achieved precisely on words
of marked points tensored with a minimum-rank matrix.

\subsection{The labels of a common power}
Suppose a conversion in Theorem~\ref{tr15:main}(2) is given.
As in \eqref{th15:transition} let $\mathcal W=W(Y)$ and
$p=\rho(Y)$. The equal first ranks give a linear isomorphism
$\Psi$ on $\mathcal V^{\otimes n}\otimes\mathcal W$ after
extension to $\C$. On matrix slices, applying fixed left and
right maps to the source slice gives the target slice with
coefficient $\Psi$ of the original coefficient. Fix a matrix
$Z$ of rank $p$ in $\mathcal W$. Iteration of $\Psi$ sends
every marked word times $Z$ to another marked word times
some rank-$p$ matrix at every step, by the minimum-rank
description. The iteration is on coefficient space.

For a single varying input position, freeze the others at
marked letters. At every time the output words are either
constant or vary just in one position, with the original
letter there and with the same auxiliary matrix for every
letter. Indeed the restriction of the iterate to the variable
space is injective. Any two vertices of an edge have a third
point among their linear combinations, with both coefficients
nonzero. Their independent product images must differ
projectively in just one factor among the $n$ sites and the
auxiliary space. If they differed in two, the third linear
combination would have matrix rank two across a cut separating
those factors. All edges of a triangle then vary in the
same factor, since changing different factors on two incident
edges would change at least two on the third. Since the vertices span each plane, the whole
plane span varies only in the chosen factor. The common
two-dimensional direction space also varies in this factor
by injectivity. Hence all three plane spans vary in the same
factor, for otherwise the image of this common subspace would
be contained in the intersection of two subspaces varying in
different product factors, which has dimension at most one.
The fixed lines in the remaining factors agree across the
three planes since they share nonzero vectors. Thus the
whole input space varies in a single factor. If this is a word position, we obtain a projectivity
permuting $\mathcal C$, hence the identity. Its scalar can be
absorbed into the fixed auxiliary matrix.

The parallel-line argument in Lemma~\ref{th15:lines} now
applies verbatim. It uses only the alternative just proved,
injectivity and at least three letters. Thus each output
position is a constant or a copy of one input position,
with no copied position repeated. Some positive iterate
returns all marked words simultaneously. For clarity, choose
for each marked word $\alpha$ a homogeneous polynomial
$f_\alpha$ on the coefficient space which is one at
$\alpha\otimes Z$ and vanishes at every different marked
word times every matrix. Take a product over the other
words of separating linear forms on the word space,
tensored individually with a functional taking value one
at $Z$, and normalize. The sequence
$\prod_\alpha f_\alpha(\Psi^u(\alpha\otimes Z))$
is a matrix coefficient of powers of an invertible tensor
power of $\Psi$. Its value at zero is one, so by
Cayley--Hamilton some positive term is nonzero. At that
time every word has returned and the auxiliary matrix is
common to all words by varying one position at a time.

Let $l$ be the first positive time when the output word is
nonconstant. At all strictly intermediate times the output
word is fixed. Replace its target matrices by the corresponding
source matrices using common left and right maps, possible
by equality of their ranks, keeping the auxiliary unchanged.
Thus common left and right maps realize the passage through
time $l$. Permute positions separately at input and output
so that a copied position is first on both sides.

\subsection{Extracting one copy at the last Smith level}
Use the distinguished edge in the construction of the forms.
Parametrize its affine line by $x(z)$ with zero parameter
at the distinguished root. Along this arc both
$\mathcal M(x(z))$ and $\mathcal N(x(z))$ have, over the
discrete valuation ring $\mathcal O=\C[[z]]$, one Smith
factor of order one and every other nonzero Smith factor
of order zero. This follows by the unit leading minor and
zero Schur complement of the main block and the unique
vanishing diagonal entry. Moreover the two matrices are
equivalent over the ring, up to zero padding.

Let the first input letter $c$ be any marked point. Use
$x(z)$ in every other position. At time $l$ the common left
and right maps $P,Q$ constructed above give
\begin{equation}\label{tr15:pencil}
 P(\mathcal M(c)\otimes C(z))Q=\mathcal N(c)\otimes H(z),
 \qquad
 C(z)=\mathcal M(x(z))^{\otimes(n-1)}\otimes Z .
\end{equation}
The remaining output $H(z)$ is independent of $c$.
Indeed this holds on the marked word grid, so it holds
by multilinearity for the linear combinations used here.
It also follows that at each time up to the simultaneous
return the coefficient along this arc is a product of
word factors and an auxiliary matrix depending on $z$.
The copied positions carry their input letters, the others
are fixed, and the auxiliary matrix is independent of the
copied letters. To see the last assertion, choose the fixed
representatives with $w=1$. On the marked grid the
auxiliary matrices agree along each copied coordinate line.
Expand the variable inputs in a basis of marked points
and factor each copied letter out of the sum.

All nonzero Smith factors of the two sides before and after
the maps in \eqref{tr15:pencil} agree, including multiplicities
and orders. Indeed a transition by the fixed left and right
maps can only increase each minimum order of minors of a
given size, by Cauchy--Binet, with infinite order for zero.
At any intermediate time changing the target matrix
description to the source one preserves these orders.
Each letter is either a fixed marked point or $x(z)$, so its
two versions are equivalent over $\mathcal O$ up to padding.
The auxiliary matrix, which may vary along the arc, is
unchanged in this change of description. At the simultaneous
return the initial coefficient is restored up to replacing
$Z$ by a fixed matrix of the same rank. This follows from
the common auxiliary matrix on the whole grid. Hence all
inequalities of orders are equalities. Successive differences
of the finite orders give the Smith orders, by diagonalization
over the discrete valuation ring.

We give the linear algebra needed to discard the extraneous
positions. For a matrix $J(z)$ over $\mathcal O$ and integer
$d\ge0$, let $E_d(J)$ be the space of constant terms $v(0)$
of vectors $v$ over $\mathcal O$ for which $Jv$ is divisible
by $z^d$. Define a pairing on $E_d(J^t)\times E_d(J)$ by
\[
         (u(0),v(0))\longmapsto [z^d]\,u(z)^tJ(z)v(z).
\]
The pairing is independent of the lifts since each changed
lift has difference divisible by $z$ and the opposite product
is divisible by $z^d$. Its rank is the number of Smith factors
of order exactly $d$. In Smith bases each lower-order factor
forces both coordinates to vanish to order at least $d$
minus its order, so it contributes zero. Higher-order and
zero factors contribute zero directly. Each order-$d$ factor
gives one independent pairing. Basis changes over $\mathcal O$
induce the corresponding invertible changes at zero.

For constant maps $P,Q$ with $J$ and $PJQ$ of identical
nonzero Smith orders, $Q$ sends admissible lifts for $PJQ$
to admissible lifts for $J$. Indeed in Smith bases write
$J=A\Delta B$ with $\Delta$ the nonzero diagonal part.
The top nonzero minors of $PJQ$ factor as a maximal minor
of $PA$, the determinant of $\Delta$ and a maximal minor
of $BQ$. Since their minimum order equals that of
$\det\Delta$, $PA$ has a unit maximal minor. It has a left
inverse over the ring, showing the required divisibility of
$JQv$ whenever $PJQv$ has it. The transpose argument gives
the analogous statement for $P^t$.

Take $d=n-1$. The order-$d$ pairing of $C(z)$ has rank $p$,
since all $n-1$ copies must contribute their unique factor
of order one and the last factor has rank $p$. This also
holds when $n=1$. The pairing of $H(z)$ has the same rank
by \eqref{tr15:pencil} and equal marked ranks. Denote their
pairing matrices by $C_d,H_d$ in fixed bases.
For each $c$ the pairing of $\mathcal M(c)\otimes C(z)$
is represented by $\mathcal M(c)\otimes C_d$ on the product
of the full first matrix spaces with the indicated $E_d$
spaces. The remaining directions of its two pairing domains
lie in the corresponding left and right kernels of
$\mathcal M(c)$, and pair to zero. More explicitly, on the
right the domain is
\[
    V_1\otimes E_d(C)+\ker\mathcal M(c)\otimes V_2
\]
where $V_1,V_2$ are the two input spaces of the matrix
factors. This follows by a constant rank factorization of
$\mathcal M(c)$. Projecting $V_2$ onto $E_d(C)$ along
any fixed complement therefore preserves the pairing, since
the discarded vectors are in the kernel. The left domain
has the transpose description.

Restrict on the output to the product domains for $H_d$,
apply $P^t,Q$ on constant terms as just justified, and
project on the input to the product domains for $C_d$.
All inclusions and projections can be chosen independently
of $c$. By the defining coefficient formula these common
maps send $\mathcal M(c)\otimes C_d$ to
$\mathcal N(c)\otimes H_d$ for every $c$. Factoring the
input pairing through $I_p$ and compressing the output
pairing to $I_p$ gives
\begin{equation}\label{tr15:tags}
         P'(\mathcal M(x)\otimes I_p)Q'
                     =\mathcal N(x)\otimes I_p
                     \qquad(x\in\mathcal V).
\end{equation}
The marked points span, which justifies the last quantifier.

\subsection{Removing the auxiliary diagonal entries}
We finish the proof by recovering the five simultaneous
equations. Suppress the factor $I_p$. Reorder the leading
$k$ positions and all the tag positions to come first, then
the extra rows and columns of the source. Multiply both
matrix pencils on the left on the tag part by $\Theta(e_0)^{-1}$,
absorbing the changes into the common maps. At $e_0$ the
source is now a padded identity, the target an identity.
Consequently $P'=[G_0\ P_1]$ and $Q'=\binom{G_0^{-1}}{Q_1}$.
Write $K$ for inclusion
of the tag space in the leading coordinates and set
\[
 U_0=G_0^{-1}K,\qquad V_0=K^tG_0,\qquad
 \Delta_i=\Theta(e_0)^{-1}\Theta(e_i)-I .
\]
Conjugating the target by $G_0^{-1}$ normalizes both leading
input maps to identities. Subtract the $e_0$ equation from
the $e_i$ equation for $i=1,2$. We obtain
\[
        U_0\Delta_i V_0=K\Delta_i K^t+E_i ,
\]
where, writing $\widehat U,\widehat V$ for the normalized
images of $U,V^t$, the two corrections are
\[
 E_1=\widehat U F^t+ L\widehat V,\qquad
 E_2=\widehat U H_R F^t+ L H_L\widehat V .
\]
Both $\Delta_i$ are invertible. Taking the tag-by-tag block
shows that $K^tU_0$ and $V_0K$ are invertible. Write $U_b,V_b$
for the main rows of $U_0$ and main columns of $V_0$.
The main-row, tag-column equation for $i=1$ shows $U_b=LP_b$,
and the opposite block shows $V_b=Q_bF^t$. Comparing these
same blocks at $i=2$ and $i=1$ gives
\[
  P_b\Delta_2=H_L P_b\Delta_1,\qquad
  \Delta_2Q_b=\Delta_1 Q_b H_R .
\]
Indeed the factors $V_0K$ and $K^tU_0$ cancel on the
respective sides. By the chosen ratios, each column of $P_b$
and each row of $Q_b$ vanishes, since otherwise it would give
an eigenvector at an excluded value. Thus every $U_0\Delta_iV_0$ is supported
entirely on the tags. Projecting \eqref{tr15:tags} in its
normalized form onto the main rows and columns leaves the
five equations of Lemma~\ref{tr15:five}. Conversely a solution
extends by the identity on every diagonal tag. The pair can
be reused in succession on arbitrary powers.

\begin{proof}[Conclusion of Theorem~\ref{tr15:main}]
The two lemmas, the recovery at the last Smith level and
the removal of the tags prove the dimension claims. At size
one take $X=0$ and the corresponding maps in
Lemma~\ref{tr15:five}. Only the last equation can have a
discrepancy, namely $2LDF^t$ in the main block. Conjugate the
output by the diagonal matrix multiplying the $L$ positions
by a nonzero parameter $z$ and fixing the others. This
preserves all targets and multiplies every error by $z$.
The varying scalar prescription occurs in one entry of
$D$ in \eqref{tr15:ric}, and therefore in one entry of one
of the five matrices before adjoining the tags. The tensor
direction is rank one. All choices of the configuration and
tags are independent of this parameter.

For a conversion over another characteristic-zero field,
all entries of its maps and catalyst generate a finitely
generated extension of $\Q$, embeddable into $\C$ by choosing
algebraically independent images of a transcendence basis
and extending over the finite algebraic extension. Existence
of a slice of a specified rank is a finite system of polynomial
equations and an inequation, after choosing a nonzero minor.
The minimum is computed over the algebraic closure as specified
in the statement. With this convention the minimum is
unchanged on passing to $\C$, by the weak Nullstellensatz
applied to the minors in a basis of the slice space. The
integral realization in Theorem~\ref{un14:dprm} supplies a
solution of the recovered dimension over the original field.
\end{proof}

We reduce the first local rank while retaining the undecidable family.

\begin{cor}[An undecidable line with first local rank five]\label{tr15:sixline}
All conclusions of Theorem~\ref{th15:arith} hold with format
$(5,b,c)$ for some fixed $b,c$ and first local rank five for
both source and target.
\end{cor}
\begin{proof}
Use the same arithmetic system with the dummy variable and
the additional idempotent as in that theorem. Name every
intermediate value and enforce the final commutator relation
by equality of two named variables. In size $p$ the integral
trial assignment satisfies all equations except this equality,
whose error is $\pm p$ times the last diagonal projector.
Implement the equality with two fresh one-column copies tied
to the corresponding variables. Its error in \eqref{tr15:ric}
then occupies just one block, and the other entries are
correct. For the varying equation use a dedicated row with a
constant prescription $tI$, and ties to all its uses.
All data are integral after scaling each diagonal tag
individually to clear its denominators.

The trial assignment in Lemma~\ref{tr15:five} now makes just
one error, in the $u_4$ coefficient, with an additional factor two, of the form of a single
integral simple tensor divisible by $p$. One extra label
corrects it and it vanishes modulo $p$. Exact integral
solutions give integral maps. The direction is a signed
coordinate tensor. To arrange strict positivity at the
source, evaluate first on the primitive first-site covector
$e_4$ of the affine notation above. On the main block take
the row and column selecting the varying entry, changing a
sign to make the direction positive. Add a common large
multiple of one fixed $G$ coordinate to each. The direction
is unchanged and the constant evaluation has positive leading
quadratic coefficient since the $G,G$ block is the identity.
Use the unimodular completions and positive row additions
of Theorem~\ref{th15:arith}, choosing independently at the
target after zero padding. All maps still have integral
witnesses when required. The price comparisons follow from
the extra label as there. The proof of the computation and
undecidability assertions in that theorem applies by
Theorem~\ref{tr15:main} since the arithmetic systems again
have integral witnesses in every possible dimension.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Small fields and optimal thresholds}}
{\centering\small\scshape Small fields and optimal thresholds\par}\nopagebreak
\section{Diagonal sources over small fields}\label{r18:steffan:small}
The size condition in Corollary~\ref{b15:finite} arose from
choosing six distinct affine parameters. We can avoid that
choice by taking three disjoint projective lines. In the binary
case a different construction preserves the exact distinction
between odd and even auxiliary sizes.

\begin{thm}[A uniform diagonal threshold]\label{r18:steffan:fields}
Over any field with at least three elements the full conclusion
of Theorem~\ref{b15:square} holds. Over \(\mathbb F_2\), for
every $s\ge30$ there is a tensor of format
$(s-17)\times(s-6)\times(s-6)$ for which exact conversion
from $D_3(s)$ with a returned pair of rank $p$ is possible
precisely at even $p$. This equivalence holds also for geometric
degeneration. In particular a single diagonal size $s=30$
suffices over every field, with targets allowed to vary.
\end{thm}

\begin{proof}
First suppose $|K|\ge3$. Use the six coordinates of
Theorem~\ref{b15:main} at $d=2$, grouped into three pairs
according to their two incident labels. Three distinct
eigenvalues are available. At each label choose four mutually
nonproportional nonzero rows in $K^2$. Multiply each of these
twelve rows independently by a nonzero scalar. The determinant
of $V$ is a nonzero multiaffine polynomial in those scalars:
choose one coordinate from each pair for each of its two labels,
one per endpoint. This gives a monomial with coefficient the
signed product of three nonzero minors by block expansion.
The polynomial cannot vanish on the entire product of copies
of $K^\times$, by induction, since each variable has at least
two possible values. Fix scalars making $V$ invertible.

Use $e_0,e_1,e_2,e_3$ as in Theorem~\ref{b15:four}. For each
cyclic pair $(i,j)=(1,2),(2,3),(3,1)$ take two letters
\[
        b=e_i+\alpha(e_j+c e_0),\qquad
             \alpha\in\{1,u\},
 \quad u\notin\{0,1\},\qquad c\notin\{0,-1\}.
\]
Assign these three pairs bijectively to the three coordinate
pairs. Modulo $e_0$ any three letters from two pairs are
independent: two in a pair span their coordinate plane and a
letter of the other pair lies outside it. The three sextics in
$\Psi_A$ are therefore irreducible by the argument of
Theorem~\ref{b15:four}, since adding multiples of $e_0$ has no
effect on their brackets.

Take the six by two matrix $J$ with rows $(1,0),(0,1),(1,1)$,
each repeated twice in the corresponding pair. Use any
surjective $Q$ with kernel $\operatorname{im}J$.
The two new factors in the proof of Theorem~\ref{b15:square}
are now
\[
      \det\big((J_{i1}w_i^t,J_{i2}w_i^t)_{i=1}^6\big),
      \qquad w_i=L b_i\quad\text{or}\quad L(b_i-e_0).
\]
In each case the three planes spanned by the pairs of letters
have pairwise zero intersections. In the first case the planes
are spanned by $e_i,e_j+c e_0$, and in the second by
$e_i-e_0,e_j+c e_0$. Their common projected axis for any
two planes has different lifts, by the choice of $c$.

For clarity, three such planes are taken by a change of basis
to the two coordinate summands of $K^2\oplus K^2$ and the
graph of the identity, since both projections from the third
plane are isomorphisms. Changing the basis within a pair only
scales the determinant. Write the six variable images as
$x,y,a,b,x+a,y+b$. Expansion in the first three columns gives
the determinant, up to sign, of the three vectors
\[
       x\times y,\qquad a\times b,\qquad
       (x+a)\times(y+b).
\]
Indeed the first two rows must be chosen on the left and the
next two on the right, leaving the two choices of one last row.
Localize at $\det(x,y,a)$ and write $b=h x+k y+l a$. Up to a
unit the expression is $h+kl$. Indeed in the coordinate
basis $x,y,a$, the three cross products have columns
\[
 \begin{pmatrix}
 0&-k&-1-k\\
 0&h&h-l\\
 1&0&1+k
 \end{pmatrix},
 \qquad
 (-k)(h-l)+h(1+k)=h+kl .
\]
The change of basis contributes only a unit in the localization.
The polynomial is monic and linear in $h$, hence irreducible. The inverted
determinant does not divide the original expression: taking
$a=y$ and $x,y,b$ independent gives a nonzero value. This
proves absolute irreducibility for both added sextics.
The same $Q$ and letters give each six-label increment in
Theorem~\ref{b15:square}, by its identical compound calculation.
The four-label and scalar increments require no field-size
choice. All exact maps are over $K$, and the lower bounds are
over its algebraic closure.

Now let $K=\mathbb F_2$. Take three coordinate groups of size
four, indexed cyclically by $j=1,2,3$. For label $j$ let $H_j$
be the coordinate space of groups $j,j+1$ and put a four-column
matrix $V_j$ on these groups with successive blocks $I_4,M_j$.
The rows of the three matrices $M_j$, encoded by the integer
$\sum_{k=0}^3 2^k x_k$ of a row $(x_0,x_1,x_2,x_3)$, are
\[
       (7,11,15,6),\qquad(7,14,5,13),\qquad(6,10,5,11).
\]
The concatenation $V$ is invertible, equivalently
$I_4+M_3M_2M_1$ has determinant one, by binary elimination.
Let $D_j$ have entries zero on group $j$ and one on group
$j+1$, and put $AV_j=D_j V_j$, defining $A$ uniquely.
Use its off-diagonal entries for $P$ and put $U=T(P)$ as in
\eqref{da14:construction}.

The spaces $W_j=(A-D_j)H_j$ have dimension at most four
because their defining maps kill $\operatorname{im}V_j$.
They span all twelve coordinates, since the two incident
values of $D_j$ differ at every coordinate. Consequently they
form a direct sum and each has dimension four. For the three
distinct lines of $K^2$ take representatives $z_j$. In each
coordinate $i$ let $R_i$ act on the two incident lines by
the respective eigenvalues $-(D_j)_{ii}$. Then
\[
                 A\otimes I_2+\operatorname{diag}_i R_i
\]
maps $H_j\otimes z_j$ into $W_j\otimes z_j$. The former spaces
span the domain, so this completion has rank at most twelve.
Theorem~\ref{da14:lift} gives an exact return with thirty
labels for $p=2$, hence also for every even $p$ by block sums.

To check the lower bound take $X$ diagonal in independent
variables. The identity
$(AX-XA)V_j=(A-D_j)XV_j$ gives the same determinant
factorization as Proposition~\ref{b15:family}, since the
kernel on $H_j$ is precisely $\operatorname{im}V_j$ and
the $W_j$ are complementary. The three factors lift to
polynomials of degree twelve as in that proof. We verify
irreducibility even though some minors vanish. Number the
eight rows in $H_j$ from zero to seven. A four-subset is
admissible if both it and its complement give nonsingular
four-row minors. The following entries list pairs of admissible
subsets, each checked by binary elimination. Each pair swaps
two indices.
\[
\begin{array}{c|ccc}
 &j=1&j=2&j=3\\ \hline
 &0123/1234&0123/1234&0123/1237\\
 &0126/0146&0123/1236&0127/0123\\
 &0126/0156&0123/1237&0127/0237\\
 &0126/0246&0127/0123&0127/1257\\
 &0126/0267&0127/0137&0127/1267\\
 &0136/0123&0127/0247&0136/0123\\
 &0136/0126&0127/1257&0136/0346
\end{array}
\]
In each column the graph of swapped indices is connected.
In a factorization of the specialized polynomial $G_j$,
multihomogeneity partitions the rows, and the number of
$x$ choices on each part must be constant. Every indicated
swap must therefore have both indices in the same part.
Connectivity rules out a nontrivial partition. The lift to
$F_j$ is irreducible by the specialization and invariance
argument in Proposition~\ref{b15:family}.

Lemma~\ref{b15:split} now requires a divisor of degree $18p$
for equality at border rank $30p$. Every divisor has degree
divisible by twelve, impossible at odd $p$. Adding $s-30$
diagonal labels changes neither this residual degree nor
the scalar factors by the argument of Corollary~\ref{b15:all}.
This proves the assertion.
\end{proof}

The binary conclusion determines when the specified diagonal
suffices. It leaves the exact border rank at odd sizes
undetermined. For the geometric separation at every odd size the fifteen-label case is still undecided. For exact restriction the smaller examples of Sections~\ref{r19:five} and~\ref{r19:bin} apply.

\section{Effective sampling of the prime dichotomy}\label{r18:prime}
An eventual formula at each fixed input need not determine when
a numerical test can safely stop. The distinction persists when
the sampling rule uses the ranks observed so far.

\begin{cor}[No computable stabilization rule]\label{r18:modulus}
For the line of Theorem~\ref{th15:dichotomy}, let a total
computable rule, on input $t$, generate an unbounded strictly
increasing sequence of primes $p_j(t)$, possibly using earlier
values of $m_p(t)$. The binary sequence
\[
       b_j(t)=\mathbf 1_{\{2m_{p_j(t)}(t)>p_j(t)\}}
\]
is eventually constant at each $t$. The least stabilization
index as a function of $t$ has no total computable majorant,
even after allowing finitely many exceptions. The same holds
for a modulus of approximation of $m_{p_j(t)}(t)/p_j(t)$ to
its limit within any fixed rational tolerance less than $1/2$.
\end{cor}
\begin{proof}
Every finite observation is computable. Over $\mathbf F_p$
one can enumerate all nonzero catalysts with each local
dimension at most $p$ and all local maps. Compressing to local
supports loses no possible ranks, and Theorem~\ref{th15:dichotomy}
guarantees success within the bound. The eventual bit is zero
precisely on the RE-complete set of that theorem. Either
proposed bound would decide this set by one finite simulation.
Finitely many exceptional inputs can be corrected by a finite
table, which gives the same contradiction.
\end{proof}

This rules out a uniform stopping guarantee even with exact
finite arithmetic. It places no lower bound on the time required
for a single prescribed finite-field observation.

\section{Five is the exact binary minimum for a diagonal source}\label{r19:five}
In the exact question of Steffan \cite[Appendix~4.D]{ma13:VS}
we now require a diagonal input and work over $K=\mathbf F_2$.
The same pair on sites two and three must be returned. We place
no restrictions on the output format or on the positive integer
$p$ giving the pair rank. Write $c_p^{23}$ for the cost defined
in Section~\ref{da14:sec}.

\begin{thm}[The binary minimum and a parity law]\label{r19:fivemain}
The smallest $r$ for which
\[
       T\bp E_p\ord D_3(r)\bp E_p,\qquad
       T\not\ord D_3(r)
\]
can hold over $\mathbf F_2$ is five. For the symmetric tensor
\[
 S=\sum_{\sigma\in\mathfrak S_3}
 e_{\sigma(1)}\otimes e_{\sigma(2)}\otimes e_{\sigma(3)}
                 +e_3^{\otimes3}
\]
one has
\[
 \operatorname R(S)=6,\qquad
 c_p^{23}(S)=
 \begin{cases}
  5&\text{if $p$ is even},\\
  6&\text{if $p$ is odd}.
 \end{cases}
\]
\end{thm}

The unassisted rank belongs to the known classification of
Bremner and Hu \cite[\S5, Table~8, row 54]{r19:fiveBH}.
We give a direct proof for all pair ranks, including one.
The minimum here concerns the ground field. Over $\mathbf F_4$
the five-label expression already works at size one.

\subsection{Why four labels never suffice for a saving}
For any three-tensor $T$ let its first support be the span
of the vectors obtained by contracting its last two sites.
Projecting onto that space preserves $T$. A conversion from
$r$ labels is equivalent to an expression
\begin{equation}\label{r19:fivelabel}
 T\bp E_p=\sum_{i=1}^r \ell_i\otimes M_i,
               \qquad \rk M_i\le p .
\end{equation}
Indeed each label contributes a matrix factoring through $K^p$,
and these factorizations on the second and third sites can be
specified independently for the different labels. In particular
the first vectors $\ell_i$ are over $K$, even if we use an
extension field to construct block matrices over $K$.

\begin{lem}\label{r19:fivefour}
Over $\mathbf F_2$, if \eqref{r19:fivelabel} holds with
$r\le4$, then $\operatorname R(T)\le r$.
\end{lem}
\begin{proof}
Project the labels onto the first support and discard zero terms,
decreasing $r$ accordingly. They span that support, of dimension
$d\le r$. For $d\le1$ the assertion is just matrix rank. For
$d=r$ every slice in the label basis has rank at most one
before amplification. For $d=2$ there are only three nonzero
directions. Two directions give the conclusion by grouping the
labels and dividing each slice rank by $p$.

With three directions their multiplicities, after a change of
basis, are $1,m,1$ at $e_1,e_2,e_1+e_2$ with $m=1$ or $2$.
For the two slices $A,B$ there is a matrix $X$ such that
\[
 \rk X\le p,\qquad \rk(A\otimes I_p-X)\le p,\qquad
                   \rk(B\otimes I_p-X)\le mp .
\]
Thus $\rk A\le2$ and $\rk B\le m+1$. Unless both are equalities
their sum is at most $m+2$, as required. In the equality case,
$X$ has rank $p$ and its column and row spaces are contained
in those of both amplified matrices by equality in rank
subadditivity. Let $C$ be the intersection of the two original
column spaces, and $D$ the intersection of the row spaces,
viewed as covectors. After amplification the corresponding
intersections are $C\otimes K^p$ and $D\otimes (K^p)^*$.

Choose generalized inverses $A^-,B^-$, so that $AA^-A=A$
and likewise for $B$. Both forms $vA^-u$ and $vB^-u$ on
$D\times C$ are nonzero. Indeed write $X=UV$ through $K^p$
with $U$ injective and $V$ surjective. Then
\[
           V(A^-\otimes I_p)U=V(B^-\otimes I_p)U=I_p.
\]
To see this, reduce either original matrix to an identity
block and zeros. Both factors are supported on the identity
block, where the generalized inverse also restricts to the
identity. The kernel of $I-UV$ on that block has dimension
$p$, lies in $\operatorname{im}U$, and thus equals it.
This proves the displayed identities. A form vanishing on
$D\times C$ would instead give zero after amplification.
Choose $u\in C$ outside the union of the two right kernels
and then $v\in D$ outside the kernels of the resulting
functionals. Two proper subspaces never cover a vector space.
Both values are one over the binary field. Consequently $uv$
drops each original rank by one, by the same identity-block
calculation. This gives the required scalar decomposition.

It remains to handle $d=3,r=4$. Choose three independent
labels as basis. The fourth is a sum of a nonempty subset
of them. The other slices have rank at most one and can be
treated separately. For a subset of size at most two the
previous cases apply to its part. Otherwise the three slices
$A_i$ satisfy
\[
           \rk X\le p,\qquad
           \rk(A_i\otimes I_p-X)\le p\quad (1\le i\le3)
\]
for a common $X$. All three ranks before amplification are
at most two. If at most one is two, their sum is at most four.
Otherwise fix a rank-two slice. Its two-dimensional row and
column spaces contain the corresponding supports of $X$
after amplification, and $\rk X=p$. If every slice lies in
this common two by two block, four matrix units suffice.

Outside that block a second rank-two slice with a different
column or row space forces the corresponding support of $X$
into an amplified line, by intersection. If instead a rank-one
slice has its column outside the block, its amplified column
space is disjoint from that of $X$. The rank of the difference
then equals the dimension of the sum of the row spaces, since
its kernel is the intersection of the kernels. Thus the two
$p$-dimensional row spaces coincide. The transposed argument
handles a row outside the block.

After a possible transpose and a basis change we may therefore
suppose that $X$ has just its first block row nonzero. For each
$i$ the lower rows of $A_i$ have rank at most one. If they have
rank one, choose a nonzero lower row $w_i$. The first block row
of $A_i\otimes I_p-X$ must lie in the row span of $w_i\otimes I_p$,
which already has rank $p$. Taking entry $(1,1)$ of each block
therefore makes the first row a scalar multiple of $w_i$.
When the lower rows vanish there is no constraint. Taking those
entries in $X$ gives a single rank-at-most-one matrix $x$
with $\rk(A_i-x)\le1$ for all three slices. Indeed $x$ has
only its first row potentially nonzero. If the lower rows
span $w_i$, the first block row of the difference is
$C_i(w_i\otimes I_p)$ for a $p\times p$ matrix $C_i$.
Its extracted row is then $(C_i)_{11}w_i$. This argument uses
the same extraction in every slice. The three residual matrices
give three terms with the basis labels, and $x$ gives the last
term with their sum as label.
\end{proof}

\subsection{The seven contraction inequalities}
Interchange the first two basis vectors on the first site of
$S$. Its contraction at $x=(a,b,c)^t$ becomes
\begin{equation}\label{r19:fivepencil}
 M(x)=aX+bY+cZ=\begin{pmatrix}
 0&c&a\\c&0&b\\a&b&c
 \end{pmatrix}.
\end{equation}
For nonzero binary $x$ its rank $\rho_x$ is two for $c=0$
and three otherwise. Suppose a five-label expression exists,
and let $N_x$ count the labels with $x^t\ell_i=1$.
Contraction implies $N_x\ge \rho_x$. The ranks sum to $18$
and each nonzero label contributes four to $\sum_x N_x$.
In particular five labels are necessary and all are nonzero.

For a nonzero vector $l$ of multiplicity $m_l$ among the labels,
allowing $m_l=0$, one has
\[
 \sum_{x^tl=1}N_x=10+2m_l,\qquad
 \sum_{x^tl=1}\rho_x=10+2\mathbf1_{\{l=e_3\}}.
\]
Indeed a label equal to $l$ contributes four to the first sum
and any different nonzero label contributes two. The excess
$N_x-\rho_x$ has total two and must have even sum on each of
these affine planes. Two distinct nonzero points can be separated
by a linear form, so the excess is two at just one point $x_0$.
We have proved that the labels, with multiplicities, are
\begin{equation}\label{r19:fiveplane}
          e_3\quad\text{and all four }l\text{ with }x_0^tl=1 .
\end{equation}

The point $x_0$ can be normalized to $e_3$ or $e_1$ according
as its last coordinate is one or zero. Indeed congruence by
\[
       P=\begin{pmatrix}L&0\\ u^t&1\end{pmatrix},
       \qquad L\in\operatorname{GL}_2(K),\quad u\in K^2
\]
sends $M(x)$ to another matrix in the pencil, changing
$(a,b)^t$ to $L((a,b)^t+cJu)$ and fixing $c$, where $J$
interchanges the two coordinates. This follows from
$LJL^t=J$ and $u^tJu=0$. The induced reparametrization of
the contractions is invertible and transitive on each indicated
set of nonzero points.

For $x_0=e_3$ the contractions $X\otimes I_p$ and $Y\otimes I_p$
are each sums of two blocks with the common label
$e_1+e_2+e_3$. Equality of ranks forces that block into the
common row and column supports, hence into position $(3,3)$.
Removing any such block from $X\otimes I_p$ still leaves rank
$2p$ by the two off-diagonal identity blocks. This is impossible.

\subsection{A quadratic equation forced by five labels}
For $x_0=e_1$, write $A,B,C,D,E$ for the matrices attached
to the labels
\[
          e_1,\quad e_1+e_2,\quad e_1+e_3,\quad
          e_1+e_2+e_3,\quad e_3 .
\]
The three equations are
\[
 (X+Y)\otimes I_p=A+C,\qquad Y\otimes I_p=B+D,\qquad
 Z\otimes I_p=E+C+D .
\]
Use the basis $e_1+e_2,e_2,e_3$ in both matrix factors.
In these coordinates $X+Y$ has its two ones at $(1,3),(3,1)$,
$Y$ has them at $(2,3),(3,2)$ and $Z$ is unchanged.
The first two equations force $A,C$ to be supported on indices
$1,3$ and $B,D$ on $2,3$, by equality in rank subadditivity.
Write $I=I_p$.

Both $(1,2)$ and $(2,1)$ blocks of $E$ are $I$. Since
$\rk E\le p$, its $(1,1)$ block $H$ is invertible. Indeed
in any factorization through $K^p$ all row and column factors
at indices one and two must be invertible. Pivoting at $H$
therefore gives
\[
 E=\begin{pmatrix}
 H&I&F\\
 I&H^{-1}&H^{-1}F\\
 G&GH^{-1}&GH^{-1}F
 \end{pmatrix}.
\]
The last slice equation fixes all blocks of $C,D$ except their
bottom right blocks. Pivoting at their respective invertible
blocks $H,H^{-1}$ forces
\[
 C_{\{1,3\}}=\begin{pmatrix}H&F\\G&GH^{-1}F\end{pmatrix},
 \qquad
 D_{\{2,3\}}=\begin{pmatrix}H^{-1}&H^{-1}F\\
                 GH^{-1}&GH^{-1}F\end{pmatrix}.
\]
All three bottom right blocks are equal. In characteristic two
their sum gives $GH^{-1}F=I$, so $F,G$ are invertible and $H=FG$.
Requiring the ranks of $A$ and $B$ to be at most $p$ now gives
\[
       (G+I)H^{-1}(F+I)=I,\qquad
       (GH^{-1}+I)H(H^{-1}F+I)=I.
\]
In the first equation the $GH^{-1}F$ term cancels the
right side, leaving $GH^{-1}+H^{-1}F+H^{-1}=0$.
Multiply on the left by $H$. In the second equation first
expand the middle product, obtaining $GH^{-1}F+G+F+H=I$.
Thus the two constraints, with the order of factors preserved,
are
\[
             HGH^{-1}=I+F,\qquad G+F+H=0.
\]
Since $H=FG$, the first left side is $FGF^{-1}$.
Conjugating by $F^{-1}$ gives $G=I+F$, the second equation
gives $H=I$, and hence
\begin{equation}\label{r19:fivepoly}
                       F^2+F+I=0 .
\end{equation}

Conversely any solution with $G=I+F$ and $H=I$ satisfies
every pivot equation above and gives the five required blocks.
Over $\mathbf F_2$ the polynomial $t^2+t+1$ is irreducible.
Equation~\eqref{r19:fivepoly} equips $K^p$ with an
$\mathbf F_4$-vector space structure, possible exactly when
$p$ is even. For example take repeated diagonal copies of
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
Over $\mathbf F_4$ a scalar root suffices. Finally
\[
       S=\sum_{v\in\mathbf F_2^3\setminus\{0,e_3\}}v^{\otimes3}.
\]
Indeed the sum over all seven nonzero vectors has a surviving
entry precisely when the three indices are distinct. This gives
six labels for every $p$. Together with Lemma~\ref{r19:fivefour}
and the five-label calculation it proves Theorem~\ref{r19:fivemain}.

The calculation also determines the freedom in a minimal
expression. Here we count the label and its matrix as one term.
Different factorizations of the same matrix through the auxiliary
pair are not counted separately.

\begin{cor}[Counting optimal expressions]\label{r19:fivecount}
For even $p$ the number of unordered five-term expressions
\eqref{r19:fivelabel} for $S\bp E_p$ in fixed coordinates is
\[
        3\,\frac{|\operatorname{GL}_p(\mathbf F_2)|}
                      {|\operatorname{GL}_{p/2}(\mathbf F_4)|}.
\]
\end{cor}
\begin{proof}
There are three choices of $x_0$ with last coordinate zero,
each giving five distinct labels. For each choice, fix one
normalization to $e_1$. All blocks are recovered uniquely from
$F$ by the pivot formulas and conversely $F$ is read from $E$.
All solutions of \eqref{r19:fivepoly} are conjugate since
any two resulting $\mathbf F_4$-spaces of the given dimension
are isomorphic. The stabilizer consists precisely of the
invertible $\mathbf F_4$-linear maps.
\end{proof}

\subsection{Classification in format three by three by three}
The example is the only binary orbit in this format admitting
a saving. Here we use the orbit computation, separately
from the proof of the minimum.

\begin{cor}\label{r19:fiveclass}
Using the enumeration of \cite[\S5, Table~8]{r19:fiveBH},
exact diagonal cost over $\mathbf F_2$ in format $3\times3\times3$
is ordinary rank for every $p$ except on orbit 54 at even $p$.
That orbit has $197568$ elements. The statement holds on
each choice of returned edge.
\end{cor}
\begin{proof}
Ranks up to five cannot admit a saving by Lemma~\ref{r19:fivefour}.
Bremner and Hu find three rank-six orbits both with and without
allowing site permutations. Thus each of these three orbits is
already one orbit under independent basis changes. The following
are their representatives, in matrix codes with entry $(i,j)$
at bit $3(i-1)+j-1$. The last two columns count nonzero first-site
contractions of ranks two and three, obtained by the seven
nonempty sums of the three matrices.
\[
\begin{array}{r|rrr|rr}
 \text{orbit}& M_1&M_2&M_3&\#2&\#3\\ \hline
 53&84&394&241&0&7\\
 54&160&68&266&3&4\\
 55&160&84&394&1&6
\end{array}
\]
The middle row is $S$. In row 53 the rank sum $21$ exceeds
the five-label capacity $20$. In row 55 equality at $20$ would
force $N_x=\rho_x$ everywhere. For a plane $x^tl=1$ containing
the unique rank-two point, the sum on that plane would then
be eleven, contradicting $10+2m_l$. This leaves exactly the
orbit already treated.
\end{proof}

The independent check in \texttt{calculos/checks\_five.py}
recomputes the contraction data, all feasible five-label multisets
under the seven inequalities and the even constructions at small
sizes. It also tests the unassisted lower bound by enumerating
the $651$ five-dimensional matrix spaces containing the slice
space of $S$. None is spanned by rank-one matrices. This check
does not recompute the full orbit classification.

\section{Small exact thresholds over finite fields}\label{r19:chart}
A distinction between exact restriction and geometric degeneration
is especially important over a finite field. We give sharp first
thresholds for two specified constructions. These concern the original
ground field, and the obstruction can vanish on scalar extension.
We continue the completion method of Theorem~\ref{da14:lift},
using the fractional minimal rank setting of
\cite{da14:GW} and the substitution argument of \cite{da14:Sh16}.

\subsection{Free rank-one directions}
For a $b$ by $c$ matrix $A$ and $f$ pairs of nonzero vectors
$u_i\in K^b$, $v_i\in K^c$ set
\[
 \mu_p=\min_{X_1,\ldots,X_f\in K^{p\times p}}
  \operatorname{rank}\left(A\otimes I_p+
               \sum_{i=1}^f(u_i v_i^t)\otimes X_i\right).
\]
Use the tensor in \eqref{da14:construction} with $P_0=A$ and
the indicated vectors in place of the coordinate vectors of the
original row and column spaces. Extra coordinates remain distinct.
Write $T$ for the result and assume $T\ne0$.

\begin{lem}[Transfer for arbitrary directions]\label{r19:transfer}
The ordinary rank of $T\bp E_p$ is $2fp+\mu_p$ and its least
diagonal source size with the pair returned is
$2f+\lceil\mu_p/p\rceil$.
\end{lem}
\begin{proof}
In Theorem~\ref{da14:lift} replace the injection at $i$ by
$u_i\otimes I_p$ and the projection by $v_i^t\otimes I_p$.
Use any right inverse for the latter in the quotient argument.
The upper decomposition uses only their product with $X_i$.
The extra column slices are independent because each injection
is injective and the $a_i$ are independent. The same argument
uses surjectivity and the independent $a_0-a_i$ on the extra
rows. Thus both substitutions still remove $fp$ terms.
Writing $J_i=v_i^t\otimes I_p$ and $B_i$ for its right inverse,
the residual equation in the notation of that proof gives
$\pi V_i=\pi (u_i\otimes I_p)U_i B_i$. The resulting completion
with $X_i=U_i B_i$ has its image in the residual column span.
This proves the matching lower bound. Each label contributes
rank at most $p$, and grouping the completion into packets of
at most $p$ rank-one matrices attains the stated cost.
\end{proof}

Over a finite field the supply of labels is limited. We count those needed for exact return.

\begin{thm}[Exact return with few labels]\label{r19:seven}
For every finite field of cardinality $q$ there are examples
with unassisted rank $2q+4$ and exact cost $2q+3$ for every
$p\ge2$. With ordinary free entries there are examples with both
numbers increased by $q-1$. Over $\mathbf F_2$ the first possible
costs showing any strict saving in the two constructions are
respectively seven and eight, allowing an arbitrary positive
auxiliary size.
\end{thm}
\begin{proof}
Take $f=q+1$, $b=2$, $c=f$ and one nonzero vector $u_i$ from
each line in $K^2$. Put $v_i=e_i$ and choose the column $A_i$
outside $K u_i$. Every scalar completion has rank two. Indeed
a common line for the columns would be missed by the column
indexed by that line.

Let $\ell_i$ be the row with $\ell_i u_i=0$, $\ell_i A_i=1$.
Each completed block column has left inverse $\ell_i\otimes I_p$,
so $\mu_p\ge p$. For $p\ge2$ take $M$ to be multiplication by
an element of $\mathbf F_{q^p}\setminus K$ on that extension
as a $K$-space. Write $B$ for the vertical stack of $I_p,M$.
Every $(\ell_i\otimes I_p)B$ is invertible since the corresponding
linear polynomial is nonzero at the chosen element. The block
columns
\[
                  B\big((\ell_i\otimes I_p)B\big)^{-1}
\]
differ from $A_i\otimes I_p$ by allowed corrections, since the
difference has columns in $\ker(\ell_i\otimes I_p)$. They have a
common image of dimension $p$. Apply Lemma~\ref{r19:transfer}.

For the ordinary partial matrix use the surjection
$U:K^f\to K^2$ with columns $u_i$. Choose lifts of the $A_i$,
allow the corresponding diagonal entries to vary, and adjoin
$f-2$ fixed columns forming a basis of $\ker U$. After amplification
these fixed columns contribute exactly $(f-2)p$ to every rank and
the quotient recovers the preceding minimization. Thus in general
the increase in both costs is $f-2=q-1$, equal to one over
$\mathbf F_2$.

To prove the first minimum, $\mu_p=0$ implies $\mu_1=0$ by taking
the first diagonal entry of each block. A strict saving below
seven therefore needs $f\le2$. Choose bases putting all $u_i$
in the first $\dim\langle u_i\rangle$ coordinates and likewise
for the $v_i$. If a row outside this span is nonzero, it is
constant. Reduce it by a constant column operation to a single
unit and delete that row and pivot column. This subtracts $p$
from every amplified rank, since the pivot row has only one
nonzero block and that block is $I_p$. The surviving variable
terms still have rank-one directions or vanish. Delete zero
rows for free, and argue symmetrically with constant columns,
repeating until the remaining dimensions are at most two.
For a side of size at most one the zero test just given suffices.
In size two, the only other case to exclude is a full-rank
scalar minimum with singular block completion. Then the two
directions on each side must be independent by the same reduction.
In their bases only the diagonal varies. Both diagonal entries
can be chosen to make the determinant zero, a contradiction.

For ordinary free entries, a completion of rank at most $p$
implies a scalar completion of rank at most one. Factor through
$K^p$ and write the block equations as $L_iR_j=a_{ij}I_p$
on specified entries. A specified nonzero forces both incident
matrices invertible. On each connected component of these
nonzero entries, propagation from an initial row shows that
all row matrices are scalar multiples of one matrix and the
column matrices are multiples of its inverse. Keep the scalars,
and put zero on unused vertices. A specified zero cannot have
two active ends, even in different components, since the product
of invertible matrices is invertible. This gives the scalar
completion. Hence a strict saving below eight with three free
entries is impossible, and the previous argument covers fewer.
Four or more entries cost at least eight even before rounding.
\end{proof}

\subsection{A minimum with square diagonal freedom}
For a square partial matrix with precisely its diagonal free,
the dimensions themselves impose a different lower bound.

\begin{thm}[Quadratic-field obstruction]\label{r19:ten}
In the binary square model with every diagonal entry free, the
least diagonal source size exhibiting a strict saving is ten.
It may be attained by the pattern
\[
 \begin{pmatrix} *&1&1&1\\1&*&1&0\\
                  1&0&*&1\\1&1&0&*\end{pmatrix}.
\]
Over any field on which $z^2-z+1$ is irreducible, this pattern
has rank $10p+\mathbf1_{\{p\ {\rm odd}\}}$ after amplification
of its transfer tensor, with exact cost ten for even and eleven
for odd $p$. If the polynomial has a root the rank is $10p$
for all $p$.
\end{thm}
\begin{proof}
Write $X,Y,Z,W$ for the diagonal blocks in order. The second
and third row blocks on columns one and four form a fixed
invertible minor. To have rank $2p$ the other row blocks must be
their linear combinations with respective coefficients
$(X-I,I)$ and $(I-W,W)$. Comparing columns two and three gives
\[
 (X-I)Y=I,\quad X-I+Z=I,\quad (I-W)Y=I,\quad I-W+WZ=0.
\]
Thus $Z=W=2I-X$ and $W^2-W+I=0$. Conversely these identities
give a completion with $Y=(I-W)^{-1}$, since $(I-W)W=I$.
In the irreducible case $K^p$ must therefore be a vector space
over a quadratic extension, and every even dimension works by
restriction of scalars. A root gives scalar matrices for every
size. For the remaining odd case append a single scalar block
$(X,Y,Z,W)=(2,1,0,0)$, which fails just the last equation
and has rank three by the same pivot. Apply Theorem~\ref{da14:lift}.

In dimensions at most three one can choose the diagonal to kill
the vector of all ones. Scalar minimum rank is then at most two,
and the rank-one test in Theorem~\ref{r19:seven} excludes any
strict saving after rounding. In dimension four any strict saving
requires residual cost at least two by that same test. Larger
dimensions already cost at least ten before the residual term.
\end{proof}

Both examples lose their scalar obstructions over an algebraic
closure. In the projective-line construction an additional line
meets all the affine columns, and the quadratic splits in the
second construction. They do not resolve the geometric minimum.

\subsection{An independent finite census}
We use a separate calculation, implemented in the file \texttt{calculos/binary\_chart.py},
to order the off-diagonal bits by rows, least significant bit
first. It takes one representative per orbit of simultaneous
permutation and transposition. These operations preserve both
minima. A CUDA kernel enumerates the $2^{np^2}$ choices on each
representative at $p=1,2$, eliminating binary rows by successive
leading pivots. A second implementation checks the returned
minimizers and the scalar histograms. The following counts are
weighted by orbit size.
\[
\begin{array}{r|r|r|r}
 n&\text{orbits}&\text{patterns}&
 \#\{\mu_1>\lceil\mu_2/2\rceil\}\\ \hline
 1&1&1&0\\2&3&4&0\\3&13&64&0\\
 4&144&4096&102\\5&5158&1048576&68190
\end{array}
\]
The pattern in Theorem~\ref{r19:ten} has code $1887$. The
lower bounds were proved without the enumeration.

\section{Diagonal sources and parity certificates}\label{r19:bin}
The field of two elements poses two separate minimization
problems in Steffan's setting \cite[Appendix~4.D]{ma13:VS}.
We first seek an exact separation that persists over all field
extensions. We then require failure even by degeneration before
adjoining the pair. We give sufficient sizes fifteen and
twenty-five, respectively. We do not assert absolute minimality.

\subsection{A closed obstruction for the completion problem}

Recall the partial matrix construction of
Theorem~\ref{da14:lift} and the fractional completion problem of
\cite{da14:GW,da14:Sh21}. Let $P,Q,R,E$ be $m$ by $m$ scalar
matrices over a field $K$, with $E$ invertible. Put
\[
 H=\begin{pmatrix}P&E\\R&Q\end{pmatrix},\qquad
 A=E^{-1},\quad B=QA,\quad C=AP,\quad D=QAP-R.
\]
Leave the diagonal of $H$ free. At size $p$, the additions to
the two diagonal blocks are block diagonals with entries $X_j$
and $Y_i$ of size $p$. Scalar entries are amplified by $I_p$.
Elimination using $E$ shows that the completed rank equals
$mp$ plus the rank of the block matrix with entries
\begin{equation}\label{r19:binschur}
       A_{ij}Y_i X_j+B_{ij} X_j+C_{ij} Y_i+D_{ij}I_p .
\end{equation}
We call these entries the equations when set equal to zero.

\begin{lem}[Majority on graphs]\label{r19:binmajor}
Suppose the nonzero equations are nonzero scalar multiples
of $Y_i-X_j=0$ or $(Y_i-bI_p)(X_j-cI_p)=0$ with $b,c\in\{0,1\}$.
If the scalar equations have no solution in $\{0,1\}$,
no odd $p$ permits rank $mp$, even in the closure of the
off-diagonal block data admitting such a completion.
This closure allows the specified blocks to vary as arbitrary
matrices over an algebraic closure.
\end{lem}
\begin{proof}
Work in the open set where the upper right pivot is invertible.
The coefficients $A,B,C,D$ are now regular matrix functions of
the specified blocks, using fixed diagonal representatives.
For matrix coefficients the first term of \eqref{r19:binschur}
becomes $Y_i A_{ij}X_j$. With $\Gamma(X)=\{(u,Xu)\}$, the equation
is precisely
\[
 \begin{pmatrix}C_{ij}&A_{ij}\\-D_{ij}&-B_{ij}\end{pmatrix}
          \Gamma(X_j)\subseteq\Gamma(Y_i).
\]
Allow each graph to be any $p$-plane in the doubled space.
Incidence is closed and the product of the Grassmannians
is projective. Its projection therefore contains the closure
of the feasible data in this open set.

At the specified scalar coefficients an equality forces the two
planes to coincide. For a product equation the displayed operator
has kernel $\Gamma(cI_p)$ and image $\Gamma(bI_p)$. Incidence of
planes $U_j,V_i$ implies
\[
 \dim(U_j\cap\Gamma(cI_p))+\dim(V_i\cap\Gamma(bI_p))\ge p .
\]
For each plane assign the bit whose graph meets it in dimension
greater than $p/2$, if there is such a bit. The two graphs are
disjoint except for zero, so the bit is unique. Assign zero in
the remaining cases. Equal planes receive the same bit and
oddness forces one of the two prescribed bits at each product.
This gives a forbidden Boolean solution.
\end{proof}

Closedness here concerns the specified matrix entries. Substitution
in a tensor decomposition need not commute with a limit, so a
separate argument will be supplied for tensor border rank.

\begin{thm}[One integral example over every field]\label{r19:bin15}
There is a fixed integral $7\times12\times12$ tensor $U$ for which
over every field
\[
 \operatorname R(U\bp E_p)=15p+\mathbf1_{\{p\ {\rm odd}\}},
 \qquad c_p^{23}(U)=15+\mathbf1_{\{p\ {\rm odd}\}} .
\]
The exact label assertion holds over every nonzero commutative
ring with identity, using free modules and linear maps.
\end{thm}
\begin{proof}
With $m=3$ prescribe the coefficient matrices by
\[
 A=\begin{pmatrix}0&1&1\\1&0&1\\1&1&1\end{pmatrix},
\quad B=\begin{pmatrix}0&-1&0\\-1&-1&0\\0&-1&0\end{pmatrix},
\quad C=\begin{pmatrix}0&0&-1\\0&1&0\\-1&-1&-1\end{pmatrix},
\quad D=e_{32}.
\]
Here $e_{32}$ is the matrix unit. Since $\det A=1$, the formulas
$E=A^{-1}, P=EC, Q=BE, R=BEC-D$ give an integral matrix $H$.
Use \eqref{da14:construction} with its diagonal free.
The Schur matrix is
\[
 \begin{pmatrix}
 0&(Y_1-I)X_2&Y_1(X_3-I)\\
 (Y_2-I)X_1&Y_2-X_2&Y_2 X_3\\
 Y_3(X_1-I)&(Y_3-I)(X_2-I)&Y_3(X_3-I)
 \end{pmatrix}.
\]
For bits, $X_2=1$ forces $Y_1=Y_2=1$ and contradictory values
for $X_3$. Conversely $X_2=0$ forces $Y_2=0,Y_3=1$ and
contradictory values for $X_1$. Lemma~\ref{r19:binmajor} applies.

For $p=2$ put $Y_i=X_i$, taking in order
\[
 \begin{pmatrix}1&0\\0&0\end{pmatrix},\quad
 \begin{pmatrix}1&-1\\0&0\end{pmatrix},\quad
 \begin{pmatrix}1&0\\1&0\end{pmatrix}.
\]
Direct multiplication gives zero in all nine positions over
$\Z$. Setting every variable to zero for $p=1$ gives only the
matrix unit $D$. Taking block sums proves minimum completion
rank $3p+\mathbf1_{\{p\ {\rm odd}\}}$ over fields. The six
free positions contribute $12p$ to the rank and twelve labels
to the cost by Theorem~\ref{da14:lift}. All upper maps in that
proof are integral here because elimination uses a unimodular
pivot and the residual matrix has at most one unit entry.
Reduction modulo any maximal ideal proves the label lower bound
over a nonzero commutative ring.
\end{proof}

\subsection{Twenty-five labels and a geometric obstruction}

A different example retains the binary field and certifies
failure at auxiliary size one even after taking orbit closure.

\begin{thm}[A binary border separation]\label{r19:bin25}
Over $\mathbf F_2$ there is a tensor $Z$ of format
$11\times20\times20$ satisfying
\[
 \operatorname R(Z\bp E_p)=25p+\mathbf1_{\{p\ {\rm odd}\}},
 \qquad c_p^{23}(Z)=25+\mathbf1_{\{p\ {\rm odd}\}} .
\]
Its geometric border rank is $26$, and that of $Z\bp E_p$
is $25p$ for all even $p$. The same statements hold after
extension of scalars. Hence a diagonal of size $25$ gives
both separations, exact and by degeneration, with a returned
pair of rank two.
\end{thm}
\begin{proof}
Index the ten coordinates from zero. Use supports
\[
 S_1=(0,1,2,3,4,5),\qquad S_2=(0,1,6,7,8,9),\qquad
 S_3=(2,3,4,5,6,7,8,9).
\]
The matrices $V_j$ have $3,3,4$ columns, respectively, are zero
off these supports and have the following rows in support order,
encoded as in Theorem~\ref{r18:steffan:fields}.
\[
 (2,5,7,3,4,1),\qquad(2,5,7,4,1,3),\qquad
 (11,7,14,2,4,1,8,3).
\]
Binary elimination gives rank ten for their concatenation
$V$, with encoded rows
\[(18,45,711,451,900,129,312,96,520,216).\]
Put $D_1=0$. On $S_2$ put ones only at $0,1$ in $D_2$.
On $S_3$ put all ones in $D_3$. These are diagonal matrices
extended by zero off the indicated supports. Thus the two
values at any shared position differ. Define $H V_j=D_j V_j$,
and take $Z$ from $H$ with the diagonal free.

As in Theorem~\ref{r18:steffan:fields}, the spaces
$(H-D_j)K^{S_j}$ span the full space over $K=\mathbf F_2$,
since their sum contains each coordinate vector by subtraction
at a common position. Their dimensions are bounded by $3,3,4$
and hence attain these bounds in direct sum. The construction
on the three distinct binary lines gives a size-two completion
of rank at most ten. For a scalar completion use $H-D_3$, of
rank at most six since it kills the last four columns of $V$.
The upper bounds follow by block sums and Theorem~\ref{da14:lift}.

The determinant factorization of Proposition~\ref{b15:family}
holds using these complementary spaces and
$(HX-XH)V_j=(H-D_j)XV_j$ for diagonal $X$.
The three factors are absolutely irreducible by the exchange
criterion in Theorem~\ref{r18:steffan:fields}. Here are spanning
certificates for the swaps, numbering rows from zero separately
within each support. Each side of each slash and its complement
have nonsingular row minors by binary elimination.
\[
\begin{array}{c|ccc}
 &1&2&3\\ \hline
 &013/123&013/135&0125/1257\\
 &013/134&015/013&0127/0125\\
 &013/135&015/035&0127/0257\\
 &014/013&015/125&0127/1237\\
 &014/024&015/145&0127/1267\\
 &&&0134/0135\\
 &&&0134/0234
\end{array}
\]
Thus the three degrees are $9,9,12$. Lemma~\ref{b15:split}
gives the lower bound $25p$ in geometric border rank and
excludes equality for $p=1$, since no subset sums to fifteen.
Together with the upper bounds this gives the claimed border
ranks.

For the exact odd-size obstruction reorder both axes of $H$
using $(0,2,3,6,7)$ followed by $(1,4,5,8,9)$. For the resulting
five by five blocks the pivot $E$ is invertible. Here are the
rows of the four Schur coefficients, in ordinary left-to-right
order, obtained by multiplication over $\mathbf F_2$.
\[
\begin{array}{cccc}
 A&B&C&D\\ \hline
01010&10010&11010&00010\\
00111&01011&01100&00000\\
10011&00111&10100&00000\\
11101&01110&00011&00000\\
00101&00110&00011&00000
\end{array}
\]
At $A_{ij}=1$ one has $D_{ij}=B_{ij}C_{ij}$. At $A_{ij}=0$
one has $D_{ij}=0$ and $B_{ij}=C_{ij}$. The conditions of
Lemma~\ref{r19:binmajor} therefore hold, since a Boolean solution
would give a scalar completion of rank five and contradict
the proved border bound at $p=1$. This establishes the remaining
exact lower bounds.
\end{proof}

The geometric assertion at size one and the even-size equality
also hold with $25$ replaced by any $s\ge25$ after taking the
direct sum with $s-25$ diagonal labels. The primitive factors in
the compound calculation then gain degree $(s-25)p$ on each
side as in Corollary~\ref{b15:all}, leaving the same condition
on the three scalar factors.

\begin{prop}[Limits of the binary partition test]\label{r19:binlimit}
Consider the binary two-incidence construction of
Proposition~\ref{b15:family} allowing the diagonal incidence
values and vanishing minors as in Theorem~\ref{r18:steffan:fields}.
Assume $n$ is even and the factored determinant is nonzero.
Among these constructions the smallest label count $5n/2$
where the degree obstruction can rule out equality at $p=1$
is $25$. For exclusion at every odd $p$ by that test the
smallest is $30$.
\end{prop}
\begin{proof}
A weight-two block uses four nonzero binary rows of length
two. Some pair agrees. In the determinant of $[YV_j,XV_j]$
the two corresponding rows have the same constant direction,
so expansion along them factors out their bracket and leaves
a constant times the bracket on the other two rows. This
follows also by sending the repeated direction to $(1,0)$ by
a column change. Both factors lift to cubics by determinant-one
invariance. Thus replace every weight two by two weights one.
Any partition of the resulting weights yields a degree splitting,
even if other factors split further.

Each weight is at most $n/2$. For even $n\le8$ one can select
a subset summing to $n/2$. Indeed take a half-size weight if
present. Otherwise only ones remain for $n\le6$, and at eight
there can additionally be at most two threes, each accompanied
by enough ones to reach four. For $n=10$ a half-size weight
again suffices. Otherwise the weights are ones, threes and
fours and have greatest common divisor one since their sum
is ten. Choose integers $u_j$ with $\sum_j d_j u_j=5$.
For every sufficiently large odd $p$ the numbers
$(p-1)/2+u_j$ lie between zero and $p$ and give a degree split
of the $p$th power. The examples in Theorems~\ref{r19:bin25}
and~\ref{r18:steffan:fields} attain the claimed minima.
\end{proof}

For the weights $3,3,4$, at $p=3$ one may already take
multiplicities $2,3,0$. Thus the degree split by itself gives no obstruction at this size.
The distinction matters for the open degeneration question below.

\section{Limitations and open problems}\label{s:open}
The decision results concern the specified fields, return conventions and input models. A finite certificate in one family cannot decide the unrestricted problem.

\smallskip
\noindent\textit{Question.} Is the geometric border rank of the
$7\times12\times12$ tensor in Proposition~\ref{da14:small}
fifteen or sixteen? The distinct example of Theorem~\ref{b15:square}
settles the diagonal-source separation without determining this rank.

\smallskip
\noindent\textit{Question.} For the binary tensor $Z$ of
Theorem~\ref{r19:bin25}, what are the geometric border rank of
$Z\bp E_p$ and the corresponding least diagonal size under
degeneration for odd $p\ge3$? The exact restriction computation
does not justify passing its lower bound to the closure.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The clock and prime checks are in \path{origin/r14proof} and \path{origin/r15proof}. The binary tests are in \path{calculos}.

\subsection{Exact finite tests for the return and prime bounds}\label{gpu14:check}
The scripts under \texttt{r14proof} separate the identities in
the proofs from bounded computations. A CUDA run on an NVIDIA
GeForce RTX 3050 6GB Laptop GPU, using CuPy 14.2.0, and a NumPy
run on a CPU gave the same counts. For each prime in the table
we tested all ordered pairs of invertible two by two matrices.
The last columns count solutions of $XY=YX$ and $XY=-YX$.

\begin{center}
\begin{tabular}{rrrr}\toprule
Prime & Pairs & Commuting & Anticommuting\\\midrule
3 & 2304 & 384 & 96\\
5 & 230400 & 11520 & 1920\\
7 & 4064256 & 96768 & 12096\\
11 & 174240000 & 1584000 & 132000\\\bottomrule
\end{tabular}
\end{center}

In total this gives $178536960$ pairs. For all units modulo the
188 odd prime powers at most 1024, testing exponents one through
256 gave $253260$ successes in $21715456$ tests. A second
CPU calculation sums $\gcd(j,\varphi(m))$ for each exponent
$j$ using cyclicity of the unit group at odd prime powers.
Among the 5132 odd primes at most 50000 the base-two test at
precision two recovers 1093 and 3511. These are known primes
\cite{lo14:CDP}.

The completion script checks 736 choices of the two tags,
including 536 with a single-entry correction, and 189 ordered
multiplication constraints. The two-cycle example has
commutator rank six and Koszul rank thirty in exact arithmetic.
The five-site script checks 592 labels, 1776 cleared
degeneration identities, 555 affine differences and the
thirteen labels of Example~\ref{ca14:pauli}. For the arithmetic
example 945 small block cuts were tested, and the large
$n=216$ bounds were evaluated by rational enclosures. The
large tensor was not materialized. The counts test the stated
finite identities. In particular they cannot determine a
border rank by extrapolation, establish undecidability or
verify the external comparison hypotheses.

\subsection{Checks for diagonal sources and joint ranks}\label{re15:sec}
The directory \texttt{r15proof} contains \texttt{border15check.py},
\texttt{three15check.py}, \texttt{tri15fivecheck.py} and
\texttt{th15primescheck.py}. These finite examples concern the
polynomial obstruction, simultaneous powers, the reduction in the
first local dimension and modular ranks. None proves undecidability.

In the supplementary directory \texttt{calculos},
\texttt{steffan\_binary\_check.py} enumerates the admissible
four-subsets for the three binary matrices of
Theorem~\ref{r18:steffan:fields} and verifies the exchanges.
The file \texttt{checks\_five.py} checks the slice spaces,
contractions and small quadratic equations of Section~\ref{r19:five}.
The program \texttt{binary\_chart.py} runs the CUDA enumeration in
Section~\ref{r19:chart}, with an independent scalar check in
\texttt{--cpu} mode. Finally \texttt{verify\_steffan19.py}
tests the two Boolean systems and basis exchanges in
Section~\ref{r19:bin}. None of these finite calculations is
used to infer parity for unbounded pair ranks.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}